%% file: main.tex
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[T1]{fontenc}
\IfFileExists{lmodern.sty}{\usepackage{lmodern}}{}
\IfFileExists{glyphtounicode.tex}{%
  \input{glyphtounicode.tex}%
  \ifdefined\pdfgentounicode\pdfgentounicode=1\relax\fi}{}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Erd\H{o}s Problem \#931 via Degree-Ratio Rigidity of Rational Maps},
  pdfauthor={Wen Zhang}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}

\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\rank}{rank}
\newcommand{\PP}{\mathbb P}
\newcommand{\CC}{\mathbb C}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\dd}{\mathrm d}
\newcommand{\Ts}{\mathcal T}
\newcommand{\Bs}{\mathcal B}
\title{Erd\H{o}s Problem \#931 via Degree-Ratio Rigidity of Rational Maps}
\author{Wen Zhang (contributor)\\
\href{https://orcid.org/0009-0008-7484-6662}{ORCID: 0009-0008-7484-6662}}
\date{Version 2 of \href{https://hexagonmath.org/2612.07245v1}{hexagon:2612.07245}}
\begin{document}
\maketitle
\begin{abstract}
We develop weighted logarithmic-jet interpolation for two rational
maps whose inverse images of finite arithmetic progressions almost
coincide, without counting multiplicities. Local ramification data are
encoded as vanishing conditions for auxiliary differentials, while
their leading terms at the common poles are prescribed simultaneously.
The resulting rigidity excludes entire intervals of degree ratios,
independently of the degrees of the maps. In particular, a third-order
construction eliminates the strict interior range for two triples
through a sign obstruction at the two poles. Combined with
normalization and the remaining length and degree-ratio reductions,
this yields finiteness of the integer pairs in Erd\H{o}s problem
\#931 on each fixed algebraic curve. Invoking the general truncated
height inequality of \cite[Theorem A]{openai-vojta} gives finiteness
for each pair of fixed block lengths. The finite computations
certify uniform differential constructions rather than enumerating
candidate curves. In addition to the mathematical argument, we
provide a Lean proof of the full modern statement using a
formalized joint-radical bound and a separate geometric reduction
that does not require the cited surface inequality.
\end{abstract}
\noindent\textit{Verification scope.}
A clean local replay checked the Lean 4.34.1 proof of the full
statement. The final Lean 4.36.0 revision passed Palomar's
official mechanical verification on 28 December 2026.
The separate automated editorial review is pending.
Section~\ref{sec:lean-verification} identifies the verified source
and distinguishes this check from the written argument.

\tableofcontents

\section{Introduction: from a coincidence of primes to rigidity}
\label{sec:intro}
The triples $(14,15,16)$ and $(48,49,50)$ are disjoint, yet their
prime support is the same set $\{2,3,5,7\}$. The coincidence is not
an equality of products, nor even of their individual prime
multiplicities: what agrees is only the set of primes that occur.
This distinction between support and multiplicity is central to
what follows. The modern form of Erd\H{o}s's problem asks whether
such coincidences, with the lengths fixed and the earlier block at
least as long as the later one, can occur infinitely often. For fixed integers $k\geq l\geq3$ put
\[
 U_k(X)=\prod_{i=0}^{k-1}(X+i),\qquad
 \Ts_{k,l}=\{(x,y)\in\ZZ_{>0}^2:x+k\leq y,\
                  \rad U_k(x)=\rad U_l(y)\},
\]
where $\rad(n)$ is the product of the distinct primes dividing $n$.
The ordering of the block lengths and non-overlap are part of the
modern formulation of problem \#931 \cite{erdos931}. The 1976
formulation did not impose the ordering of the two block lengths
\cite[archival scan, p.~5, equation (10)]{erdos1976}. A related
counting problem is reported in the abstract of Lebowitz-Lockard's
preprint \cite{lebowitz2025}.

The abstract of \cite{equal-prime-divisors-2026}, a preprint contributed
to Hexagon by Sunay Venkat, reports finiteness under the modern
length ordering for fixed quadratic curves and for fixed
separated-variable rational-function equations, among other special
cases. The latter overlap the fixed-curve problem when clearing
denominators gives a nonzero polynomial equation. The abstract also
reports an infinite family with an early block of length three and a
late block of length four, outside our hypotheses. We record these stated results from
the abstract, without assessing their proofs or making a priority
claim. Earlier work of Liu in December 2026 reports the finiteness
statement \cite{liu931}; An reports a proof with a Lean development,
crediting Liu's strategy and finite data \cite{an931}. We have compared
the first-order interpolation ingredients in An's manuscript with
those used here, but have not audited either complete proof.
Our purpose is to develop the degree-ratio rigidity method.
The following
theorem treats arbitrary fixed nonzero polynomials.

\begin{theorem}[Fixed-curve finiteness]\label{thm:fixed}
For every fixed $k\geq l\geq3$ and nonzero $Q\in\CC[X,Y]$,
the set $\Ts_{k,l}\cap\{Q=0\}$ is finite. In particular, every
infinite subset of $\Ts_{k,l}$ would be Zariski dense. This result
does not use the general truncated height inequality of
\cite{openai-vojta}.
\end{theorem}

\begin{theorem}[Finiteness via the general height input]\label{thm:erdos}
Using the result stated in \cite[Theorem A]{openai-vojta}, the set
$\Ts_{k,l}$ is finite for every $k\geq l\geq3$.
\end{theorem}
The latter reference is to a theorem stated in the December 11, 2026
preprint, not a theorem re-proved in the written argument here.
The separate machine-checked proof uses a specialized joint-radical
theorem from the formal development~\cite{openai-math-code},
rather than assuming the general height inequality as an axiom.
The written fixed-curve proof still uses the Miyaoka--Langer
vector-bundle inequality as stated
in Sabatino's v2 preprint \cite[Theorem 2.6, p.~9]{sabatino} in two
reductions. Sabatino attributes this input to
\cite{miyaoka1984,langer2001}; we use the formulation in his preprint
rather than claiming an independent verification of those antecedents.

\subsection{Roadmap}
The relevant statements can be read in three steps.
\begin{enumerate}
\item \textbf{Arithmetic reduction.} Section~\ref{sec:reduction}
normalizes an infinite family on a fixed curve and identifies the
strict degree-ratio window in Proposition~\ref{prop:reduce}.
The proofs of the endpoint, length and integer exclusions are
in Appendix~\ref{app:reductions}.
\item \textbf{Differential rigidity.} Sections~\ref{sec:first}--\ref{sec:third}
establish the interpolation criteria and cover the window:
Proposition~\ref{prop:first-range} treats the first-order range,
Proposition~\ref{prop:four} the four-plus-three case,
and Proposition~\ref{prop:three} the two-triple case.
The finite checks are collected in Appendix~\ref{app:checks}.
The examples in Appendix~\ref{sec:obstacles} explain why weaker
local criteria are insufficient, but are not needed for the deduction.
\item \textbf{Arithmetic conclusion and verification.}
Section~\ref{sec:arith} proves Theorems~\ref{thm:fixed}
and~\ref{thm:erdos} with the stated inputs.
Section~\ref{sec:lean-verification} gives the exact statement
checked by Lean, the alternative reductions and the certificate
families that close the proof.
\end{enumerate}

\subsection{The independent geometric result}
For nonconstant rational maps $F,G$ on $\PP^1$, let $I,J$ be finite
arithmetic progressions in $\CC$ having $k,l$ distinct elements,
respectively (so both common differences are nonzero). Assume that the
pole set $\Bs$ is common, with $b=\#\Bs\in\{1,2\}$, and that
at each pole $Q$ the orders of $F,G$ are $m_Q,zm_Q$ with a common
ratio $z=D/M$, where $M=\deg F$ and $D=\deg G$.
Put
\[
 j_*=\#(F^{-1}(I)\triangle G^{-1}(J)).
\]
Preimages here are sets, not divisors.
\begin{theorem}[Strict interior nonintegral rigidity]\label{thm:rigidity}
Under the hypotheses immediately above (source $\PP^1$,
common pole set of size $b\in\{1,2\}$, and common
pole-order ratio $z=D/M$), if $3\leq l\leq k\leq24$
and $j_*\leq2-b$, then
\[
 \max\{1,(k-1)/l\}<z<k/(l-1),\qquad z\notin\ZZ
\]
is impossible. No real-coefficient, primitive-pair, or individual
multiplicity restriction is imposed.
\end{theorem}

Here are two reasons why this statement is not just a count of
marked points.

\begin{example}[The complex endpoint $3/2$]\label{ex:endpoint}
Let $I=J=\{-1,0,1\}$ and
\[
 F(t)=\frac{t^2-t^{-2}}{\mathrm i\sqrt3},\qquad
 G(t)=\frac{t^3+t^{-3}}{2}.
\]
Their common marked preimage consists of the twelve roots of unity:
the equations $F=0$ and $F^2=1$ give $t^4=1$ and
$t^8+t^4+1=0$, respectively; $G=0$ and $G^2=1$ give
$t^6=-1$ and $t^6=1$. The common poles are $0,\infty$
with orders $(2,3)$. Thus the endpoint cannot be included in
Theorem~\ref{thm:rigidity} over $\CC$. Its exclusion in the integer
problem uses the real-pole and ordering conditions separately.
\end{example}

\begin{example}[A non-arithmetic triple at ratio $5/4$]\label{ex:nonap}
Define the degree-$n$ Dickson polynomial $D_n$ by
$D_n(t+t^{-1})=t^n+t^{-n}$. For $F=D_4$, $G=D_5/2$ and
\[
 I=\{2,(-1+\sqrt5)/2,(-1-\sqrt5)/2\},\qquad J=\{-1,0,1\},
\]
both marked preimages are $D_{20}^{-1}(2)$. This follows from
$D_a\circ D_b=D_{ab}$ and
$D_5(X)-2=(X-2)(X^2+X-1)^2$,
$D_4(X)-2=X^2(X^2-4)$.
The maps are polynomials of coprime degrees, but $I$ is not an
arithmetic progression.
\end{example}

\subsection{Why the arithmetic labels enter the differential}
The two examples identify a feature that is invisible to a mere
count of shared points: the actual configuration of the target
values. A useful coordinate for that configuration is supplied by
the logarithmic differentials
\[
 H_I(X)=\prod_{i\in I}(X-i),\qquad H_J(Y)=\prod_{j\in J}(Y-j),
 \qquad
 \omega=\frac{\dd F}{H_I(F)},\quad
 \theta=\frac{\dd G}{H_J(G)}.
\]
At a shared point mapping to $(i,j)$, with respective
multiplicities $a,b'$, their residues are $a/H_I'(i)$ and
$b'/H_J'(j)$. Thus the ratio $\theta/\omega$ encodes the two
multiplicities at the \emph{same} point, in the coordinates determined
by the target labels. It is this ratio, and its successive derivatives
relative to $\omega$, that make it possible to impose local vanishing
conditions without listing possible ramification tables.

The construction has two competing requirements. The resulting
differential must spend sufficiently little of its divisor degree
at all finite marked points, but it must also have a prescribed
nonzero leading term at infinity. The latter requirement prevents
the construction from vanishing identically. In the two-triple
case, the third-order construction gives an odd, $21$-fold differential.
With one common pole, its divisor degree is impossible; with two
common poles, their leading coefficients would have the same sign.
On $\PP^1$ the prescribed pole divisor instead forces their signs
to be opposite. The contradiction is not an estimate on the
individual polynomial degrees.

For longer blocks, the first-order construction suffices for the
finite range of lengths arising in the proof, with a second-order
construction for four labels against three. The most instructive
linear dependencies are those encountered when the two arithmetic
progressions admit common consecutive subconfigurations: restricting
an interpolation polynomial to the corresponding label diagonal
forces relations among its Taylor data, including the specified
leading term. For example, for four labels against four, a
system with 472 rows and 459 lower columns appears to have
too few unknowns. Along the line of actual centres $(i,i,1)$,
the zeroth transverse Taylor component alone has 14 prescribed
coordinates but at most nine coefficients, forcing five
relations. Including the higher transverse data gives 18
independent relations and bounds the augmented rank by 454;
precisely this rank is attained by the lower columns
(Example~\ref{ex:rank}). In the centred, step-two coordinates
of Section~\ref{sec:first}, when $k=l+1$, the shifted line
comes from $H(t+1)=(t+k)L(t)$.
These are relations in characteristic zero, not coincidences
detected only modulo a prime.

Altogether, the strict nonintegral ranges within the length bound
are covered using $315$ distinct local interpolation matrices.
Counting separately the prescribed leading groups at the three
interior triple-case boundary parameters gives $318$ regimes:
$297$ open intervals and $21$ singletons. The computations certify the existence of
auxiliary differentials for entire classes of maps, without bounding
or enumerating the degrees of those maps. The proof of
Theorem~\ref{thm:fixed} combines this construction with separate
length, endpoint, and integral-ratio arguments.

\subsection{Relation to earlier methods}
Pakovich's polynomial classification
\cite[Theorem 1]{pakovich2008} allows finite target sets under a
common-preimage size condition given by the least common multiple of the two
degrees; its Corollary 1 is an equal-degree
consequence. For two triples
and $1<D/M<3/2$, write $D/M=d/m$ in lowest terms. Then $d\geq4$ and
the common preimage has at most $3M<dM=\operatorname{lcm}(M,D)$
points, so that hypothesis does not cover this interval.
The infinite-set results \cite{dinh2001,pakovich2025} concern a
different regime, with additional capacity, field, or discreteness
hypotheses. Bella\"iche's finite completely invariant sets for
correspondences on curves \cite[Proposition 2.1.1 and Corollary 2.1.3]{bellaiche2020}
give a related cardinality bound when the target set is the same
and the degrees are unequal. This is directly comparable to the
equal-length, same-label case with exact sharing, but does not supply
the interpolation for different progressions.
Our shared sets are not individually matched values, unlike the
classical auxiliary-function setting of \cite{mues1989}
(as described in \cite{steinmetz2007}).

Logarithmic jets, Wronskian brackets, and finite linear-algebra
constructions of invariant jet differentials have substantial
precedent \cite{dethlofflu,demailly,rousseau,merker,hou2026}.
Collinearity as a source of dependent interpolation conditions is
familiar in fat-point theory \cite{cooper}. Our contribution
concerns their specific use for shared arithmetic labels: local
vanishing weights from multiplicities, exact dependencies along
actual label diagonals, and simultaneous control at the poles.
We do not claim the invention of jets, their classical generating
invariants, or modular matrix tests.

In particular, the first-order residue-ratio interpolation
conditions are substantially the same as those of
Liu and An; see An~\cite[Appendix D.1]{an931}.
On the common applicable domain one passes between the two residue
ratios by inversion and nonzero scaling, homogenizing the
auxiliary polynomial with the corresponding power of the ratio.
This identifies the weighted Taylor conditions and pole-weight
inequalities. The contribution here is the particular organization of
the divisor argument, the treatment of dependencies along the actual
label diagonals and the construction of the higher-order
differentials. The sign rule for odd-order differentials at two
poles is itself classical; see the theory of $k$-residues in
\cite[Proposition 3.1 and Section 3.2]{bcggm2019}.
The point of the weight-21 construction in this paper is to
produce a nonzero differential whose prescribed coefficients
violate that rule, not to establish a new sign rule.
This comparison identifies concrete antecedents, not a claim of
priority for the arithmetic problem or an exhaustive survey.

\section{What an infinite sequence on a fixed curve would require}
\label{sec:reduction}
\input{modules/normalization}
The normalization turns the arithmetic question into a degree-ratio
problem. To keep its main differential mechanism distinct from
the auxiliary bounds, we collect the proofs of the remaining
arithmetic-specific reductions in Appendix~\ref{app:reductions}.
Their roles are as follows.
\begin{itemize}
\item At ratio one and at the endpoints of the interval, equality
in the marked-fiber counts and trace estimates forces stronger
rigidity than mere degree bounds; the real ordering is used in
these exclusions.
\item A cubic covering surface inequality, followed by a small-prime
argument on one common non-Archimedean disc tree, gives the
uniform bound $k\le24$ (Proposition~\ref{prop:length-bound}).
\item Integral slopes are excluded by positive fiber averages,
real-root interlacing, and, if one exclusive point remains,
a finite exact trace comparison (Proposition~\ref{prop:integer-ratio}).
\end{itemize}
Only the latter two reductions use the logarithmic surface
inequality; neither the nonintegral rigidity theorem nor its
interpolation matrices do.

\begin{proposition}[Arithmetic-normalized reduction]\label{prop:reduce}
For a pair obtained from an infinite sequence as above, one may
further assume $k\leq24$ and
$\max\{1,(k-1)/l\}<z<k/(l-1)$, $z\notin\ZZ$.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:normalization}, Lemma~\ref{lem:ratio-window},
the comparable exclusion (Proposition~\ref{prop:comparable}),
the two endpoint subsections (Appendix~\ref{app:reductions}), and
Propositions~\ref{prop:length-bound} and \ref{prop:integer-ratio}
give exactly these conditions.
\end{proof}

The three obstruction models in Appendix~\ref{sec:obstacles}
motivate the use of a global auxiliary differential. They may
be skipped in reading the proof.

\input{modules/jet-first}
\input{modules/jet-second}
\input{modules/jet-third}

\section{Returning to integer pairs}
\label{sec:arith}
Proposition~\ref{prop:reduce} and Theorem~\ref{thm:rigidity}
give Theorem~\ref{thm:fixed}: an infinite sequence on any fixed
curve would produce a forbidden configuration. There is no need
to enumerate all candidate curves or their integer realizations.

For the passage to all integer pairs, take
$X=\PP^1\times\PP^1$ with the reduced simple normal crossing
boundary $B$ of the $k$ vertical and $l$ horizontal label lines
$0,-1,\ldots,1-k$ and $0,-1,\ldots,1-l$ and the two fibers
at infinity. Then $K_X+B$ has bidegree $(k-1,l-1)$.
Put $a=\log x$, $c=\log y$ and $R_0=\rad U_k(x)=\rad U_l(y)$.
Apply Theorem A of \cite{openai-vojta} with ground field
$K=\QQ$, degree bound $r=1$, $S=S_0=\{\infty\}$, the
standard model $\PP^1_{\ZZ}\times\PP^1_{\ZZ}$ (with the
closures of the indicated boundary lines), the ample line
bundle $\mathcal O(1,1)$, standard heights and $\epsilon=1/4$.
It gives, outside a fixed proper closed subset,
\[
 (k-1)a+(l-1)c
 \leq\log R_0+\tfrac14(a+c)+O(1)
 \leq\tfrac12(ka+lc)+\tfrac14(a+c)+O(1).
\]
The truncated counting function for the full boundary counts each
prime in the shared support once, including intersection points,
and the discriminant term for rational points is zero. The second
inequality follows because the common radical divides both
products. Subtraction bounds $(a+c)/4$, hence there are finitely
many pairs outside the proper closed set. Its affine part is
contained in the zero set of a nonzero polynomial; the fixed-curve
theorem excludes an infinite set there as well. This proves
Theorem~\ref{thm:erdos} subject to the cited height input.
No quantitative strengthening concerning unequal prime supports
is needed for this argument or asserted here.

\section{Machine-checked proof of the original statement}
\label{sec:lean-verification}

The Lean development proves the full statement in the natural-number
offset convention used by Formal Conjectures~\cite{fc931}.
For all fixed natural numbers $k\ge l\ge3$, it proves finiteness of
\[
 \left\{(a,b)\in\mathbb N^2:
 a+k\le b,\quad
 \operatorname{primeFactors}\!\left(\prod_{i=1}^{k}(a+i)\right)
 =
 \operatorname{primeFactors}\!\left(\prod_{j=1}^{l}(b+j)\right)
 \right\}.
\]
Here $\mathbb N$ includes zero and the displayed prime factors are
finite sets. The change of variables $(x,y)=(a+1,b+1)$ is a bijection
with the set $\Ts_{k,l}$ of Section~\ref{sec:intro}.
There is no length bound or additional hypothesis in the statement
of either final Lean declaration,
\texttt{Erdos931.erdos\_931} or \texttt{erdos\_931}.
The formal proof is of this theorem, not a transcription asserting
that every auxiliary lemma and example in the preceding written
argument has been formalized verbatim.

\subsection{Arithmetic and geometric inputs}

The formal development uses the checked theorem
\texttt{jointRadicalBound} from the fixed revision of
OpenAI's Lean library~\cite{openai-math-code}. Its prime-sum
consequence is instantiated on rational marked coordinates,
with a nonzero exceptional polynomial pulled back to the original
integer variables. This implements the arithmetic passage
to the exceptional locus. It is different from simply postulating
Theorem A of~\cite{openai-vojta}.
The formal curve reduction and the actual normalized rational maps
then produce the finite degree-ratio problem. In particular,
the formal length cutoff is obtained through the normalized
small-prime disk inequality and the length dispatch, with no
additional disk, degree-cutoff or surface-inequality hypothesis.
The single-pole integral-ratio case uses a direct family of
verified projective exclusion theorems; a separate geometric
argument treats the two-pole case. This is an alternative to the
two uses of the surface input in the written proof.
The written proof and its original finite tables are retained in
this revision; their hypotheses and external references have not
been silently changed.

\subsection{Five families and the final assembly}
The conditional assembly is separated from the unconditional root.
\par\noindent
The declaration \texttt{erdos931\_of\_five\_families} takes the
five inputs in the following table. The final root supplies actual
Lean proofs of all five, rather than introducing them as axioms
or leaving them as assumptions.

\begin{center}
\small
\begin{tabular}{p{.28\linewidth}p{.63\linewidth}}
\toprule
Family & Formal coverage\\
\midrule
Integral slopes & All 110 strict-window triples $(k,l,d)$, with
the single-pole witnesses used together with the two-pole exclusion.\\
Two triples & The seven interior regimes, with the leading
groups checked for the open intervals and their singleton boundaries.\\
Four against three & Seven systems; the finite witnesses are
assembled for the actual degree window.\\
Five against three & Twelve cases; the separate integer dispatch
covers the integer slope.\\
General first order & All 292 cells of the frozen grid, including
membership, Taylor vanishing, weights and nonzero leading term.\\
\bottomrule
\end{tabular}
\end{center}

The first-order family supplies explicit rational witnesses. In
the integer-encoded implementation, denominators are cleared,
the Taylor equations are encoded by signed radix expansions, and
a strict digit bound together with exact radix extraction
recovers every required grid equation. The leading coefficient
is verified to be nonzero and is used to normalize the solution.
This is a certificate check in characteristic zero, not an inference
that an arbitrary modular rank calculation implies rational
solvability. The external generator is used to find witnesses;
its correctness is not an additional axiom of the Lean proof.
The frozen parameters and case membership are also checked.
For the larger certificates, splitting checks into smaller
modules changes the execution schedule, not the mathematical
conclusion.

\subsection{Reproducibility and exact scope}

The frozen Lean 4.34.1 proof has been checked from an empty project
output directory, reusing only the pinned toolchain and verified
external package caches. The local replay compiled all 5,976 modules
in the root dependency graph without failures or blocked modules.
An additional module generated from the fixed upstream problem
statement independently type-checks both entries, for a total
of 5,977 modules. The 26,504 axiom queries in this extended graph
include queries with no axiom dependencies; every nonempty
reported dependency is among
\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
The two final entries and both signature checks have precisely
these three axiom dependencies. The independent comparison
of the incremental and clean replay records agreed on all
29,885 compiled-product digests. These counts are for the
specified 4.34.1 source and package lock, not a forecast
of another toolchain's run.

The migration to Lean 4.36.0 was checked incrementally on Windows.
The final entries and their signature checks again reported only the
three axioms above. The migration record for
\texttt{StrictLateFourLogDerivative} omitted the first of two
identical directives excluding an unused section instance.
Restoring that step reproduced the recorded source digests.
The public repository documents the reconstruction. Internal
AI-assisted reviews examined the mathematical correspondence and
the migration. The available records did not permit an independent
recheck of every Windows build artifact.

The \href{https://github.com/OctantFoundry/erdos-931-lean/tree/42af1de59e5117823a4727330ca893518f926d1c}{public Lean source}
at commit \texttt{42af1de59e5117823a4727330ca893518f926d1c}
uses Lean 4.36.0 and Mathlib
\texttt{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}.
It groups modules by topic and certificate family. In the solution,
ordinary universal quantifiers replace the extended binder in the
problem statement. Lean checked the two propositions to be
definitionally equal. For a local build, use a fresh checkout of
this commit, retain the package lock and run
\texttt{lake exe cache get}, \texttt{lake build Challenge} and
\texttt{lake build Erdos931}. The two placeholders in
\texttt{Challenge.lean} specify the targets for comparison.
The proof resides in the separate solution library.

The \href{https://github.com/OctantFoundry/erdos-931-lean/actions/runs/52116591511}{contributor-side advisory workflow}
for the final commit accepted the default Lean kernel check, but
its two con-ron attempts exceeded the available time limits.
The separate \href{https://github.com/PalomarRegistry/PalomarSubmission/actions/runs/52223533216}{official Palomar mechanical verification}
completed successfully on 28 December 2026 using the pinned source.
Both the Lean kernel and con-ron accepted the proof; the additional
NanoDa check reported a stack overflow, classified as a non-blocking
warning by the verifier. This is independent machine verification
of the checked statement, not human peer review. As of 29 December
2026 the automated editorial review remains queued and no Palomar
registration identifier has yet been assigned.

\section{Questions suggested by the method}
\begin{question}
For prescribed labels and pole-order ratios, what is the least
jet order sufficient for interpolation? Could the triple case be
proved uniformly by lower-order jets?
\end{question}
\begin{question}
Which finite-label configurations beyond arithmetic progressions
force rigidity? Can their incidence geometry predict the
interpolation rank? Example~\ref{ex:nonap} rules out a
cardinality-only formulation of the present result.
\end{question}
\begin{question}
Can a uniform characteristic-zero rank criterion replace the
interval tables? Can one package the surface-free geometric
reductions used in the formal proof into a comparably short
written argument?
\end{question}
\begin{question}
For what other arithmetic problems with shared truncated boundary
can one first prove fixed-curve finiteness by this method?
Can an arithmetic argument remove the general height input?
\end{question}

\appendix
\section{The arithmetic-specific geometric reductions}
\label{app:reductions}
\input{modules/comparable}
\input{modules/upper-endpoint}

\input{modules/lower-endpoint}
\input{modules/length-bound}
\input{modules/integer-ratio}
\section{Why local and support information is insufficient}
\label{sec:obstacles}
The following obstructions motivate the auxiliary differential
rather than constituting counterexamples to our theorem.
They illustrate three distinct losses of information. A table of
local multiplicities does not specify the genus of a curve; a long
expansion at infinity does not specify its finite fibers; and a
local disc does not specify how derivative orders are distributed
over the remaining discs. In each case the issue is not merely
that a chosen numerical bound could be sharpened. There are
families or actual local configurations on which the proposed
weaker conditions hold. The common feature of the eventual
argument is the use of a single global differential, formed
from the actual pair of maps.

\subsection{Positive genus with the correct fibers}
Let $P(Z)=\prod_{j=0}^3(Z-j)$, $A=P(X)$, $B=P(Y)$.
For $s\geq1$ write $9i=4a_i+r_i$, $0\leq r_i<4$.
The family
\[
 \Phi_\lambda=\sum_{i=0}^{4s}(-1)^i \binom{4s}{i}
       X^{r_i}A^{a_i}B^{8s-2i}
        -A^7B^{8s-7}Y^3+\lambda A^{7s}B^s
\]
has, for generic $\lambda$, a single branch at infinity with
orders $(32s,36s)$. The two quadruple label preimages coincide,
and each grid cell has $7s$ branches of multiplicities $(1,1)$
and $s$ of $(1,2)$. Both fiber averages are uniform, but the
normalization has genus $56s^2+36s+1$. Even the full-boundary
surface inequality evaluated on the hypothetical genus-zero
allocation does not exclude these numerical data.

There is a useful way to quantify the missing genus information.
For this branch distribution, write $E_{\infty}$ for the excess
coincidence at infinity, $E_{\mathrm{grid}}$ for the excess contact
order between branches at marked grid points, and
$E_{\mathrm{off}}$ for the excess conductor contribution at the other
finite points, relative to the lower bounds for these contributions.
All three are nonnegative. The divisor of the partial derivative
of the image equation, together with Riemann--Hurwitz, gives
\[
 2g+E_{\infty}+E_{\mathrm{grid}}+E_{\mathrm{off}}
      =112s^2+72s+2.
\]
For the generic members of the displayed family the three excess
terms vanish. A rational parametrization with the same branch
table, if one existed, would instead have to exhaust the entire
right-hand side through additional coincidences or singularities.
Thus the table and the two fiber averages alone do not distinguish
the arithmetic normalization of genus zero from a genuine curve
of large genus. This is why the genus term in
Proposition~\ref{prop:first} is conceptually useful.

The construction and its exact genus computation are given in
Appendix~\ref{app:genus-example}; the inequality here is only the
full-boundary version, not a limit on all possible choices of boundary.

\subsection{Long expansions with primitive pseudorealizations}
For each integer $n\ge2$ put
\[
 H_4(X)=X^4-\tfrac52X^2+\tfrac9{16}.
\]
Consider monic polynomials $X,A,Y,B$ of degrees
$10n,3n,14n,5n$. The complete four-plus-three model with
these degrees and these centred labels would impose
$BH_4(X)=A(Y^3-Y)$ and hence the necessary truncation
$\deg(BH_4(X)-AY^3)\le17n$. At infinity, the latter is equivalent
to $\big((B/A)H_4(X)\big)^{1/3}-Y=O(t^{-14n})$, choosing the
cube root with the leading coefficient of $Y$.

Appendix~\ref{app:truncation-example} constructs, for every
$n\ge2$, two families satisfying the common conditions
\[
 AB\text{ squarefree},\quad A\mid X',\quad B\mid Y',\quad
 \gcd(X',Y')=1.
\]
In the first family $\deg(BX^4-AY^3)=25n$, with coefficient
at degree $25n$ neither zero nor $5/2$. Thus
$\big((B/A)X^4\big)^{1/3}-Y$ has degree at infinity exactly $-6n$,
and even after inserting $H_4$ the polynomial difference has
degree $25n$. In the second family
$\deg(BH_4(X)-AY^3)=24n$, so
$\big((B/A)H_4(X)\big)^{1/3}-Y$ has degree at infinity exactly $-7n$.
Near the constructed points the respective truncated coefficient
spaces have dimensions $4n+1$ and $3n+1$.
Both families have primitive pairs: a nontrivial common polynomial
right factor forces a common derivative factor, and L\"uroth's
theorem (see the polynomial version in \cite[Theorem 5]{gutierrez-sevilla})
reduces a common rational intermediate field to the polynomial
case because both coordinates have a common sole pole.
This notion of a common right factor is distinct from that of a
common composite. The common-composite criterion of Beals, Wetherell and Zieve
\cite[Definitions 7.1--7.2 and Theorem 7.4]{beals-wetherell-zieve}
uses compatible multiplicity labels in addition to a common
union of complete polynomial fibers.

Thus arbitrarily long weakened truncations, with the indicated
divisibility conditions, need not force a nontrivial common right factor.
Neither family enforces the finite label fibers or satisfies the
complete truncation; they do not rule out all arguments using
expansions at infinity. The global interpolation criterion
avoids this loss by imposing conditions at the actual finite
labels and at the poles simultaneously.
Appendix~\ref{app:truncation-example} proves both deformations,
including the six modular minors that control every degree scale.

\subsection{A single non-Archimedean disc cannot decide all fibers}
Over $\CC_3$, take $2u^3=3$ and on the unit disc
\[
 F=3+T^2(T-u),\quad
 W=F(F-1)(F-2)T(T-u)(T+u),\quad G=j+\beta W.
\]
Here $j$ is any one late label and $0<|\beta|<1$. The two marked
sets coincide on this disc (with the early labels $0,1,2,3$ and the
late labels $0,1,2$). There are nine shared points of multiplicity
$(1,1)$, one of multiplicity $(2,1)$ at $T=0$, and one of
multiplicity $(1,2)$ at $T=-u$. Each early label has three roots
counted with multiplicity. This example saturates the proposed local combined-defect
inequality discussed in Appendix~\ref{app:disc-example}.
For comparison, consider the candidate lower bound on the
late derivative's zero count given there. The example
shows that the bound fails under the single-disc assumptions
alone when the additional equality of Gauss norms is omitted.
We do not assert a general conditional bound here.

It does not supply the other two late fibers or allocate the
derivative zeros outside the disc. The example therefore explains
why even a true local model is not a global model. The method of Sections~\ref{sec:first}--\ref{sec:third} is
global: one auxiliary differential accounts for all marked fibers.
Appendix~\ref{app:disc-example} gives the reductions and the precise
equality case.
\input{modules/obstruction-proofs}
\section{Finite computations and reproducibility}\label{app:checks}
The four classes of nonintegral slope constructions are listed
below. In the three-plus-three case four supports cover four open
intervals and are reused at three internal singleton parameters
with separately prescribed leading groups.
\begin{center}
\begin{tabular}{lrrrrl}
\toprule
Lengths & Length pairs & Local matrices & Open intervals
 & Singletons & Order\\
\midrule
$(3,3)$ & 1 & 4 & 4 & 3 & third\\
$(4,3)$ & 1 & 7 & 4 & 3 & second\\
$(5,3)$ & 1 & 12 & 7 & 5 & first\\
Other pairs & 250 & 292 & 282 & 10 & first\\
\midrule
Total & 253 & 315 & 297 & 21 & \\
\bottomrule
\end{tabular}
\end{center}
The $315$ local matrices therefore certify $318$ regimes.
For each length pair, sorting the listed interval ends, isolated
parameters, degree-window ends and integral slopes verifies
coverage by checking each cut point and a point in each consecutive
open segment. All nonintegral strict interior slopes are covered
exactly once. The constructions also cover 87 of the 110 integral
triples $(k,l,d)$ satisfying the strict degree window, leaving the
following 23 integral triples outside the covered regimes
(each displayed $k$ represents one triple):
\[
\begin{array}{c|c|l}
l&d& k\\\hline
3&2&5,6\\
3&3&7,8,9\\
3&4&9,10,11\\
3&5&12,13\\
3&6&14,15,16\\
3&7&17,18\\
3&8&19,20\\
3&9&21,22,23\\
3&10&24\\
4&2&7,8
\end{array}
\]
In the arithmetic-normalized setting,
Proposition~\ref{prop:integer-ratio} independently excludes
\emph{all} 110 integral triples, not just these 23. Neither the
endpoint arguments nor this separate integral-ratio reduction
are counted among the 318 regimes. The uniform interpolations
do not require bounding or enumerating individual map degrees.
\input{modules/jet-checks}

\section{The surface input and boundary-centre correction}
The present proof uses the Miyaoka--Langer inequality as stated in
Sabatino v2 \cite[Theorem 2.6, p.~9]{sabatino} in the early-length
bound and the integral-ratio degree bound. For an initial blowup centre
on the original boundary the contribution in the expansion of
v2 Proposition 3.3 should be $m_i(m_i-x_i)$, where $m_i$ is the
curve multiplicity and $x_i=2-b_i$ the boundary deficit.
In the proof of v2 Proposition 3.3, the displayed calculation of
$(E''+\widetilde D)\cdot\widetilde C$ following (3.15) omits
$\sum_{s'<i\le s}m_i$, as follows from (3.4), (3.13) and (3.14).
The correction is not a blanket subtraction at all subsequent centres. A
triangle boundary in $\PP^2$ and a different line through
one vertex gives intersection expression 1; the printed
centre contribution would give 2.
The full corrected derivation is supplied in
Lemma~\ref{lem:surface-estimate}. We refer specifically to
the v2 preprint; the final published version has not been
checked for this discrepancy. No claim is made that the
written proof in these appendices avoids this surface input.
The distinct formal route of Section~\ref{sec:lean-verification}
does not assume it.

\section*{Verification and disclosure}
The proof records include mathematical checks and exact rational and
finite-field computations, including independent AI reconstructions
of the principal matrix computations. The general height result and
the vector-bundle inequality stated in Sabatino v2, Theorem 2.6,
remain cited inputs to the written argument. The machine-checked
proof of the full statement is described separately in
Section~\ref{sec:lean-verification}.

\noindent\textit{Contributions and AI disclosure.}
Wen Zhang selected the problem, guided the research strategy,
coordinated checks, and set the objective of deriving structural
proofs rather than exhaustive certificates. The mathematical
arguments and text were generated primarily by AI, using OpenAI
GPT and Codex (including GPT-6.3 Astra and lighter Astra models,
with ChatGPT and Dot). Anthropic Claude Opus and Google Gemini
assisted independent AI checks. Gemini Helium, DeepSeek and Claude Sonnet
also assisted the Lean formalization, including certificate
generation, compatibility work and verification. The local
end-to-end formal proof was assembled and replayed using Codex
with multiple AI agents. AI-assisted mathematical review and
Lean kernel checking are distinct forms of verification.
No part of the mathematical proof is claimed to have been checked
and understood by a human. There has been no external human peer review.

\section*{Acknowledgments}
The author thanks Dayan Pan (ORCID:
\href{https://orcid.org/0009-0008-7712-8658}{0009-0008-7712-8658})
for covering the ChatGPT subscription costs incurred in this research.

\bibliographystyle{plain}
\bibliography{references}
\end{document}

%% file: modules/normalization.tex
\subsection{Normalization}
\label{subsec:normalization}

\begin{lemma}[From infinitely many integer pairs to a common parameter]
\label{lem:normalization}
If there are infinitely many points of $\Ts_{k,l}$ on a fixed
plane algebraic curve, then, after passing to an infinite
subsequence, the two coordinates are nonconstant
$F,G\in\QQ(t)$ with $\CC(F,G)=\CC(t)$.
They have the same pole set $\Bs$ of size $b=1$ or $2$,
consisting of real points. Each pole has orders $M/b,D/b$
respectively, where $M=\deg F$ and $D=\deg G$. If
\[
 I_0=\{0,-1,\ldots,1-k\},\quad
 J_0=\{0,-1,\ldots,1-l\},
 \quad I'=F^{-1}(I_0),\quad J'=G^{-1}(J_0),
\]
then $\#(I'\triangle J')\leq 2-b$. Along the subsequence,
$x,y\to+\infty$ at a common real pole, and
$y\sim c x^{D/M}$ for some $c>0$ with $D/M\geq1$.
\end{lemma}
\begin{proof}
An irreducible complex component containing infinitely many
of the pairs is defined over $\QQ$. Indeed, let its irreducible
equation have total degree $d$. In the space of polynomials of
degree at most $d$, vanishing at all these rational points is
a system of rational linear equations. Finitely many independent
rows define its kernel. By B\'ezout this kernel over $\CC$ is
one-dimensional, spanned by the component equation.
A rational basis vector therefore defines the same component.
A fixed value of $x$ admits only finitely many $y$: both $y$
and $y+1$ are positive integers supported on the fixed primes
of $U_k(x)$, so $(y+1)-y=1$ is an $S$-unit equation.
A fixed value of $y$ bounds $x$ by the ordering.
The classical $S$-unit theorem \cite[Summary, pp.~xi--xii]{evertse-gyory}
makes both projections
nonconstant, and we can take a subsequence with both coordinates
tending to $+\infty$.

Let $C$ be the smooth projective normalization of the component.
Discard its finitely many singular image points; the remaining
rational points lift uniquely to $C(\QQ)$. Write $F,G$ for the
two projections. Delete from $C$ the union of the poles of
$F,G$ and the symmetric difference $I'\triangle J'$. This is
a finite Galois-invariant set of geometric points. It is
nonempty because the projections are nonconstant.

Here is the integrality argument for this particular boundary.
Choose a number field over which all of these geometric points
and all points of $I'\cup J'$ are rational. Spread out the
smooth curve, the coordinate maps to $\PP^1$, and the marked
sections over the ring of $S$-integers of that field, enlarging
the finite set $S$ so that the model is smooth, the maps are
morphisms, and distinct points in the finite list have disjoint
reductions. The label values are also distinct within each
progression outside $S$. By properness a rational point
extends locally at each remaining finite place. Its reduction
cannot meet a pole of either coordinate, since $F,G$ are
integers there. If it meets a mark belonging only to $I'$,
its image under $F$ reduces to a label in $I_0$. Its image
under $G$ does not reduce to any label in $J_0$: the finitely
many nonzero values $G(a)-j$ at these unmatched marks are
units after enlarging $S$, with the analogous statement for
the other side. Thus the underlying rational prime would
divide just one of $U_k(x),U_l(y)$. This contradicts shared
prime support. The case of a mark that is itself a pole
has already been excluded. The lifted points are therefore
$S$-integral on the indicated punctured curve.
By Siegel's theorem \cite[Section D.9]{silverman}
(see also \cite[Theorem 1.1 and preceding discussion]{alvanos-bilu-poulakis}),
infinitely many such points require
genus zero and at most two deleted geometric points.
A rational point on $C$ identifies $C$ with $\PP^1$ over $\QQ$.
Birationality of normalization gives $\CC(F,G)=\CC(t)$.

Compactness of $\PP^1(\mathbb R)$ gives a limiting real
parameter. Since both positive coordinates tend to infinity,
that parameter is a pole of both maps.
If the union of poles has size one it is rational by
Galois invariance, and moving it to infinity makes both
maps polynomials. Suppose instead that the union has size
two. If both poles are rational, a rational change of
coordinate puts them at $0,\infty$. Then $F,G$ are Laurent
polynomials with rational coefficients, and for $t\ne0,\infty$
integrality forces $v_p(t)$ to lie in a bounded interval at
each prime $p$. To see the upper bound, use a Laurent
polynomial with a pole at zero. When $v_p(t)$ is sufficiently
large, its term with least exponent has uniquely least
valuation, which is negative. For the lower bound use a
map with a pole at infinity and its greatest exponent.
Outside the finitely many primes in the coefficient
denominators or the two relevant leading coefficients,
the bounds are both zero. Only finitely many rational
$t$ are possible: their signed prime factorizations have
bounded exponents on a fixed finite set. This argument
even allows the two poles to belong to different maps.

The remaining two-pole case consists of quadratic conjugates.
They are real, since one of them is the real limiting
parameter. Galois invariance forces both poles to belong
to each map and forces its two pole orders to agree.
In either case we have common poles; these cannot be
finite marks, so the bound on the deleted set gives
$\#(I'\triangle J')\leq2-b$. A local expansion at the
limiting real pole yields $y\sim c x^{D/M}$ with $c>0$.
Since $y\geq x+k$, the exponent is at least one.
\end{proof}

This lemma uses the ordinary Siegel and $S$-unit theorems but
neither the general height input nor any surface inequality.
All subsequent changes of target coordinates merely rewrite
the two label sets; comparisons of the sizes of the original
blocks refer to the original coordinates.

\begin{lemma}[The degree-ratio interval]\label{lem:ratio-window}
Under Lemma~\ref{lem:normalization}, put $z=D/M$. Then
\[
 \max\{1,(k-1)/l\}\leq z\leq k/(l-1).
\]
At the upper endpoint the early marked points are all simple,
all are shared, and all nonpolar ramification of $G$ is marked.
There are exactly $2-b$ late-only marks. At equality $D/M=(k-1)/l$ the same assertions hold with the roles reversed.
\end{lemma}
\begin{proof}
Riemann--Hurwitz gives $2M-2$ total ramification for $F$,
of which the poles consume $M-b$. Each finite marked
point of multiplicity $e$ consumes $e-1$ of the remaining
$M+b-2$. Consequently
\[
 (k-1)M+2-b\leq\#I'\leq kM,\quad
 (l-1)D+2-b\leq\#J'\leq lD.
\]
Together with the symmetric-difference bound this yields,
for example,
\[
 (l-1)D+2-b\leq\#J'\leq\#I'+2-b\leq kM+2-b.
\]
The other inequality follows by exchanging the maps;
$z\geq1$ comes from the real ordering. At equality each
inequality in the corresponding chain is an equality.
In particular the entire discrepancy $2-b$ is on the
late side at the upper endpoint, and conversely at the
lower endpoint.
\end{proof}

%% file: modules/jet-first.tex
\section{Weighted logarithmic-jet interpolation}
\label{sec:first}

The central idea is to prescribe both the behaviour at the actual
finite labels and the leading term at the common poles. The same
auxiliary differential is used at every point; in particular,
its coefficients do not depend on the degree or on the ramification
table of the pair under consideration.

Let $F,G$ be nonconstant meromorphic functions on a smooth connected
projective complex curve of genus $g$, with common pole set $\Bs$.
Use affine changes of the two target coordinates to put the labels
in the form
\[
 I=\{1-k,3-k,\ldots,k-1\},\qquad
 J=\{1-l,3-l,\ldots,l-1\}.
\]
Write $H(X)=\prod_{i\in I}(X-i)$,
$L(Y)=\prod_{j\in J}(Y-j)$, and
\[
 \omega=\frac{\dd F}{H(F)},\qquad
 \theta=\frac{\dd G}{L(G)},\qquad R=\theta/\omega,\qquad
 j_*=\#(F^{-1}(I)\triangle G^{-1}(J)).
\]
At a shared mark with labels $(i,j)$ and respective multiplicities
$x,y$, a local parameter $\tau$ gives
\[
 \omega=\left(\frac{x}{H'(i)\tau}+O(1)\right)\dd\tau,\qquad
 \theta=\left(\frac{y}{L'(j)\tau}+O(1)\right)\dd\tau,\qquad
 R=\frac{yH'(i)}{xL'(j)}+O(\tau).
\]
The ratio remembers both the actual labels and the ratio of the
two multiplicities at the same point. It is this value, rather
than a free interpolation parameter, that determines the centre
in the third variable.

\begin{proposition}[First-order interpolation criterion]\label{prop:first}
Suppose the orders of $F,G$ at each common pole $Q$ are
$m_Q,z_Qm_Q$, where $z_Q$ belongs to an interval or singleton
$\mathcal Z\subset\mathbb R_{>0}$. Fix positive integers $n,A,B$.
Let $P(X,Y,Z)$ use only monomials $X^uY^vZ^s$ with nonnegative
exponents and $s\le n$. Give such a monomial the weight pair
\[
 e=u+(k-1)s,\qquad h=v-(l-1)s .
\]
Suppose a distinguished monomial of coefficient one, with weights
$(E,C_0)$, is strictly dominant:
\begin{equation}\label{eq:firstweights}
 e+zh<E+zC_0<(k-1)n-kA-lBz\quad(z\in\mathcal Z),
\end{equation}
where the first inequality is required only for the other monomials.
Expand at each label cell
$P=\sum_{r,d}(X-i)^r(Y-j)^d P_{rd}^{ij}(Z)$.
For every pair of coprime positive integers $x,y$, require
\begin{equation}\label{eq:firstjets}
 \ord_{Z=yH'(i)/(xL'(j))}P_{rd}^{ij}(Z)
       \ge \big(n-(A+r)x-(B+d)y\big)_+ ,
\end{equation}
where $(a)_+=\max(a,0)$ and the zero polynomial has infinite
order. Then
\begin{equation}\label{eq:firstdivisor}
 n(2g-2+\#\Bs+j_*)\ge
 \sum_{Q\in\Bs}m_Q\big((k-1)n-kA-E-(lB+C_0)z_Q\big)>0 .
\end{equation}
\end{proposition}
\begin{proof}
The $n$-differential $\Psi=\omega^nP(F,G,R)$ is regular
away from the poles and marked points, even at zeros of $\omega$:
each summand has the form $F^uG^v\omega^{n-s}\theta^s$.
At an exclusive mark it has order at least $-n$. At a shared
mark, if $(x,y)$ are the actual multiplicities, divide them
by their common factor to apply \eqref{eq:firstjets}. The centre
is unchanged, and the required vanishing order for the reduced
pair is at least that for the actual pair. Every Taylor summand
therefore has order at least $n-Ax-By$ before multiplication
by $\omega^n$, giving $\ord\Psi\ge-Ax-By$.

At a common pole write $F\sim a\tau^{-m}$,
$G\sim c\tau^{-zm}$. Then
\[
 \omega\sim-mF^{-(k-1)}\frac{\dd\tau}{\tau},\qquad
 R\sim zF^{k-1}G^{-(l-1)}.
\]
The actual leading term of a column is
$z^sF^eG^h$. Strict dominance in \eqref{eq:firstweights}
prevents cancellation, so $\Psi$ is nonzero and its order at
this pole is exactly $m((k-1)n-E-zC_0)-n$.
Summing all orders and using
$\sum x\le k\deg F$, $\sum y\le l\deg G$ over the shared points,
together with
$\deg F=\sum_Q m_Q$ and $\deg G=\sum_Q z_Qm_Q$, gives
\eqref{eq:firstdivisor} from $\deg\operatorname{div}\Psi=n(2g-2)$.
\end{proof}

When $g=0$ and $j_*\le2-\#\Bs$, the left side of
\eqref{eq:firstdivisor} is nonpositive. One polynomial $P$
therefore excludes an entire interval of ratios and
all admissible ramification configurations. Notice that only
$Ax+By<n$ and $r+d<n-A-B$ can produce nontrivial
conditions in \eqref{eq:firstjets}. This is why the search for
a uniform differential reduces to finite linear algebra.

\subsection{Reflection and the two ends of the three-label set}
\label{subsec:bernstein}

Restrict the columns to $e\equiv E$, $h\equiv C_0\bmod2$.
Since $H'(-X)=(-1)^{k-1}H'(X)$ and similarly for $L$,
reflection of the first target and simultaneous replacement
$Z\mapsto(-1)^{k-1}Z$ multiply $P$ by $(-1)^E$.
The second reflection has the corresponding property with
$C_0$. Thus we need only the nonnegative labels $i,j$.
At $i=0$ the parity-forced zero coefficients may be omitted:
only $r\equiv E\bmod2$ are needed. Likewise at $j=0$
only $d\equiv C_0\bmod2$ are needed. These omissions
do not remove any independent vanishing requirement.

The late length $l=3$ benefits from an additional change of
basis. Set $\epsilon=C_0\bmod2\in\{0,1\}$; restrict
$v\le2V+\epsilon$ for a nonnegative integer $V$, and put
$U=Y^2/4$. Write
\begin{equation}\label{eq:firstbernstein}
 P=Y^\epsilon\sum_{a=0}^V U^a(1-U)^{V-a} B_a(X,Z).
\end{equation}
These basis polynomials span exactly the permitted $Y$-parity
subspace: the monomial $Y^{2q+\epsilon}$ contributes
$4^q\binom{V-q}{a-q}$ to $B_a$ for $q\le a$, and zero
otherwise. This follows by expanding
$U^q(U+1-U)^{V-q}$, and the resulting triangular
basis change has nonzero diagonal entries.

For each $(i,r,a)$ impose \eqref{eq:firstjets} on
$[(X-i)^r]B_a$ at the two label-and-order pairs
\begin{equation}\label{eq:firstbernorders}
 (j,d)=(0,2a+\epsilon),\qquad (2,V-a).
\end{equation}
Indeed, these are the starting orders of the corresponding
basis factor at $Y=0,2$. For a fixed Taylor order $d$
of $Y-j$, only factors whose starting orders are at most $d$
can contribute. The required order in $Z$ decreases as $d$
increases, so all contributions satisfy the original condition.
The condition at $-2$ follows by reflection.

We emphasize that this basis change concerns the finite
conditions, not the pole weights. Every column of $P$ is still
chosen in the original monomial basis subject to
\eqref{eq:firstweights}. Treating the individual $B_a$ as
independent lower-weight columns would not preserve the pole
condition.

\section{How label diagonals force compatibility}
\label{sec:rank}

Let $U_0$ denote the integer matrix of lower columns after
clearing denominators in the conditions just described, and
let $v_*$ be the column belonging to the specified leading
monomial. If there are $N_0$ rows, a sufficient certificate is
\begin{equation}\label{eq:first-rank}
 \rank_{\QQ}[U_0\mid v_*]\le N_0-\lambda
                       \le \rank_{\mathbb F_p}U_0
\end{equation}
for some prime $p$ and a nonnegative integer $\lambda$.
Indeed reduction can only lower the rational rank. The chain
of inequalities forces equality of the two rational ranks,
so $U_0$ spans $v_*$ over $\QQ$. Choosing the opposite
coefficients in the lower columns gives a polynomial with
leading coefficient one in the kernel of the finite conditions.
Merely solving the equations modulo a prime would not imply
the corresponding rational solvability. The upper bound in
\eqref{eq:first-rank} must include the leading column.

Here is where the actual arrangement of the labels, rather
than the number of labels alone, gives additional structure.
We will obtain the integer $\lambda$ from the Taylor data
along a line. Take $l>3$ in the following two arguments,
where we use the uncombined ordinary Taylor conditions.
Put
\[
 T_0=n-A-B>0,\qquad
 W_0=\max_{(u,v,s)}(u+v+(k-l)s),
\]
with the maximum over the lower columns and the leading one.

View the $N_0$ output coordinates as an abstract vector space
of arbitrary Taylor coefficients. On a selected simple-simple
cell $(x,y)=(1,1)$, these coordinates give all Taylor data
of total order $<T_0$ after removing parity-forced zeros.
If a block with fixed $(i,j,r,d)$ has been replaced by all
$n+1$ coefficients of the polynomial in $Z$, the change to
the desired Taylor centre and truncation is a surjection on
the needed coefficients. Different such blocks are independent.
This is valid because the degree in $Z$ is at most $n$.
(The full-coefficient replacement is justified when the sum
of required orders exceeds $n$: for fixed $(i,j,r,d)$ the
centres for distinct coprime multiplicity pairs are distinct.)
Undoing the scalar row normalizations does not affect
dimension or surjectivity.

Thus extraction of those formal data gives a surjection
from the full output space onto the selected Taylor space.
For an actual output subspace $V_0\subset B_0$ and such a
projection $\pi$, the identity
\[
 \operatorname{codim}_{B_0}V_0=
 \operatorname{codim}_{\pi B_0}(\pi V_0)
 +\operatorname{codim}_{\ker\pi}(V_0\cap\ker\pi)
\]
shows that any codimension found in the selected data
also holds in the full output. We always take $V_0$ to
include the output of the leading column.

\subsection{Equal lengths: transverse data on the diagonal}

For $k=l>3$, we have $H=L$. The simple-simple cells
$(i,i,1)$ lie on the actual label diagonal. Define
\[
 Q_{pq}(t)=[a^p c^q]P(t,t+a,1+c),\qquad h_{pq}=T_0-p-q
 \quad(p+q<T_0).
\]
By the affine substitution $(X,Y,Z)=(t,t+a,1+c)$
in the Taylor expansion at each positive diagonal label,
the full truncated Taylor data are equivalent to the first
$h_{pq}$ Taylor coefficients of each $Q_{pq}$ at that
label. The change of variables has invertible linear part,
so the resulting coordinates for distinct $(p,q)$ are
independent in the formal output space. There are
$\lfloor k/2\rfloor h_{pq}$ of them for a given $(p,q)$.

For odd $k$, first restrict the actual image to the kernel
of its data at $(0,0,1)$. The corresponding formal zero-label
coordinates (even after the parity omissions) can contribute
at most their number to the image dimension. By the
codimension identity it suffices to bound codimension in
the remaining positive-label data on this kernel. Now the
entire truncated Taylor expansion at $(0,0,1)$ is zero,
since the omitted terms were identically zero already.
It follows that $t^{h_{pq}}\mid Q_{pq}(t)$.
For even $k$ this additional divisibility is unnecessary.
In both cases $\deg Q_{pq}\le W_0-p$ and the powers have
parity $E+C_0-p$; the latter assertion follows because for
$k=l$ the parity of $u+v$ is $E+C_0$.
The number of possible coefficients is bounded by
\[
 d_{pq}=\#\{d\in\ZZ:(k\bmod2)h_{pq}\le d\le W_0-p,\
                         d\equiv E+C_0-p\pmod2\}.
\]
Consequently the rational codimension is at least
\begin{equation}\label{eq:firstequal}
 \lambda=\sum_{p+q<T_0}
       \big(\lfloor k/2\rfloor h_{pq}-d_{pq}\big)_+ .
\end{equation}
We do not assume that different $Q_{pq}$ can actually
be chosen independently: the sum of their individual
dimension bounds is an upper bound, which is all that
is required.

\begin{example}[Eighteen forced dependencies for four labels]\label{ex:rank}
For $(k,l)=(4,4)$ and $1<z<7/6$, take
$(n,A,B)=(12,3,2)$, $(E,C_0)=(26,-10)$.
Then $T_0=7$, $W_0=16$, and the positive deficits
in \eqref{eq:firstequal}, summed over $q$, are
$9,6,2,1$ for $p=0,1,2,3$ and zero thereafter.
There are 472 rows and only 459 lower columns.
Nevertheless the augmented rational rank is at most
$472-18=454$. Elimination modulo 1009 (also modulo
1013) gives lower-column rank 454, proving
\eqref{eq:first-rank}. A naive comparison between the
number of equations and the number of unknowns would
have overlooked this valid interpolation.
\end{example}

\subsection{Lengths differing by one: a shifted diagonal}

For $k=l+1$ and $l>3$, the centered label polynomials
satisfy $H(t+1)=(t+k)L(t)$. At every late label $j$,
the simple-simple centre is $(j+1,j,j+k)$, on the
line parameterized by $(t+1,t,t+k)$. Under reflections
the representative cells are distinct, since the pair
$(|j|,|j+1|)$ determines $j$ uniquely. The selected
Taylor data can therefore be independently restricted
along the line; the actual output is the truncated
Taylor data of
\[
 Q(t)=P(t+1,t,t+k),\qquad \deg Q\le W_0 .
\]

At a cell with both labels nonzero, the restriction
onto the first $T_0$ univariate coefficients is
surjective in the formal output (use powers of the
first coordinate increment). There is exactly one
cell with a zero label, either $j=0$ or $j=-1$.
If the exponent parity of the zero-label variable is
even, the powers of the other coordinate increment
give all $T_0$ coefficients. If it is odd, the constant
term is forced to vanish, and products of the
zero-label variable with powers of the other local
increment give orders $1,\ldots,T_0-1$. The polynomial
$Q$ itself has the same forced zero at that label,
so its coefficient-space dimension also decreases
by one. Thus the lower bound on the codimension is
the same in both cases:
\begin{equation}\label{eq:firstshifted}
                  \lambda=(lT_0-W_0-1)_+.
\end{equation}
For instance, the five-plus-four interval $1<z<4/3$
has $W_0=25,T_0=7$, giving two dependencies.

In all other cases we may set $\lambda=0$; in particular
we do not apply the preceding projection arguments to
the merged Bernstein conditions for late length three.
Those systems use a full-row-rank check.

\begin{proposition}[First-order constructions]\label{prop:first-range}
Assume the geometric setting of Theorem~\ref{thm:rigidity}:
nonconstant maps on $\PP^1$, distinct arithmetic labels,
$b\in\{1,2\}$ common poles with ratio $z=D/M$ at each
pole, and $j_*\le2-b$. Let $4\le k\le24$, $3\le l\le k$,
and $(k,l)\ne(4,3)$. Then no noninteger ratio satisfies
\[
             \max\{1,(k-1)/l\}<z<k/(l-1).
\]
\end{proposition}
\begin{proof}
Use the parameters in Appendix~\ref{app:jet-first}.
There are twelve systems for $(5,3)$, and 292 for the other
250 length pairs. Each row specifies the slope interval
(or a singleton), the polynomial support, the finite Taylor
conditions, and the rational rank criterion. The strict
inequality on the right of \eqref{eq:firstweights} is checked
as an affine function of $z$; the first inequality is part of
the column definition. The rank bounds
\eqref{eq:firstequal} and \eqref{eq:firstshifted}, when needed,
supply the characteristic-zero upper bound. Exact reduction
and elimination over the stated finite fields gives the
matching lower ranks, hence \eqref{eq:first-rank}.
The interval and isolated-point coverage is recorded and
checked by exact rational comparisons in the appendix.
Proposition~\ref{prop:first} then gives the contradiction.
\end{proof}

For example, the ninth system for five against three,
on $11/6<z<2$, takes $(n,A,B)=(21,6,3)$ and
$(E,C_0)=(52,-8)$. The specified monomial is
$X^{36}Z^4$. The right-hand coefficient in
\eqref{eq:firstdivisor} is $2-z$. The tenth system
on $2<z<9/4$ gives $z-2$. No uniformly positive
margin as $z$ tends to two is needed; the integral
ratio itself is covered by the separate arithmetic
normalization arguments.

%% file: modules/jet-second.tex
\section{Second order: four labels against three}
\label{sec:second}

The first-order residue ratio captures a local value but not
the first derivative of that value along the same point.
Introduce one additional jet. For four against three, normalize
\[
 I=\{-3,-1,1,3\},\quad J=\{-2,0,2\},\quad
 H=X^4-10X^2+9,\quad L=Y^3-4Y
\]
and write $Z=\theta/\omega$, $W=\dd Z/\omega$.
At a shared point of orders $x,y$, put
$\eta=H'(i)$, $z_0=y\eta/(xL'(j))$. If the first
term of $Z-z_0$ is $a_1\tau$, then
\begin{equation}\label{eq:secondlocal}
 Z=z_0+a_1\tau+O(\tau^2),\qquad
 W-\frac{\eta}{x}(Z-z_0)=O(\tau^2).
\end{equation}
The coefficient $a_1$ is not known, but the first-order
relation between $Z$ and $W$ is known. This lets us
impose weighted Taylor conditions with the two weights
$1,2$ instead of independent order-one conditions.

Take positive integers $n,A,B$ and use
$\Psi=\omega^n P(F,G,Z,W)$, where $P$ uses columns
$X^uY^vZ^sW^t$ with nonnegative exponents and
$s+3t\le n$. In a local parameter,
$\omega=o\,\dd\tau,\theta=p\,\dd\tau$ gives the Wronskian
\[
              \omega^3W=(op'-po')(\dd\tau)^3 .
\]
Thus each summand can be expressed as
$F^uG^v\omega^{n-s-3t}\theta^s(\omega^3W)^t$.
It is regular at ordinary points, including zeros of $\omega$,
and at an exclusive mark its order is at least $-n$:
one of $o,p$ has at most a simple pole, the other is
regular, and the bracket has order at least $-2$.

\subsection{A second-order criterion including unreduced multiplicities}

Write $P_{rd}^{ij}(Z,W)$ for the coefficient of
$(X-i)^r(Y-j)^d$ in the expansion of $P$.
For every pair of coprime positive integers $x,y$, put
$K=(A+r)x+(B+d)y$, and require
\begin{equation}\label{eq:secondjets}
 [a^c b_1^f]P_{rd}^{ij}\left(z_0+a,\frac{\eta}{x}a+b_1\right)=0
            \quad(c+2f<n-K).
\end{equation}
This suffices for $\ord\Psi\ge-Ax-By$ at the corresponding
shared point by \eqref{eq:secondlocal}.
The issue of a common factor in the actual multiplicities
requires a separate argument: the coefficient $\eta/x$ in
the linear relation changes if both multiplicities change.
Suppose the actual orders are $gx,gy$ for some integer $g\ge2$.
The centre $z_0$ is unchanged, and the actual
$a=Z-z_0$, $b_1=W-(\eta/x)a$ both have order at least one.
Every transformed monomial has $c+3f\le n$, since the
original columns satisfy $s+3t\le n$. For any surviving
monomial, \eqref{eq:secondjets} gives
\[
 c+f=2(c+2f)-(c+3f)\ge n-2K\ge n-gK .
\]
Hence the contribution of the finite increments and the
two jet variables has order at least $n-A(gx)-B(gy)$
before multiplying by $\omega^n$. This proves the same
estimate for all actual multiplicities.

At a pole of orders $m,zm$, with
$F\sim\alpha\tau^{-m}$ and $G\sim\beta\tau^{-zm}$,
\begin{align*}
 \ord\omega&=3m-1,\\
 Z&=\tau^{-(3-2z)m}(z\alpha^3\beta^{-2}+O(\tau)),\\
 W&=\tau^{-(6-2z)m}((3-2z)z\alpha^6\beta^{-2}+O(\tau)).
\end{align*}
Consequently give a column weight pair
$e=u+3s+6t,\ h=v-2s-2t$ and require the distinguished
column of coefficient one, with $t=0$ and weights
$(E,C_0)$, to satisfy
\begin{equation}\label{eq:secondweights}
                 e+zh<E+zC_0<3n-4A-3Bz.
\end{equation}
As before the first inequality concerns only lower columns.
There is one useful exception: at the singleton $z=3/2$,
columns with $t>0$ may tie the first inequality.
The leading coefficient of $W$ then vanishes, so each such
column has actual order at least one unit higher than the
distinguished term. It still cannot cancel that term.
Thus $\Psi$ is nonzero and has order exactly
$m(3n-E-zC_0)-n$ at every pole. For a constant ratio $z$
across all common poles, summing orders proves
\begin{equation}\label{eq:seconddivisor}
 n(2g_0-2+b+j_*)\ge
 M\big(3n-4A-E-(3B+C_0)z\big)>0 ,
\end{equation}
where $g_0$ denotes the genus. This is a contradiction when
$g_0=0$ and $j_*\le2-b$.

\subsection{Rational rank bounds for the second-order data}

Use the parity conditions $e\equiv E,h\equiv C_0\bmod2$.
Reflection of $X$ changes $Z$ to $-Z$ but leaves $W$
unchanged; reflection of $Y$ leaves both jet variables
unchanged. The linear relation \eqref{eq:secondlocal}
and the Taylor conditions transform accordingly.
We therefore restrict to $i=1,3$ and $j=0,2$.
The Bernstein change of basis
\eqref{eq:firstbernstein} and starting-order rule
\eqref{eq:firstbernorders} apply without change, now
with coefficients in $\QQ[X,Z,W]$. Denote
$C_{irm}=[(X-i)^r]B_m$. Each block of output for $C_{irm}$
consists of the conditions \eqref{eq:secondjets} from
the two label-and-order choices
$(0,2m+\epsilon)$ and $(2,V-m)$. All pole constraints
are still imposed on the original columns.

To bound the rational rank, first allow $C_{irm}$ to be
an arbitrary polynomial in $Z,W$ subject only to
$s+3t\le n$. Put $N=\lfloor n/3\rfloor$, and for each
centre let $h'=n-(A+r)x-(B+d)y>0$. For an integer
$0\le q\le N+1$, separate monomials whose $W$-exponent
is less than $q$ from those divisible by $W^q$.
The former subspace has dimension
$\sum_{t=0}^{q-1}(n-3t+1)$. In the latter subspace,
$W^q$ has weighted order at least $q$ at every centre
under the substitution of \eqref{eq:secondjets}.
The remaining factor only needs its coefficients of
weighted order $<h'-q$ in order to determine the required
output. Its exponent in $b_1$ is at most $N-q$.
It follows that each block has output rank at most
\begin{equation}\label{eq:secondblockrank}
 \min_{0\le q\le N+1}
 \left\{\sum_{t=0}^{q-1}(n-3t+1)
       +\sum_{j,x,y}\sum_{f=0}^{N-q}(h'-q-2f)_+\right\}.
\end{equation}
The second sum runs over the two start-order choices
and their relevant coprime pairs; an empty sum is zero.
This bound concerns the image including the leading column.
Let $R_0$ be the sum of these block bounds.

For six of our seven choices of parameters, $R_0$
already equals the lower-column rank modulo 1009.
The first choice needs one further rational relation.
Here $(n,A,B,V,\epsilon)=(15,2,4,6,1)$, so $T_0=9$.
Use the actual line of rational maps $F=w+1,G=w$.
Since $H(w+1)=(w+4)L(w)$, its jet coordinates are
\begin{equation}\label{eq:secondline}
           (X,Y,Z,W)=(w+1,w,w+4,H(w+1)).
\end{equation}
The maps in \eqref{eq:secondline} are only used to
construct a relation on the interpolation output space;
we do not claim that their ratio is in the desired open
interval. The three late labels $w=-2,0,2$ give
shared simple-simple points. Put $Q(w)$ equal to the
restriction of $P$ to \eqref{eq:secondline}.

The first nine Taylor coefficients at each of the three
points (omitting the forced constant term at zero,
since $Y^\epsilon=Y$) are linear functions of the
individual block outputs. Indeed, for $x=y=1$ and
$w=j+\delta$, reflect the first target if necessary
to $i=|j+1|$ with $\sigma=\operatorname{sgn}(j+1)$.
In the representative cell $X-i$ and $Z-z_0$ are
both $\sigma\delta$, and $W=H(i+\sigma\delta)$.
Then $W-\eta\sigma\delta=O(\delta^2)$.
Only Taylor coefficients of weight $c+2f<9-r-d$
from a block with starting order $r+d$ are needed.
The negative late label is also reflected, as allowed
above. The selected Taylor data thus define a linear
map on the direct sum of the \emph{actual} block
output spaces.

On this direct sum consider the functional
\begin{equation}\label{eq:secondresidue}
               \sum_{j=-2,0,2}\operatorname{Res}_{w=j}
                             \frac{Q(w)\dd w}{L(w)^9}.
\end{equation}
It is nonzero before the global column restrictions:
independently choose the block $C_{3,8,6}=1$ and
all other blocks zero. Its effect is only the coefficient
of order eight at $w=2$, which is 2. The residue
in \eqref{eq:secondresidue} is then $2/8^9$.
This choice uses actual block output (the constant
polynomial in that block satisfies its degree constraint).
On the global columns, including the leading one,
$u+v+s+4t\le25$, so $\deg Q\le25$.
The differential in \eqref{eq:secondresidue} has
denominator of degree 27 and is regular at infinity.
Its residues therefore sum to zero. The nonzero functional
cuts the sum of the block dimensions by at least one.
Thus the rational augmented rank is at most $R_0-1$.
The relation uses a single common line through all three
actual simple-simple label centres.

\begin{proposition}[Four-plus-three rigidity]\label{prop:four}
Assume the geometric setting of Theorem~\ref{thm:rigidity}
with $(k,l)=(4,3)$: nonconstant maps on $\PP^1$, distinct
arithmetic labels, $b\in\{1,2\}$ common poles with the same
ratio $z=D/M$ at each, and $j_*\le2-b$. Then $1<z<2$
is impossible, including the nonintegral singleton parameters.
\end{proposition}
\begin{proof}
Appendix~\ref{app:jet-second} gives the seven systems:
four open intervals and three internal singleton values.
The rational augmented rank in each case is bounded
by \eqref{eq:secondblockrank}, with the reduction of
one just proved in the first case. Exact modular elimination
gives the same rank for the lower columns. Hence the
leading column is in their rational span by the argument
of \eqref{eq:first-rank}. The result is a nonzero polynomial
$P$ with the prescribed coefficient and all the required
local vanishings. The special singleton $3/2$ is
covered using the leading-term loss in $W$, not by
a limiting open-interval argument. Thus
\eqref{eq:seconddivisor} proves the proposition.
\end{proof}

%% file: modules/jet-third.tex
\section{Third order: two triples and the sign at infinity}
\label{sec:third}

For two triples the pole weights leave less room than in the
preceding constructions. It is useful to use two complementary
ideas: a jet relation that lowers the ordinary-point denominator,
and a prescription for an entire group of leading terms, rather
than a single distinguished monomial.

Normalize $I=J=\{-1,0,1\}$, put $H(X)=X^3-X$, and define
\[
 D_\omega h=\dd h/\omega,\quad R=\theta/\omega,\quad
 S=D_\omega R,\quad T=D_\omega S,\quad U=RT-3S^2 .
\]
In a local parameter $\tau$, write $\omega=f\,\dd\tau$,
$\theta=g_1\,\dd\tau$ and $V=fg_1'-g_1f'$. Direct differentiation
gives
\begin{equation}\label{eq:thirdbrackets}
 \begin{aligned}
 \omega^3S&=V(\dd\tau)^3,\\
 \omega^5T&=(fV'-3f'V)(\dd\tau)^5,\\
 \omega^5U&=(g_1V'-3g_1'V)(\dd\tau)^5.
 \end{aligned}
\end{equation}
For the last identity, substitute $U=RT-3S^2$ and use
$g_1 f'+V=fg_1'$ to cancel the remaining denominator $f$.
These are the familiar weight-three and weight-five Wronskian
brackets, or third-order Demailly--Semple invariants
\cite[Sections 3--4]{merker}, with the two-dimensional third-order
generators and relation also recorded in \cite[Theorem 3.2, p.~407]{rousseau}.
What matters here is their
application to the two logarithmic differentials: even at zeros
of $\omega$, five factors of $\omega$ suffice for each factor
of $U$ or $T$.

Consider the 21-differential
\begin{equation}\label{eq:thirdpsi}
 \Psi=\omega^{19}(\theta-\omega)^2
 F^6(F^2-1)^5G^4(G^2-1)^3P(F,G,R,S,T,U).
\end{equation}
It uses the formal columns
\begin{equation}\label{eq:thirdsupport-jet}
 X^{2a}Y^{2b'}R^{k_0}S^\ell T^m U^u,\qquad
 k_0+3\ell+5m+5u\le19,\qquad \ell\le1,
\end{equation}
all exponents nonnegative. The relation $3S^2=RT-U$
permits the last restriction without increasing weight;
there are 170 jet exponent choices in this support before
the powers of $X,Y$ are included. At ordinary points
\eqref{eq:thirdbrackets} and $\omega R=\theta$ guarantee
regularity of every term of \eqref{eq:thirdpsi}. At an
exclusive mark one of $f,g_1$ is regular and the other
has at most a simple pole. The orders of $V,V'$ are
at least $-2,-3$, so the five-differential brackets
in \eqref{eq:thirdbrackets} have order at least $-4$.
Using \eqref{eq:thirdsupport-jet}, the order of
$\omega^{19}P$ is at least $-19$ there, and that of
$(\theta-\omega)^2$ at least $-2$. The explicit finite
root factors have order at least three at every exclusive
mark. Hence
\begin{equation}\label{eq:third-exclusive}
                  \ord_{\rm exclusive}\Psi\ge-18 .
\end{equation}

\subsection{The three successive local vanishings}

At a shared point set $i=F(P_0)^2$, $j=G(P_0)^2$,
so $i,j\in\{0,1\}$. Use the \emph{actual} multiplicities $x,y$
of $F-F(P_0),G-G(P_0)$. Put
\[
 p=\frac{3i-1}{x},\qquad r=\frac{py}{3j-1}.
\]
The residue of $\omega$ is $1/p$, and $R=r+O(\tau)$.
The normalized operator
$D_\omega/p=(\tau+O(\tau^2))\dd/\dd\tau$ acts on a function
of order at least $d$ in such a way that subtracting $d$
times the function raises the order to at least $d+1$.
In particular define
\[
 A=R/r-1,\qquad B=(D_\omega/p-1)A,\qquad
 C=(D_\omega/p-2)B .
\]
Their orders are at least $1,2,3$, respectively.
The exact identities in the local ring are
\begin{equation}\label{eq:third-local}
 \begin{aligned}
 X^2&=i+\xi,& Y^2&=j+\eta,& R&=r(1+A),\\
 S&=pr(A+B),&
 T&=p^2r(A+3B+C),\\
 U&=p^2r^2\big((1+A)(A+3B+C)-3(A+B)^2\big).
 \end{aligned}
\end{equation}
Here the variables $\xi,\eta,A,B,C$ have orders at least
$(2-i)x,(2-j)y,1,2,3$. At a central mark $F=0$ or $G=0$,
squaring doubles the corresponding order; at the two
outer marks it leaves the order unchanged. This is the
reason the finite interpolation uses the actual three
arithmetic labels, not just three generic marked values.

In these variables require every coefficient of weighted
degree less than
\begin{equation}\label{eq:third-h}
              h=21-2\mathbf 1_{\{r=1\}}-(6-i)x-(4-j)y
\end{equation}
to vanish. The root factors in \eqref{eq:thirdpsi} contribute
exactly $(6-i)x+(4-j)y$; if $r=1$, the factor
$\theta-\omega=\omega(R-1)$ is regular and improves the
order by at least two after squaring. Thus the conditions
in \eqref{eq:third-h} imply that $\Psi$ is regular at all
shared marks.

Since $5x+3y<21$ is necessary for $h>0$, only $x\le3$,
$y\le5$ occur and there are exactly 25 types
$(i,j,x,y)$ with positive threshold. In particular, when
$(x,y)=(2,2)$, three of these types occur:
$(i,j)=(0,1),(1,0),(1,1)$. They cannot be replaced
by $(x,y)=(1,1)$, since the residue inverse $p$
changes under a common factor in $x,y$.
As a concrete example, for $i=j=1$ and $x=y=1$,
we have $p=2,r=1,h=11$. The finite Taylor coordinates
for that type are all coefficients of total
weighted degree below 11 for weights $1,1,1,2,3$.
For a column with jet exponents $(k_0,\ell,m,u)$,
its jet factor after \eqref{eq:third-local} is
\[
 r^{k_0+\ell+m+2u}p^{\ell+2m+2u}
 (1+A)^{k_0}(A+B)^\ell(A+3B+C)^m
 \big((1+A)(A+3B+C)-3(A+B)^2\big)^u .
\]
Thus, for example, the $X^{16}R^5$ column contributes
the constant term $1$ at this type, and the linear Taylor
coefficient in $A$ is 5. The finite equations force these
contributions to cancel against all the other columns,
even though the same $X^{16}R^5$ has a useful leading
term at the pole.

\subsection{Leading groups and the residue sign}

Assume $1<z<3/2$ and let the orders of $F,G$ at a
common pole be $m_0,zm_0$. In a local parameter,
\[
 \omega\sim-m_0F^{-2}\frac{\dd\tau}{\tau},\qquad
 R\sim zF^2G^{-2},\qquad \theta-\omega\sim-\omega.
\]
If the leading term of a meromorphic function at this
pole is $cF^eG^f$ with $e+zf\ne0$, then $D_\omega$
takes its leading term to $c(e+zf)F^{e+2}G^f$.
This follows by differentiating its Laurent expansion
and dividing by the displayed leading term of $\omega$.
Throughout $1<z<3/2$ the following leading coefficients
are nonzero:
\[
 \begin{aligned}
 S&\sim z(2-2z)F^4G^{-2},\\
 T&\sim z(2-2z)(4-2z)F^6G^{-2},\\
 U&\sim z^2(2-2z)(4z-2)F^8G^{-4}.
 \end{aligned}
\]
In the last line the factor $4z-2$ is the difference
$(4-2z)-3(2-2z)$, the cancellation in $RT-3S^2$.

For a column of \eqref{eq:thirdsupport-jet} define
\begin{equation}\label{eq:thirdweights}
 \begin{aligned}
 L_0&=k_0+\ell+m+2u, & w_0&=\ell+2m+2u,\\
 e&=2(a+L_0+w_0), & f&=2(b'-L_0),\\
 q_\lambda(z)&=z^{L_0}(2-2z)^{\ell+m+u}
                         (4-2z)^m(4z-2)^u .
 \end{aligned}
\end{equation}
Its leading term is $q_\lambda(z)F^eG^f$.
To make the two poles contribute nonzero real leading
coefficients of the same sign to an odd logarithmic
differential, we aim to
cancel all powers of $F,G$ in \eqref{eq:thirdpsi}.
The factor $\omega^{19}(\theta-\omega)^2$ contributes
$F^{-42}$ at a pole, and the explicit finite root products
contribute $F^{16}G^{10}$. This dictates the leading
weight pair $(42-16,-10)=(26,-10)$ for $P$.
Split the interval at
$1,7/6,5/4,4/3,3/2$. For each adjacent pair
$(\alpha,\beta)$ take all columns satisfying
\begin{equation}\label{eq:thirdsupport}
           e+zf\le26-10z\quad(z=\alpha,\beta).
\end{equation}
An affine function nonnegative at both endpoints can
vanish in the open interval only if it is identically zero.
Therefore equality there occurs precisely for the weight
pair $(26,-10)$, the leading group. It has 85 columns;
each has $5\le L_0\le L_0+w_0\le13$.

In the open interval prescribe the nine polynomial
coefficient conditions
\begin{equation}\label{eq:thirdmain}
                    \sum_{\lambda:(e,f)=(26,-10)}
                           c_\lambda q_\lambda(z)=z^5 .
\end{equation}
They prescribe coefficients of $z^5,\ldots,z^{13}$.
At each interior division point $\beta$, use the support from
its left interval but a new set of coefficients. Group the
columns attaining equality in \eqref{eq:thirdsupport} at
$\beta$ by their \emph{actual} pair $(e,f)$ and prescribe the
leading-group sum to be one and every other tied group's sum
to be zero at $\beta$. Besides $(26,-10)$, these groups are
\[
 \begin{array}{c|l}
  7/6 &(12,2)\\
  5/4 &(6,6),(16,-2)\\
  4/3 &(2,8),(10,2),(18,-4).
 \end{array}
\]
Different groups may carry different powers of the leading
coefficients of $F,G$, so cancelling only their combined
scalar coefficient would not suffice.

\begin{proposition}[Three-plus-three rigidity]\label{prop:three}
Assume the geometric setting of Theorem~\ref{thm:rigidity}
with $(k,l)=(3,3)$: nonconstant maps on $\PP^1$, two
triples of distinct arithmetic labels, $b\in\{1,2\}$ common
poles with the same ratio $z=D/M$ at each, and $j_*\le2-b$.
Then $1<z<3/2$ is impossible.
No real-coefficient assumption or primitivity is required,
nor need the two poles have equal orders.
\end{proposition}
\begin{proof}
By the exact rational rank calculation in
Appendix~\ref{app:jet-third}, the conditions
\eqref{eq:third-h} can be satisfied along with
\eqref{eq:thirdmain}, or with the stated singleton
leading-group prescriptions. Consequently at every
common pole
\[
          P(F,G,R,S,T,U)\sim q_*\,F^{26}G^{-10},
                        \qquad q_*=z^5\ \text{or}\ 1.
\]
The exponent design in \eqref{eq:thirdpsi} is now decisive.
The explicit finite root products contribute $F^{16}G^{10}$
at a pole, while $\omega^{19}(\theta-\omega)^2$
contributes $(-m_0)^{21}F^{-42}(\dd\tau/\tau)^{21}$.
All powers of the target functions cancel exactly:
\begin{equation}\label{eq:thirdlead}
        \Psi\sim(-m_0)^{21}q_*
                       \left(\frac{\dd\tau}{\tau}\right)^{21}.
\end{equation}
The coefficient is a negative real number, independent
of the complex leading coefficients of the two maps.

There is a simple contradiction for each pole count.
With one pole, at most one exclusive mark is allowed;
\eqref{eq:third-exclusive}, \eqref{eq:third-h},
\eqref{eq:thirdlead} and ordinary-point regularity give
a sum of orders at least $-21-18=-39$. A nonzero
21-differential on $\PP^1$ has divisor degree $-42$.
With two poles there are no exclusive marks. Move
the poles to $0,\infty$ and take local parameters $t$
and $1/t$. The quotient $\Psi/(\dd t/t)^{21}$ is
regular everywhere on $\PP^1$ and so is a nonzero
constant. The corresponding coefficients at the
two poles differ by a factor $(-1)^{21}=-1$.
But \eqref{eq:thirdlead} gives a negative real coefficient
at \emph{each} pole. This is impossible even when their
respective early orders $m_0$ are distinct.
\end{proof}

The four systems do not enumerate any possible degree
of either map. For example, as the appendix details,
the system on $1<z<7/6$ uses all 3214 columns satisfying
\eqref{eq:thirdsupport}. Of these, $X^{16}R^5$
is in the leading group and supplies the prescribed
monomial $z^5$ by itself at infinity; so do 84 other
columns belong to the same leading weight, with generally
different $q_\lambda(z)$. The finite conditions require
3420 Taylor coefficients to vanish. Their rational rank
is 3204 (216 exact row relations). On this ten-dimensional
kernel the nine conditions \eqref{eq:thirdmain}
are independent. This is checked by integer row identities
and a rank increment of nine modulo a prime, not by
assuming that a modular solution lifts. At $z=7/6$
the same local kernel permits two independent
leading-group values instead. The other three intervals
are handled by the same construction with different
support cuts. The leading-group prescription thereby
covers every interior parameter, without setting a bound
on ramification multiplicities.

The restrictions on the interval and on the labels are
essential. At $z=1$, $F=G=t$ is possible and
$\theta-\omega$ is identically zero. At $z=3/2$ the
complex two-pole example in Example~\ref{ex:endpoint}
makes the odd-weight sign argument an actual obstruction
to choosing the independent leading values. The five
tied groups there have weights $(26-6j,-10+4j)$
for $0\le j\le4$. Their leading sums $q_j$ necessarily
satisfy
\[
                     \sum_{j=0}^4(-27/16)^j q_j=0,
\]
since at both poles of that example $G^4/F^6\to-27/16$
and the two local coefficients would otherwise be
the same nonzero number, whereas an odd logarithmic
differential requires opposite ones. The real endpoint
is treated separately in the arithmetic normalization.
Example~\ref{ex:nonap} shows that replacing the
arithmetic labels by arbitrary triples also fails in
the interior.

Propositions~\ref{prop:first-range}, \ref{prop:four},
and \ref{prop:three} cover the four disjoint classes
of lengths in Theorem~\ref{thm:rigidity}. Thus that
theorem follows. The use of orders one, two and three
is sufficient for the respective classes; no minimality
claim about those orders is made.

%% file: modules/comparable.tex
\subsection{A common trace lemma}
\label{subsec:trace}
We collect the trace calculation used in the comparable and
endpoint arguments. It is important here to use local degrees
rather than just the distinct points of a fibre.

\begin{lemma}[Finite fibre trace]\label{lem:fibre-trace}
Let $G$ be a nonconstant rational map on a smooth projective
complex curve, and let $h$ be a meromorphic function whose
poles lie among the poles of $G$. Suppose $h=O(G^\alpha)$
at each of these poles, in the sense of orders, for some
$\alpha\geq0$. Then
\[
 T_h(v)=\frac{1}{\deg G}\sum_{G(a)=v}e_G(a)h(a)
\]
is a polynomial of degree at most $\lfloor\alpha\rfloor$.
If $\alpha$ is an integer and $h/G^\alpha$ tends to
$c_Q$ at the pole $Q$, its coefficient of degree $\alpha$
is $(\deg G)^{-1}\sum_Q e_G(Q)c_Q$.
\end{lemma}
\begin{proof}
At a regular value the unnormalized expression is the
field trace from the function field of the source curve
to $\CC(G)$, hence a rational function of $v$.
Near any finite fibre, $h$ is regular at all inverse images
and stays bounded on its local inverse branches. The trace
has no finite pole, and at a branch value precisely $e_G(a)$
of those branches converge to each point $a$. This proves
both polynomiality and the formula with multiplicities.
As $v\to\infty$ the branches approach poles, so the growth
is $O(|v|^\alpha)$, giving the degree bound. The leading
coefficient formula follows by counting the $e_G(Q)$
branches approaching each pole.
\end{proof}

For example, if the poles of $F,G$ are common and their
local degree ratio is $z$, the normalized trace of
$F^q$ over $G$ has degree at most $\lfloor q/z\rfloor$.
The trace identities are valid even at nonreal marked
points and for repeated roots.

\subsection{The comparable-growth case}
\label{subsec:comparable}
\begin{proposition}\label{prop:comparable}
The normalized configuration of Lemma~\ref{lem:normalization}
cannot have $D=M$.
\end{proposition}
\begin{proof}
First suppose there is just one pole. Move it to infinity,
so that $F,G$ are real polynomials of the same degree $m$.
The leading-coefficient ratio $c=\operatorname{lc}(G)/
\operatorname{lc}(F)$ is at least one from the positive
ordered escape. By Lemma~\ref{lem:fibre-trace}, the normalized
trace of $G$ over $F$ is affine of slope $c$.
If the two extreme $F$-fibres are entirely shared,
their trace values lie within the late label interval,
giving $c(k-1)\leq l-1$. Thus $k=l$ and $c=1$.
The endpoints of this inequality are attained pointwise:
on both extreme fibres $F=G$. Their union has at least
$2m-(m-1)=m+1$ distinct points, so the difference of the
two polynomials is zero identically. This contradicts
the non-overlap of the original blocks.

The only remaining case is one exclusive early mark on
an extreme early label. The $k-1$ complete consecutive
fibres yield $c(k-2)\leq l-1$. If $k\geq l+2$ this is
impossible. If $k=l+1$, then $c=1$ and saturation on the
extremes of the shortened early label set implies
$G=F$ or $G=F+1$, as above; neither allows disjoint ordered
blocks. If $k=l$ and $c=1$, taking the trace of $F$ over
$G$ instead yields saturation on its two complete
extreme fibres and $F=G$. It remains to exclude $k=l$
and $c>1$. Center the two equal grids at zero.

Write $a$ for the exclusive point, $e=e_F(a)$,
$N=\#F^{-1}(I_0)$ (using centered labels), and let $H$
be the monic polynomial of the common target grid.
Let $K$ be the monic product of the distinct early marks.
Then
\[
 Q_F=K F'/H(F),\qquad Q_G=K G'/H(G)
\]
are polynomials of the same degree
$d=N-(k-1)m-1$. The marked ramification totals are
$r_F=km-N=m-1-d$ and $r_G=r_F+1=m-d$.
At $a$, $Q_F(a)\ne0$ and $Q_G(a)=0$, hence every
$Q_F-\lambda Q_G$ is nonzero. At a shared mark with labels
$i,j$ and local degrees $x,y$, the ratio $Q_F/Q_G$
is $xH'(j)/(yH'(i))$.

For $k=3$, a point simple on both sides has ratio
$1,-2,-1/2$. There are at most $3d$ such points.
But there are at least
\[
 (N-1)-(r_F-e+1)-r_G=3d+e
\]
by ramification counting, a contradiction.

For $k\geq4$, put $s=1/c$ and define the stochastic
matrix $T_{ji}=m^{-1}\sum_{G(a')=j,\,F(a')=i}e_G(a')$
on the common centered target grid. There are no
exclusive late marks. Every polynomial of degree at
most $k-1$ represents a function on the grid, uniquely.
By Lemma~\ref{lem:fibre-trace}, $T$ preserves the
degree filtration and acts on its $r$-th successive
quotient by $s^r$. If $J$ is reflection of the labels
$i\mapsto-i$, the same reasoning gives
\[
 \operatorname{Tr}T=\sum_{r=0}^{k-1}s^r,\qquad
 \operatorname{Tr}(TJ)=\sum_{r=0}^{k-1}(-s)^r.
\]
These are the normalized late multiplicities on the
actual diagonal and reflected diagonal, respectively.
On the diagonal, marks of equal local degrees have
ratio $1$, and there are at most $d$ of them. At any
mark of unequal degrees,
$y\leq 2(y-1)+(x-1)$; for equal degrees the bound
holds with an added $1$. Thus the late multiplicity
on the diagonal is at most
\[
 d+2r_G+(r_F-e+1)=3m-2d-e<3m.
\]
Here $s\geq(k-2)/(k-1)$. If $k\geq5$, the first five
terms of $\operatorname{Tr}T$ already sum to at least
$781/256>3$, contradiction.

When $k=4$, the diagonal and reflected diagonal
are disjoint. At equal local degrees their ratios
are $\pm1$, so their combined late multiplicity
is at most $2d+2r_G+(r_F-e+1)=3m-d-e$.
At a double-simple mark (simple for both maps) the
six allowable ratios are $\pm1,\pm3,\pm1/3$,
whence at most $6d$ such marks. As above there are
at least $N-1-(r_F-e+1)-r_G=3d+m+e$ of them.
Consequently $d\geq(m+e)/3$. The combined normalized
diagonal mass is then at most $(8m-4e)/(3m)<8/3$,
whereas $\operatorname{Tr}T+\operatorname{Tr}(TJ)
=2(1+s^2)\geq26/9$. This proves the one-pole case.

For two poles move them to $0,\infty$ by a real change
of parameter. The marked supports are equal and
both maps have order $m=M/2$ at each pole. Center
the two target intervals by shifting them, and denote
the outer radii by $r_1=(k-1)/2$, $r_2=(l-1)/2$
and inner radii by $\delta_1,\delta_2$ ($0$ for odd
length, $1/2$ for even length).
Let $c_+,c_-$ be the two leading ratios $F/G$ at the
poles, nonzero real numbers. By
Lemma~\ref{lem:fibre-trace}, the average of $F^2$ on
$G$-fibres is a quadratic with leading coefficient
$A=(c_+^2+c_-^2)/2$. At $v=\pm r_2$ its values are
at most $r_1^2$ and at $v=\pm\delta_2$ they are at
least $\delta_1^2$. Taking the difference of the
symmetric averages yields
\[
 A\leq\frac{r_1^2-\delta_1^2}{r_2^2-\delta_2^2}.
\]
(The value at zero is taken twice when appropriate.)
The reverse trace gives the reciprocal bound for
$(c_+^{-2}+c_-^{-2})/2$. Cauchy--Schwarz says that
the product of the two leading coefficients is at
least one, so equality holds in both bounds and
$c_+^2=c_-^2=c_0^2$. Every term in the selected
fibre averages attains the corresponding bound.
The function
\[
 F^2-c_0^2G^2-(\delta_1^2-c_0^2\delta_2^2)
\]
vanishes on all these $G$-fibres. There are at least
three distinct levels and at least $6m-2m=4m$
distinct points, since nonpolar ramification is
$2m$. Its leading polar terms cancel at both poles,
so its pole divisor has degree at most $4m-2$.
It is identically zero.

Therefore the squared centered label grids are
positive affine images of one another. Their
cardinalities agree only when $k=l$ or $k=l+1$
with $k$ even and $l$ odd. In the equal case the
affine map must be the identity, giving $F^2=G^2$.
The unbounded positive branch then has $F=G$, and
the original starts coincide. In the mixed case the
successive gaps of the squared half-integers are
$2,4,\ldots$ and of the squared integers are
$1,3,\ldots$; they cannot be proportional when there
are at least two gaps. The only case with one gap
is $(k,l)=(4,3)$, where $F^2=2G^2+1/4$.
The ratio of the original starts tends to $\sqrt2$,
contrary to their ordering. This completes the proof.
\end{proof}

%% file: modules/upper-endpoint.tex
\subsection{An endpoint identity and binomial weights}
\label{subsec:upper-endpoint}
At an extreme of the degree-ratio interval,
Riemann--Hurwitz becomes an equality and identifies a
differential exactly. This gives an elementary way
to bring the arithmetic spacing of the labels into
the argument, without a surface inequality.

\begin{proposition}\label{prop:upper-endpoint-large}
Under Lemma~\ref{lem:normalization}, the upper endpoint
$D/M=k/(l-1)$ is impossible if $k>l$ or $k=l\geq4$.
\end{proposition}
\begin{proof}
Write $k=n+1,\ l=r+1$, and translate the two label sets
to $\{0,\ldots,n\}$ and $\{0,\ldots,r\}$. Let
$P_s(X)=\prod_{i=0}^s(X-i)$ and
$C_s(i)=\binom{s}{i}$. Set $m=M/b$, $d=D/b$.
For the two-pole case put the poles at $0,\infty$;
for the one-pole case put the pole at infinity
and its unique late-only mark at zero.
The latter mark exists by Lemma~\ref{lem:ratio-window}
and is real by conjugation.

At the upper endpoint, each early mark is simple and
shared, and all nonpolar ramification of $G$ is marked.
Comparing zeros and poles proves the rational identity
\[
 P_r(G)=cP_n(F)tG',\qquad c\in\mathbb R^\times.
\]
In fact each common point of late multiplicity $e$
has order $1+(e-1)$ on the right; the extra factor
$t$ supplies the missing order at the late-only point
in the one-pole case. At each pole both sides have
pole order $(n+1)m+d=(r+1)d$. The two sides thus
differ by a nonzero real constant. Put
$W=(n!/r!)ctF'$.
Comparing leading coefficients at a shared mark $a$
with $F(a)=i,G(a)=j,e=e_G(a)$ gives
\[
 W(a)=(-1)^{r-j-n+i}\frac{C_n(i)}{eC_r(j)}.
 \tag{U1}
\]
In particular these values are real and nonzero, even
at nonreal points of the source.

The normalized trace
\[
 T(v)=\frac{1}{M}\sum_{F(a)=v}e_F(a)W(a)^2
\]
is a strictly convex quadratic by
Lemma~\ref{lem:fibre-trace}: at the poles
$tF'/F$ tends to $\pm m$, hence $W/F$ tends to $\pm(n!/r!)cm$.
The coefficient of $v^2$ in the normalized trace is
$((n!/r!)c)^2m^2>0$. At $v=0,n$ the values
$T(v)$ are at most one by (U1). Hence $0<T(i)<1$
for every internal integral label $i$.
Convexity of $u\mapsto u^{-1/2}$, applied to each
early fibre (all simple) and then summed with weights
$C_n(i)$, gives
\[
 M\sum_{i=0}^n\frac{C_n(i)}{\sqrt{T(i)}}
 \leq\sum_{a\in I'}\frac{C_n(F(a))}{|W(a)|}
 =\sum_{a\in I'}e_G(a)C_r(G(a))
 \leq D2^r. \tag{U2}
\]
The strict interior inequality for $T$ implies
$D/M>2^{n-r}$. For $n>r\geq2$ this contradicts
$D/M=(n+1)/r$: here $n+1\leq r2^{n-r}$ by
induction from $n=r+1$. This treats every unequal
length, including the first critical $(4,3)$ case.

Now let $n=r\geq3$, and abbreviate $C_i=C_n(i)$.
Put $A=(T(0)+T(n))/2$. Jensen's inequality in (U2)
and symmetry of the binomial weights give
\[
 \left(\sum_i 2^{-n}C_i T(i)\right)^{-1/2}
 \leq\frac{n+1}{n},\qquad
 A>\left(\frac n{n+1}\right)^2. \tag{U3}
\]
The strict inequality follows because each internal
value of $T$ is strictly below the chord at the
ends. The function $W$ has the same poles and pole
orders as $F$, so $W=1$ and $W=-1$ each has at most
$M$ solutions. If $n$ is even (thus $n\geq4$), the
only early extreme points with $|W|>1/2$ have
$e=1,j=0$ or $n$, and (U1) makes $W=1$. Among the
$2M$ early extreme points at most $M$ have $W=1$;
the others have $W^2\leq1/4$. Hence $A\leq5/8$,
contrary to (U3).

For $n\geq7$ we can instead use a reverse trace.
Define
\[
 S(X)=(2X/n-1)^2,\qquad
 L(v)=M^{-1}\sum_{G(a)=v}e_G(a)S(F(a)).
\]
It has degree at most $\lfloor2M/D\rfloor=1$.
On the marked late labels $j$, write $s_j$ for
the contribution of the shared points only. With
no late-only mark put $H_0=0$; otherwise let
$H_0=e_G(a_0)S(F(a_0))/M\geq0$ be the contribution
at its label $j_0$. The total excess multiplicity
above one at shared points is at most $D$, and
$0\leq S(F(a))\leq1$ there. Thus
\[
 \sum_j s_j\leq\sum_{i=0}^n S(i)+D/M
 =\frac{(n+1)(n+5)}{3n}.
\]
If the late-only mark belongs to an interior label,
$H_0\leq L(j_0)\leq\max(L(0),L(n))\leq D/M$.
The affine trace has identical average over all labels
and over its ends. If the extra point lies at an end,
subtracting $H_0/2$ from the end average more than
compensates for $H_0/(n+1)$ in the full average.
In both cases (and when $H_0=0$),
\[
 \frac{s_0+s_n}{2}\leq\frac{\sum_j s_j+D/M}{n+1}
 \leq\frac{n+8}{3n}.
\]
A shared early extreme point mapping to a late extreme
contributes at least $1/M$ to $s_0+s_n$; those not
mapping to a late extreme have $|W|\leq1/n$.
Consequently
\[
 A\leq\frac{n+8}{3n}+\frac1{n^2}
 \leq\frac{36}{49}<\frac{49}{64}
 \leq\left(\frac n{n+1}\right)^2,
\]
again impossible.

Only $n=3,5$ remain. Group a label $i$ with $n-i$,
write $u=\min(i,n-i)$ and $v=\min(j,n-j)$ for the
two group indices, and put $q=(n+1)/2$. Each early
group has $2M$ marks. For any shared point define
\[
 B_0=e(v+1)+2\mathbf 1_{\{|W|=1\}},\qquad
 J_0=B_0+\begin{cases}
 -(q-1)W^2&u=0,\\
 W^2&u>0 .
 \end{cases}
\]
The squared sum over every inner early group is
strictly less than the squared sum over the outer
group by the strict convexity of $T$. Summing the
term $e(v+1)$ by late groups and the indicator by
the degree bound for $W=\pm1$ therefore gives
\[
 \sum_{a\in I'}J_0<\sum_{a\in I'}B_0
 \leq q(q+1)D+4M.
\]
The following lower bounds result by substituting
$|W|=C_u/(eC_v)$, with $e=1,2,3,4$; the last column
works for all positive $e$.
\[
\begin{array}{cc|ccc|c}
 n&u&v=0&v=1&v=2&\text{row lower bound}\\ \hline
 3&0&7/4&17/9&-&7/4\\
 3&1&17/4&17/4&-&17/4\\
 5&0&1&48/25&149/50&1\\
 5&1&89/16&17/4&13/4&13/4\\
 5&2&41/4&6&6&5
\end{array}
\]
For $e\geq5$, $J_0\geq5-2/25$ in the outer group
and $J_0\geq5$ otherwise, giving the stated row
bounds also in this range. Sum the last column
with weight $2M$ per early group. For $n=3$ it
gives $12M$, equal to the strict upper bound;
for $n=5$ it gives $37M/2>92M/5$, also contradictory.
\end{proof}

\begin{proposition}[The real triple endpoint]\label{prop:upper-triple}
Under Lemma~\ref{lem:normalization}, $k=l=3$ cannot have
$D/M=3/2$.
\end{proposition}
\begin{proof}
Center both label sets to $\{-1,0,1\}$. Use the same
endpoint normalization of the parameter and put
$P(X)=X^3-X$. The endpoint identity just proved becomes
$P(G)=cP(F)tG'$ with $c$ real and nonzero. Put
$W=ctF'$; at a shared point of labels $i=F(a),j=G(a)$
and late multiplicity $e$ one has
\[
  w=W(a)=\frac{P'(j)}{eP'(i)},\qquad P'(0)=-1,\quad
  P'(\pm1)=2.
\]
Consider $h(w)=2w^2-w$ and the unnormalized trace
$T(z)=\sum_{F(a)=z}e_F(a)h(W(a))$.
Lemma~\ref{lem:fibre-trace} gives a quadratic whose
leading coefficient is $2Mc^2(M/b)^2>0$: the ratio
$W/F$ at either pole is $\pm cM/b$.
In particular
\[
 T(0)<\tfrac12(T(-1)+T(1)).
 \tag{U4}
\]
All values of $w$ at early marks are real. Set
$r_0=2,\ r_{-1}=r_1=1$ and, at each shared point, put
$B(a)=er_j+\mathbf 1_{\{w=1\}}$. Since $W-1$ has
at most $M$ zeros and each late fibre has total
multiplicity $D$, we have
\[
 \sum_{a\in I'}B(a)\leq4D+M=7M.
\]
On the two early outer fibres, $w=-1/(2e)$ or $1/e$,
so $h(w)\leq1$ and $B(a)\geq2$ (the indicator fills
the only case $er_j=1$). Thus $T(\pm1)\leq M$,
and these two fibres consume at least $4M$ of the
$B$-sum. On the middle fibre, $h(w)+B(a)\geq4$:
if $j=0$ this is equality for $e=1,2$ and follows
from $h\geq-1/8$ for $e\geq3$; if $j=\pm1$ the
expression is $e+2/e+8/e^2$, larger than four
for every positive integer $e$. Since the middle
fibre is also simple, it contains $M$ different
points. Summing gives $T(0)\geq4M-3M=M$,
contrary to (U4).
\end{proof}
This short proof depends essentially on reality of the
poles and the coefficients, which makes the trace strictly
convex. That is precisely the hypothesis absent from
Example~\ref{ex:endpoint}. Together,
Propositions~\ref{prop:upper-endpoint-large} and
\ref{prop:upper-triple} exclude every upper endpoint
arising in the arithmetic normalization.

%% file: modules/lower-endpoint.tex
\subsection{The lower endpoint: two complementary traces}
\label{subsec:lower-endpoint}
For the lower endpoint put $L=k-1$ and $q=l$.
Only $L>q\geq3$ can survive
Proposition~\ref{prop:comparable}. We will show that
$D/M=L/q$ is also impossible. The proof below first
gives a uniform estimate for large lengths, and then
uses a small number of explicitly specified one-variable
inequalities. None of these estimates invokes a
surface inequality.

Translate the labels to $j=0,\ldots,L$ for $F$
and $i=0,\ldots,q-1$ for $G$. At equality, by
Lemma~\ref{lem:ratio-window} every late mark is simple
and shared, and every nonpolar critical point of $F$
is marked. There are $LM=qD$ distinct shared points.
Use the prior endpoint identity with the roles exchanged;
there is a real constant multiple $W$ of $tG'$ such that
at a shared point of early multiplicity $e$,
\[
 B_i=\binom{q-1}{i},\quad C_j=\binom L j,\quad
 X_j=L-2j,\quad
 W^2=\frac{B_i^2}{e^2 C_j^2}.
\]
If the early-only point exists, put it at $t=0$;
then $W$ vanishes there. Denote
$Z=\sum_i B_i^2=\binom{2q-2}{q-1}$,
$B_*=\max_i B_i$, and let $\sum_a$ range over all
shared points. We have two exact trace relations:
\begin{align}
 T(v)&=\sum_{F(a)=v}e_F(a)W(a)^2,\quad
 \deg T\leq \lfloor2L/q\rfloor,\quad
 C_j^2T(j)=\sum_{F(a)=j}^{\mathrm{shared}}\frac{B_i^2}{e},
 \label{eq:lower-trace-one}\\
 \sum_a A(X_j)(B_i^2-Z/q)&=0
 \qquad(\deg A<2L/q).
 \label{eq:lower-trace-two}
\end{align}
The first follows from Lemma~\ref{lem:fibre-trace}
and the endpoint residue identity. For the second,
the trace of $A(L-2F)$ over $G$ is affine in its
target. The weights $B_i^2$ are symmetric about
the middle label, so their weighted mean on an
affine function equals its ordinary mean.
We can also use every polynomial $P$ with
$\deg P+\lfloor2L/q\rfloor<L$: the $L$-th finite
difference of $P(X_j)T(j)$ vanishes, hence
\begin{equation}
 \sum_a\frac{(-1)^jP(X_j)B_i^2}{eC_j}=0.
 \label{eq:lower-difference}
\end{equation}

Since the total early multiplicity is $(L+1)M$
and the number of shared points is $LM$, removing
all extra multiplicities and the possible exclusive
point costs exactly $M$. Applying
\eqref{eq:lower-trace-two} with $A(X)=X^2$ gives
\begin{equation}
 V=\frac{\sum_a B_i^2 X_j^2}{DZ}
  =\frac{\sum_a X_j^2}{LM}
  \geq\frac{\sum_{j=0}^L X_j^2-L^2}{L}
  =\frac{L^2+2}{3}.
 \label{eq:lower-V}
\end{equation}

\begin{proposition}\label{prop:lower-long}
The lower endpoint is impossible for $L\geq10$,
for $7\leq L\leq9$, and for $(L,q)=(6,4),(6,5)$.
\end{proposition}
\begin{proof}
First let $q<L<2q$ and $L\geq10$. Symmetrize $T$
by replacing it with $T_*(j)=(T(j)+T(L-j))/2$.
This does not alter the weighted average of $X_j^2$
with weights $C_j^2T(j)$. Now $T_*$ is affine in
$X_j^2$, since $\deg T\leq3$, and is nonnegative
at every node. If its slope is nonnegative it is a
nonnegative combination of the constant and
$X_j^2-\delta$, where $\delta=L\bmod2$. A negative
slope can only decrease the weighted mean of $X_j^2$
relative to constant weights, by the nonnegativity
of its weighted variance. Consequently the mean
is bounded above by
\[
 R=\frac{\sum_jC_j^2 X_j^2(X_j^2-\delta)}
          {\sum_jC_j^2(X_j^2-\delta)}
  =\frac{L(3L-4+4\delta)}{2L-3}.
\]
For the last equality expand in falling factorials
$(j)_a$ up to degree four and use
$\sum_j C_j^2(j)_a=(L)_a\binom{2L-a}{L}$,
which follows from Vandermonde's convolution.

The total loss on replacing $B_i^2$ with $B_i^2/e$
is at most $MB_*^2/2$, since
$1-1/e\leq(e-1)/2$ for positive integral $e$
and $\sum_a(e-1)\leq M$. Even putting all of the
removed weight at $X_j^2=L^2$ gives
\[
 V\leq R+(L^2-R)\rho,\qquad \rho=\frac{qB_*^2}{2LZ}.
\]
For $L\geq11$, $\rho\leq1/5$: for $q=6,7$
substitute directly; for $q=8,9$ the ratios
$B_*^2/(2Z)$ are $1225/6864,245/1287$, and each
decreases on increasing $q$ by two (cancel the
factorials in the binomial coefficients).
Also $R/L^2\leq3/19$ for $L\geq11$. Thus
$V/L^2\leq31/95<1/3$, contradicting
\eqref{eq:lower-V}. For $L=10$, $6\leq q\leq9$
gives $\rho\leq49/286$ and $R=260/17$,
so $V<34=(L^2+2)/3$ as well.

Next let $L\geq2q$ and $L\geq10$. The two outer
early fibres contain at least $M$ shared points
in total (at most $M$ of the $2M$ multiplicities
are lost in passing to shared distinct points).
Their total early multiplicity is at most $2M$,
so by Cauchy--Schwarz their sum of $1/e$ is at
least $M/2$. In \eqref{eq:lower-trace-one},
$C_0=C_L=1$ and $B_i\geq1$; consequently
\begin{equation}
 T_*(0)\geq M/4,\qquad
 0\leq T_*(j)\leq MB_*^2/C_j^2,\qquad
 \sum_j C_j^2T_*(j)\leq DZ.
 \label{eq:lower-tbounds}
\end{equation}

A discrete orthogonal projection now controls the
degree of a nonnegative polynomial on these nodes.
Put $r=\lfloor2L/q\rfloor$. Let $\mathcal V$ be the
span in the real function space on the $L$-subsets
$S$ of a $2L$-element set of all indicator functions
$\mathbf1_{\{A\subset S\}}$, $|A|=r$. It also contains
the analogous indicators with $|A|<r$:
sum over all $r$-subsets containing $A$ and divide by
$\binom{L-|A|}{r-|A|}$. Fix an $L$-subset $S_0$.
Expanding in the binomial polynomial basis shows
that the function $S\mapsto T_*(|S\cap S_0|)$
belongs to $\mathcal V$. The orthogonal projection
matrix onto $\mathcal V$ has every diagonal entry
equal by permutation symmetry, each at most
$\binom{2L}r/\binom{2L}L$ by the dimension bound.
All its entries have absolute value at most the
same number by Cauchy--Schwarz (it is the Gram
matrix of its columns).
Evaluate the projection of this nonnegative
function at $S_0$; the number of $S$ with
$|S\cap S_0|=j$ is $C_j^2$. Using
\eqref{eq:lower-tbounds} and $T_*(L)=T_*(0)$ gives
\[
 \frac q{4LZ}\leq
 \frac{\binom{2L}r}{\binom{2L}L}
 =\prod_{h=0}^{L-r-1}\frac{L-h}{L+1+h}
 \leq e^{-(L-1/2)(1-2/q)^2}. \tag{L1}
\]
Indeed $\log((1-x)/(1+x))\leq-2x$ at
$x=(h+1/2)/(L+1/2)$ bounds the logarithm by
$-(L-r)^2/(L+1/2)$, which is no greater than
the displayed exponent.

For $q\geq11$ and $L=2q$,
$(L-1/2)(1-2/q)^2>\log(4LZ/q)$: at $q=11$
the two quantities are greater than $14.39$
on the left and less than $14.21$ on the right;
the left side $2q-8.5+10/q-2/q^2$ increases
by more than $1.9$ per step, the right side by
less than $\log4$. For fixed $q$ the difference
then grows with $L$ because $(1-2/q)^2>1/L$.
For $3\leq q\leq10$ the following cutoffs $L_0$
give the same strict inequality for $L\geq L_0$.
Each cutoff can be verified without numerical
logarithms: at $L=L_0$ put
$x=(L_0-1/2)(1-2/q)^2$ and check
$\sum_{j=0}^{29}x^j/j!>4L_0Z/q$.
These inequalities contradict (L1).

For the remaining $\max(10,2q)\leq L<L_0$,
$T_*$ is a polynomial in $j(L-j)$ of degree
at most $\lfloor L/q\rfloor$. Put
$h_0=\lfloor L/2\rfloor$, $a_0=h_0-\lfloor L/q\rfloor$.
Interpolate at $j=a_0,\ldots,h_0$ and evaluate at
zero. At these positive nodes the interpolation
coefficients have alternating signs, starting
with a positive one. Discarding the negative
terms and using \eqref{eq:lower-tbounds} yields
\[
 \tfrac14\leq E(q,L)=B_*^2
 \sum_{\substack{j=a_0,a_0+2,\ldots\\j\leq h_0}}
 C_j^{-2}
 \prod_{\substack{a_0\leq k'\leq h_0\\k'\ne j}}
 \frac{k'(L-k')}{|j-k'|(L-j-k')}.
\]
Here $a_0>0$ since $q\ge3$ and $L\ge10$.
The following table gives the rational maxima
over the indicated finite intervals:
\[
\begin{array}{c|rrrr}
q&3&4&5&6\\\hline
 L_0&60&28&22&20\\
 \max E&286/2835&11/224&11/56&1730/22869\\ \hline
q&7&8&9&10\\\hline
 L_0&20&20&22&22\\
 \max E&775/20449&1645/122694&11515/1983696&
374409/193947611
\end{array}
\]
All maxima are strictly less than $1/4$; the
calculation uses only binomial coefficients
and products of rational numbers.

Finally for $6\leq L\leq9$ in the stated range,
choose $A(X)=a+bX^2+cX^4$ and
$P(X)=X^{L\bmod2}(d+fX^2+gX^4)$ as in the
table below. Each row satisfies
$\deg A<2L/q$ and $\deg P+\lfloor2L/q\rfloor<L$.
Let $H_j$ be the ceiling of the maximum of
\[
 \big(R-A(X_j)(v-Z/q)\big)t
      -\frac{(-1)^jP(X_j)v}{C_j}t^2
\]
for $1\leq v\leq B_*^2,\ 0\leq t\leq1$.
Since the expression is affine in $v$ for fixed
$t$, only the two endpoints in $v$ are needed.
For $ut-wt^2$ the candidates are $0,u-w$
and the interior value $u^2/(4w)$ when $0<u<2w$.
Substituting $v=B_i^2,t=1/e$, multiplying by
$e$, and summing over the shared points, the
two correction sums vanish by
\eqref{eq:lower-trace-two} and
\eqref{eq:lower-difference}. We find
$RLM\leq M\sum H_j$, because $H_j\geq0$ and each
early fibre has total multiplicity $M$.
But the final column is strictly positive:
\[
\begin{array}{rrr|rrr|rrr|r}
q&L&R&a&b&c&d&f&g&RL-\sum H_j\\\hline
4&6&200&11&-1&0&-130&6&0&80\\
5&6&500&11&-1&0&-130&6&0&121\\
3&7&2900&-25&35&-1&310&0&0&534\\
4&7&380&-2&-1&0&-120&3&0&260\\
5&7&1400&30&-2&0&-110&3&0&396\\
6&7&3600&30&-2&0&-110&3&0&886\\
3&8&9000&260&24&-1&-18500&475&0&5560\\
4&8&430&10&-1&0&-730&15&0&102\\
5&8&700&17&-1&0&950&-70&1&596\\
6&8&2200&17&-1&0&950&-70&1&1758\\
7&8&7000&17&-1&0&950&-70&1&5294\\
3&9&7200&-63&60&-1&583&0&0&242\\
4&9&600&3&-1&0&-230&3&0&178\\
5&9&3500&100&-6&0&2200&-102&1&3994\\
6&9&11000&100&-6&0&2200&-102&1&13502\\
7&9&39000&100&-6&0&2200&-102&1&42704\\
8&9&125000&100&-6&0&2200&-102&1&142320
\end{array}
\]
The rows are symmetric under $j\mapsto L-j$, so
at most five positions need checking for each row.
This completes the proof in the range claimed.
\end{proof}

Four cases remain, corresponding to
\[
 (L,q)=(4,3),\ (5,3),\ (5,4),\ (6,3),\qquad
 (k,l)=(5,3),\ (6,3),\ (6,4),\ (7,3),
\]
respectively.
We next use the special short-label trace identities;
the only use of primitivity in this endpoint section
is in a discriminant estimate for five against three.
\begin{proposition}\label{prop:lower-five}
For $(k,l)=(5,3)$, the lower endpoint $D/M=4/3$
is impossible under Lemma~\ref{lem:normalization}.
\end{proposition}
\begin{proof}
Use the early labels $j=0,\ldots,4$ and center
the late labels to $i=-1,0,1$. At a shared point put
$x=j-2$, $C_j=\binom4j$, $s_j=(-1)^j$, and
$v=4-3i^2$. If there is an exclusive early point
write its label, multiplicity and late value as
$h,e_0,y$; it is real. The two basic trace relations,
with $L=4,q=3$, give for $\deg A\leq2,\deg P\leq1$
\[
 \sum_a A(x)(v-2)=0,\qquad
 \sum_a\frac{s_j P(x)v}{eC_j}=0. \tag{L2}
\]
Taking the trace of $3(1-G^2)$ over $F$, whose
degree is at most two, gives by fourth differences,
for $\deg K\leq1$,
\[
 \sum_a e s_j C_j K(j)(v-1)+
 e_0s_h C_hK(h)3(1-y^2)=0. \tag{L3}
\]
Omit the last term if no exclusive point exists.

First suppose no exclusive point exists, or its
label $h$ is even. Let $H_j$ be the ceiling of
the maximum, for $v=1,4,\ 0\leq t\leq1$, of
\[
 (200-(18-12x^2)(v-2))t
 -124s_j v t^2/C_j+6s_j C_j(v-1).
\]
The five values are $(59,240,198,240,59)$,
found by evaluating endpoints and concave
quadratic vertices. Substitute $t=1/e$ and
multiply by $e$. Then (L2) cancels the two
corrections and (L3) with $K=6$ accounts for
the final correction. If $h$ is even the
exclusive term $6s_hC_h3(1-y^2)\leq18C_h\leq H_h$.
Summation therefore gives
$800M\leq M\sum_jH_j=796M$, impossible.

Now suppose $h$ is odd, so there is only one
pole and, by reflection of the early labels,
we may take $h=1$. Both maps are polynomials
and $\CC(F,G)=\CC(t)$.
Let $n_{jir}$ count the shared points in a cell
$(j,i)$ whose early multiplicity is at least $r$.
We claim
\[
 \sum_{j,i,r}n_{jir}=5M-e_0,\qquad
 \sum_{j,i,r}n_{jir}^2\leq MD+\tfrac73M+2-e_0.
 \tag{L4}
\]
The first identity counts early multiplicity.
For the second, consider the polynomial in $Y$
\[
 \mathcal D(Y)=\prod_{a<b}(F(t_a)-F(t_b))^2,
 \qquad G(t_a)=Y\quad(1\leq a\leq D).
\]
It is polynomial by symmetry in the roots.
It is nonzero by primitivity: on a generic
$G$-fibre the $F$-values are distinct, since
$t$ is a rational function of $(F,G)$.
At infinity put $Y=u^{-D}$, $t=v/u$.
The equation $u^DG(v/u)=1$ at $u=0$ has $D$
distinct roots $\lambda\xi$ for $\xi^D=1$.
Thus each branch of $F(t_a)$ has leading term
a common constant times $\xi^M u^{-M}$,
with next terms $O(u^{-M+1})$.
There are $D(\gcd(M,D)-1)$ ordered pairs
with cancelling leading terms. Hence
\[
 \deg\mathcal D\leq M(D-1)-(\gcd(M,D)-1)
       = M(D-1)-M/3+1 .
\]
Every nonmarked finite ramification point of $G$
of order $l'$ contributes at least $l'-1$ to
the zero divisor of $\mathcal D$: its $l'$ local
inverse branches differ from that point by
$O((Y-Y_0)^{1/l'})$, so their $l'(l'-1)$
ordered differences contribute at least that
order. All marked late points are simple,
and the finite ramification budget of a degree
$D$ polynomial is $D-1$, so the total
nonmarked contribution is at least $D-1$.
At a marked value $i$, two inverse branches from
the same early cell have $F$-values whose
difference vanishes to order at least
$\min(e,e')$, since the inverse branches of $G$
are regular there. Summing by layers gives an
additional zero order at least
$\sum_{j,i,r}n_{jir}(n_{jir}-1)$. Combine these
bounds and the first identity in (L4) to prove
the second.

The following weights give a contradictory
lower estimate for the square sum. The two outer
columns $i=\pm1$ use the same weights $p_{jir}$;
the listed vectors start with $r=1$ and all
unlisted weights are zero.
\[
\begin{array}{c|r|l|l}
j&H_j&p_{j,\pm1,r}&p_{j,0,r}\\\hline
0&2256&4533,2198&2179,2179,2179\\
1&17488&4582&10835\\
2&11467&8212&3576\\
3&15554&6691&6619\\
4&3730&2648,1013&3457,3457,3457,1785,520
\end{array}
\]
Take $A(x)=-1581-45x+1359x^2$,
$P(x)=-9194-147x$, $K(j)=261(j-1)$.
For every shared point one has
\[
 \sum_{r=1}^e p_{jir}\geq
 19630+A(x)(v-2)+\frac{s_jP(x)v}{e C_j}
 +e s_j C_jK(j)(v-1)-eH_j. \tag{L5}
\]
To check this inequality for all integral $e$,
the minima of left minus right for $1\leq e\leq6$
are
\[
\begin{array}{c|rrrrr}
 j&0&1&2&3&4\\\hline
 i=\pm1&4&5/4&1/3&51/4&0\\
 i=0&2/3&0&19/3&0&14/3
\end{array}
\]
For $e\geq6$ the coefficient of $e$ in the difference
is at least $1381$ and that of $1/e$ has absolute
value at most $37952$. Successive differences
are therefore at least $1381-37952/42>0$.
This proves (L5).

Summing (L5), (L2) and (L3) cancel the trace terms
(the exclusive term in (L3) is zero as $K(1)=0$).
The total shared early multiplicity in row $1$ is
$M-e_0$, and in the other rows is $M$. Thus
\[
 \sum p_{jir}n_{jir}\geq28025M+17488e_0,
 \qquad \sum p_{jir}^2=560786487.
\]
For $\tau=M/20000$ use
$(n-\tau p)^2\geq\operatorname{dist}(\tau p,\ZZ)^2$
and $e_0\geq1$:
\[
 \sum n_{jir}^2\geq
 2\tau(28025M+17488)-560786487\tau^2+
 \sum\operatorname{dist}(\tau p_{jir},\ZZ)^2.
 \tag{L6}
\]
Dropping the distance terms and subtracting the
upper bound in (L4), enlarged to $(4M^2+7M)/3+1$,
leaves
\[
 \frac{80640539}{1200000000}M^2
 -\frac{1096}{1875}M-1,
\]
positive at $M=12$ and strictly increasing thereafter.
Since $3\mid M$, the only smaller possibilities
are $3,6,9$. Keeping the exact distance terms
gives lower bounds respectively larger than
$20.38,63.05,130.72$, whereas the upper bounds
are $20,63,130$. This is a contradiction in
every case.
\end{proof}

\begin{proposition}\label{prop:lower-six}
For six early labels and $q=3$ or $4$ late labels,
the lower endpoint $D/M=5/q$ is impossible.
\end{proposition}
\begin{proof}
Use the lower-endpoint notation with $L=5$ and
$v=B_i^2$, $\mu=Z/q$. By reflection, the possible
exclusive early label $h$ is in $\{0,1,2\}$;
with no exclusive mark set $h=0$.
The function $v-1$ on the late grid is given by
$Q(i)=3i(2-i)$ for $q=3$ and $Q(i)=4i(3-i)$
for $q=4$. Its trace over $F$ has degree at
most $\lfloor10/q\rfloor$. Choose
\[
 A(X)=a+bX+cX^2+dX^3,\quad
 P(X)=f+gX+m'X^2,\quad
 K_j=(-1)^j C_j(j-h)(u+v'X_j).
\]
In the table below $v'=0$ when $q=3$ and
otherwise $\lfloor10/q\rfloor+2<5$.
The fifth difference of the trace times
$(j-h)(u+v'X_j)$ is zero; the exclusive
contribution is killed by $j-h$. Thus
$\sum_a eK_j(v-1)=0$. The choices also obey
$\deg A<10/q$, $\deg P+\lfloor10/q\rfloor<5$,
so \eqref{eq:lower-trace-two} and
\eqref{eq:lower-difference} apply.

For each row, let $H_j$ be the ceiling of
the maximum of
\[
 (R-A(X_j)(v-\mu))t
       -(-1)^jP(X_j)v t^2/C_j -K_j(v-1)
\]
over $v=1,B_*^2$ and $t=0,1,1/2,1/3,\ldots$.
The endpoint in $v$ suffices because the
expression is affine in $v$. For each endpoint,
to maximize $Ut-Vt^2$ over these $t$, check
$0,1$ and, only if $0<U<2V$, the adjacent
reciprocals $1/n,1/(n+1)$ with
$n=\lfloor2V/U\rfloor$. Consequently these
maxima require at most four evaluations for
each endpoint. All $H_j\geq0$, since
$v=1,t=0$ is allowed. Substituting $t=1/e$
and $v=B_i^2$, multiplying by $e$, and summing
over shared points cancels all three corrections
and gives $5RM\leq M\sum_j H_j$.
The following are the exact choices and the
positive surplus:
\[
\begin{array}{ccr|rrrr|rrr|rr|r}
q&h&R&a&b&c&d&f&g&m'&u&v'&5R-\sum H_j\\\hline
3&0&20000&3295&575&-296&-27&-698&2197&0&91&0&70\\
3&1&1000&144&14&-13&-1&-177&141&0&7&0&17\\
3&2&1000&80&-8&-8&0&-280&166&0&12&0&187\\
4&0&1000&33&-5&-5&0&-496&66&21&2&-1&172\\
4&1&1000&33&-6&-5&0&-549&65&22&4&-1&136\\
4&2&1000&33&-3&-5&0&-330&68&14&6&-1&127
\end{array}
\]
For example, for $q=3,h=1,j=0$ the
values are $A(5)=-236,\ P(5)=528,\ K_0=-7$.
At $v=1$ the quadratic is $764t-528t^2$;
at $v=4$ it is $1472t-2112t^2+21$.
Their discrete maximum has ceiling $277$.
All other entries are computed by the same
rule. The positive surplus contradicts the
summed inequality.
\end{proof}

\begin{proposition}\label{prop:lower-seven}
For $(k,l)=(7,3)$, $D/M=2$ is impossible.
\end{proposition}
\begin{proof}
Center the labels to $j=-3,\ldots,3$ and
$i=-1,0,1$. The exchanged endpoint identity is
\[
 \prod_{j=-3}^3(F-j)=c(G^3-G)tF',\qquad W=\frac c{360}tG'.
\]
Here $m=M/b$. At the pole at infinity put
$\alpha=\lim G/F^2$, reflecting $G$ if necessary
to take $\alpha>0$. Leading coefficients give
$cm\alpha^3=1$, and at the pole at zero (if present)
the limit of $G/F^2$ is $-\alpha$ since there
$tF'/F\to-m$.

Write $\langle U\rangle(z)=M^{-1}\sum_{F(a)=z}e_F(a)U(a)$.
The traces $H=\langle W\rangle$, $S=\langle G\rangle$,
$Q=\langle G^2\rangle$ are polynomials by
Lemma~\ref{lem:fibre-trace}. The leading
coefficients of $H$ (degree two) and $Q$
(degree four) are $1/(180\alpha^2)$ and
$\alpha^2$, respectively. With a single pole,
$S(z)=\alpha z^2+\beta z+\gamma$.
Denote symmetric means by
$H_j=(H(j)+H(-j))/2$ and similarly for $S,Q$.
The endpoint residue formula gives at shared
points of early multiplicity $e$
\[
 eW=\frac{(-1)^{3-j}\,2}{\binom6{3+j}(3i^2-1)}
    =\frac{(-1)^{3-j}(3i^2-2)}{\binom6{3+j}}.
\]
The exclusive point has $W=0$.
As a result $H_0\geq-1/20$ and $H_2\leq1/3$.
Therefore
\[
 H_2-H_0=\frac1{45\alpha^2}\leq23/60,\qquad
 \alpha^2\geq4/69. \tag{L7}
\]
If both $j=\pm2$ fibres are complete, their
central late marks contribute $eW=1/3$ and
the other late marks contribute $eW=-1/6$.
In each fibre there are at least three times
its sum of $eW$ central marks, each consuming
at least one unit of multiplicity but
contributing zero to the trace $S$. All other
multiplicities have $|i|=1$. Hence
\[
 \tfrac12(|S(2)|+|S(-2)|)\leq1-3H_2.
 \tag{L8}
\]

If an exclusive mark is at $j=\pm2$, there
is just one pole. The three levels $0,\pm3$
are complete, so $9\alpha=S_3-S_0\leq2$,
contrary to (L7). If there is no exclusive
mark, or it is at $\pm1$, the levels
$0,\pm2,\pm3$ are complete, with $0\leq Q_j\leq1$.
Eliminating the constant and quadratic terms
from the even part of $Q$ gives
$45\alpha^2=Q_3-\tfrac94 Q_2+\tfrac54 Q_0\leq9/4$,
again contrary to (L7).

If the exclusive mark is at zero,
$8\alpha=S_3-S_1\leq2$, and
$H_2\geq-1/20+16/45=11/36$.
By (L8), $|S_2|\leq1/12$, whence
$5\alpha=S_3-S_2\leq13/12$, violating (L7).

If the exclusive mark is at an extreme,
reflect $F$ so that it is at $+3$. Then
$\gamma\geq-1$ and $S(-3)\leq1$ imply
$\beta\geq3\alpha-2/3$. By (L8),
\[
 6\alpha-\tfrac43\leq2\beta
  =\tfrac12(S(2)-S(-2))
  \leq1-3H_2\leq\tfrac{23}{20}-\frac1{15\alpha^2}.
\]
But $6\alpha+1/(15\alpha^2)$ on the positive
axis has minimum $9/\sqrt[3]{45}>149/60$.
This completes the exclusion.
\end{proof}

Together with Proposition~\ref{prop:comparable}
for the lower endpoint at one, these propositions
prove
\[
    \max\{1,(k-1)/l\}<D/M<k/(l-1).
\]
Every finite calculation in this subsection concerns
a specified binomial moment or a one-variable weight
bound, not a search over candidate curves or their
ramification tables. The pinned standard-library
program \texttt{check-lower.py} reproduces the cutoffs,
interpolation maxima and seventeen small-length rows
of Proposition~\ref{prop:lower-long}
(Appendix~\ref{app:checks}). The additional short-length
tables specify all weights and the elementary evaluation
rules. Their application to arbitrary multiplicities is
justified by the inequalities above.

%% file: modules/length-bound.tex
% Sources: evidence/log-surface-recheck.md, grid-cubic-cover.md,
% long-grid-primes.md, common-pole-primes.md (pinned research revision).
\subsection{Bounding the length of the early progression}
\label{subsec:length-bound}

We retain the assumptions of Lemma~\ref{lem:normalization} and
work in the strict interval
\[
  \max(1,(k-1)/l)<z=D/M<k/(l-1).
\]
Translate the labels of each map to consecutive integers starting
at zero. In this subsection we first establish a surface estimate
which uses the quoted logarithmic cotangent inequality, then a
small-prime argument which reduces the length to \(k\le24\).
The argument does not assume that \(z\) is nonintegral.

\begin{lemma}[Surface estimate]\label{lem:surface-estimate}
Let \(S\) be a smooth complex projective surface, \(B\) a reduced
simple normal crossings divisor, \(P=K_S+B\) a
\(\mathbb Q\)-effective class, and \(C\) a reduced irreducible
curve not contained in \(B\). With \(\nu:\widetilde C\to C\)
the normalization, set
\[
 e=e_{\rm top}(S\setminus B),\qquad
 h=-e_{\rm top}(\widetilde C\setminus\nu^{-1}B).
\]
Then, for all real \(w\ge1\),
\[
 C^2+3PC-3h-2(2PC-3h)w+2(3e-P^2)w^2\ge0. \tag{S}
\]
\end{lemma}
\begin{proof}
This is the form of the logarithmic curve inequality needed below.
We derive it from the Miyaoka--Langer vector-bundle inequality as
stated in Sabatino's v2 preprint \cite[Theorem 2.6, p.~9]{sabatino},
because a center-counting identity in Proposition 3.3 of that
preprint needs correction.

Blow up the original singular points of \(C\) outside \(B\)
(first-center index set \(I\)), the points of the original
boundary where \(C+B\) is not SNC, and then the further
centers until \(C'\) on \(T\) is smooth and meets the reduced
total boundary \(B_T\) with SNC union. Here \(B_T\) is by
definition the reduced union of the strict transform of \(B\)
and all exceptional curves, including those over the original
open surface. Write \(\pi:T\to S\),
\(E_i\) for the \emph{total} transform of each exceptional curve,
\(m_i\) for the multiplicity of the current strict transform
of \(C\), and \(x_i=2-b_i\) where \(b_i\) is the number of
current boundary branches through that center. Thus
\[
 E_iE_j=-\delta_{ij},\quad
 C'=\pi^*C-\sum_i m_iE_i,\quad
 K_T+B_T=\pi^*P+\sum_i x_iE_i.
\]
The reduced exceptional divisor over the original off-boundary
singularities is \(\sum_i q_i E_i\), with \(q_i=1\) on \(I\),
\(q_i=1-b_i=x_i-1\) at later centers over \(I\), and \(q_i=0\)
over the original boundary. Put \(q=\sum_i q_i m_i\).
It counts the extra punctures on the normalized curve.
Adjunction gives
\[
 \begin{aligned}
 \Sigma&=C^2+PC-h=\sum_i\Gamma_i,\\
 \Gamma_i&=m_i(m_i-x_i)+q_i m_i\\[-2pt]
 &=\begin{cases}
 m_i(m_i-1)&\text{over the original open surface},\\
 m_i(m_i-x_i)&\text{over the original boundary}.
 \end{cases}
 \end{aligned} \tag{S1}
\]
All summands are nonnegative. In particular the boundary term
has no extra \(+m_i\): for a triangle of lines in \(\PP^2\)
and a fourth line through one vertex, not an edge, \(P=0\)
and \(h=0\), so \(\Sigma=1\), whereas the uncorrected formula
gives two.

First let \(w\) be rational, put \(\alpha=1/w\), and write
\[
 L=K_T+B_T+\alpha C',\quad \eta_i=x_i-\alpha m_i,\quad
 N=\sum_{i\notin I}\eta_i^+ E_i,\quad A=\sum_{i\in I}\eta_i^+E_i,
 \quad P_0=L-N ,
\]
where \(v^+=\max(v,0)\). Both \(P_0\) and \(P_0-A\) are
\(\QQ\)-effective, since \(L=\pi^*P+\alpha C'+\sum x_iE_i\);
also \(P_0 A=A^2\).
Use a finite smooth projective cover \(f:Z\to T\) of degree \(d_0\)
on which the pullbacks \((1-\alpha)C'\) and \(N\) are integral,
and \(\Delta=(f^*(B_T+C'))_{\rm red}\) is SNC.
For completeness, take a common denominator \(a\) and a
sufficiently ample \(H\). For each component \(D_j\) of
\(B_T+C'\), take two general members of \(|aH-D_j|\), with
all divisors together SNC. Adjoin \(a\)-th roots of the two
sections vanishing on \(D_j\) plus the respective member.
At each point of $D_j$ at least one of its two auxiliary members
avoids that point, so the root of $D_j$ can be isolated locally.
Away from $D_j$ the auxiliary equations already have that
component as a unit. The remaining individual auxiliary branch
roots follow by division. Units have roots
locally analytically; the normalized composite cover is
locally a product of coordinate root covers, so smooth.

Write \(\mathcal R=f^*\Omega_T^1(\log(B_T+C'))\).
It injects into \(\Omega_Z^1(\log\Delta)\). First take the kernel
of the residue along \(C'\) restricted to
\(U=(1-\alpha)f^*C'\):
\[
 0\to\mathcal V\to\mathcal R\to\mathcal O_U\to0 .
\]
This kernel is locally free. The logarithmic Chern class formula
gives \(c_2(\mathcal R)/d_0=e-|I|+h+q\):
the blowups remove \(|I|\) points of the original open surface,
then removing \(C'\setminus B_T\) subtracts its Euler characteristic
\(-(h+q)\). Applying the exact sequence gives
\[
 c_1(\mathcal V)=f^*L,\qquad
 c_2(\mathcal V)/d_0=e-|I|+\alpha(h+q). \tag{S2}
\]
To see the second kernel, stop just after blowing up \(I\).
The support of \(N\) maps to finitely many boundary points
there. Near each such point take a local boundary equation
\(\lambda\) and pull back \(\dd\log\lambda\). Its residue on
\(C'\) is zero, and on each prime divisor in the support
of \(N\) it is a positive integer. Consequently its image
in each fiber on \(V=f^*N\) is nonzero, and the disjoint
supports over different points permit a section on all of \(V\).
Exterior product with that section gives a surjection
\[
 0\to\mathcal W\to\mathcal V\to\mathcal O_V(f^*L)\to0 .
\]
The kernel is locally free, with \(c_1(\mathcal W)=f^*P_0\)
and \(c_2(\mathcal W)=c_2(\mathcal V)\) by comparison of
\((1+f^*L)/(1+f^*L-V)\). In particular the determinant
of \(\mathcal W\) is \(\QQ\)-effective.

The cited Theorem 2.6 (Miyaoka--Langer) applies to the
rank-two locally free subsheaf
\(\mathcal W\subset\Omega_Z^1(\log\Delta)\), whose determinant
is \(\QQ\)-effective; the inclusion need not be injective
on every fiber. Its inequality reads
\[
 0\le3c_2(\mathcal W)-c_1(\mathcal W)^2+\tfrac14 Z_-^2
\]
where \(Z_-\) is the negative part of the Zariski decomposition
of \(c_1(\mathcal W)\). If \(H_1,H_2\) are the positive
parts of \(f^*P_0,f^*(P_0-A)\), then \(H_1\ge H_2\)
by maximality of the nef positive part in compatible effective
representatives. Indeed, a positive excess of the second
positive part would be supported on the negative-definite
support of \(Z_-\), and would intersect each of its own
components nonnegatively (nefness of \(H_2\), orthogonality
of \(H_1\)), a contradiction. Therefore
\[
 H_1^2\ge H_2^2\ge d_0(P_0-A)^2=d_0(P_0^2-A^2),
 \qquad Z_-^2\le d_0 A^2.
\]
Substitute these bounds and (S2), and expand the squares in
the orthogonal total-transform basis. This gives
\[
 0\le3e-P^2-2\alpha(PC-\tfrac32h)-\alpha^2C^2+\sum_i T_i,
\quad
 T_i=
 \begin{cases}
 3(\alpha m_i-1)+\eta_i^2-\frac14(\eta_i^+)^2&i\in I,\\
 3\alpha q_i m_i+\min(\eta_i,0)^2&i\notin I .
 \end{cases}
\]
For \(i\notin I\), \(T_i\le\alpha^2\Gamma_i\):
if \(x_i=1\), use \(((\alpha m_i-1)^+)^2\le
\alpha^2m_i(m_i-1)\); if \(x_i=0\), the original boundary case
is equality and the off-boundary case follows by subtracting
\(3\alpha m_i\). On \(I\), \(m_i\ge2\), and \(T_i\) equals
\(1-\alpha m_i+\alpha^2m_i^2-\tfrac14((2-\alpha m_i)^+)^2\).
For \(\alpha m_i\le2\) it is \(3\alpha^2m_i^2/4\);
otherwise \(m_i\ge3\) and it is at most \(\alpha^2m_i^2\).
Both are at most \(3\alpha^2\Gamma_i/2\). Thus substitute
\(\sum_i T_i\le3\alpha^2\Sigma/2\) and multiply by
\(2/\alpha^2\) to obtain (S). Continuity extends it to real \(w\).
\end{proof}

\begin{lemma}[The cubic covering estimate]\label{lem:cubic-cover}
Set \(K=kl,\ e_0=(k-1)(l-1),\ L_0=(k-1)M+(l-1)D\),
\(c=\lceil z\rceil,\ B_0=k+l-3-c\).
For \(k\ge4\), write \(x_T,y_T\) for the multiplicities at
each shared mark and put
\[
 a_T=\min(x_T,y_T),\quad u_T=\min(x_T,(y_T-x_T)^+),
 \quad v_T=\min(y_T,(x_T-y_T)^+).
\]
Let \(A,U,V\) be their respective sums. Then, for \(w\ge1\),
\begin{align}
0\le{}&MD+3L_0+\tfrac94K-(4L_0+8K)w+
 (2e_0+8K-2B_0)w^2\notag\\
&-\frac{(A-K(8w/3-3/2))^2+(U-Kw/3)^2+(V-Kw/3)^2}{K}.
\label{eq:cubic-cover}
\end{align}
\end{lemma}
\begin{proof}
Take cyclic degree-three covers of the two coordinate lines,
defined by \(u^3=\prod_i(X-i)^{a_i}\) and
\(v^3=\prod_j(Y-j)^{d_j}\), with exponents in \(\{1,2\}\)
and sums divisible by three. Their smooth projective
normalizations have genus \(k-2,l-2\), respectively, by
Riemann--Hurwitz, with no ramification at infinity. The
exponents can be chosen so that their product cover pulls
back connectedly to the punctured source. Indeed,
there are at least two distinct early labels admitting a
shared early-simple point, since three rows without such a
point would consume at least \((3M-1)/2>M+b-2\) nonpolar
ramification. Likewise there is a shared late-simple point.
Fix the late exponents; choose \(P\) late-simple and \(Q\)
early-simple on another early row. The local monodromy at
\(T\) is \((a_{i_T}x_T,d_{j_T}y_T)\pmod 3\).
Fixing \(a_{i_P}\), the determinant of the two vectors is
linear in \(a_{i_Q}\) with nonzero coefficient \(-d_{j_P}\).
One of the two choices is nonzero; the remaining \(k-2\ge2\)
exponents adjust the total sum. Thus the two loops generate
\((\ZZ/3)^2\). Primitivity of the original image identifies
the degree-nine connected covering curve with the normalization
of its irreducible reduced pullback image.

On the product of the covering curves take all labelled and
infinite fibers as boundary. Blow up each finite grid center
once and each of the two intersections of its exceptional curve
with the original axes once. At each infinite grid center
blow up boundary crossings until the curve avoids them.
Write \(C\) for the strict transform and \(P_1=K_S+B\).
Keeping the full reduced boundary preserves the open surface
and pulls back its log-canonical class; hence
\[
 P_1^2/9=2e_0,\quad e_{\rm top}(S\setminus B)/9=e_0,\quad
 P_1 C/9=L_0.
\]
In the finite grid the local cover is \((s,t)\mapsto(s^3,t^3)\).
For an original branch of multiplicities \(x,y\), there
are \(3g\) normalized lifts of multiplicities \(x/g,y/g\)
where \(g=\gcd(3,x,y)\). The three successive center
multiplicities are therefore three times the sums, in
that grid, of \(a_T,u_T,v_T\). At infinity the subtraction
algorithm on the pole orders gives a total self-intersection
loss \(9MD\). Indeed the joint contribution of two branches of
orders \((a,b'),(c',d')\) to successive squared center
multiplicities is \(\min(ad',b'c')\): subtract the smaller-order
coordinate in each branch, and if the two directions diverge
or one reaches equality, the current product completes this
minimum. This proves the formula inductively including
self-pairs. From the original self-intersection \(18MD\)
and Cauchy--Schwarz on the \(K\) finite grids,
\[
 Z=C^2/9\le MD-(A^2+U^2+V^2)/K.
\]
Delete from the boundary the first exceptional curve in each
finite grid and the six infinite axes (their strict transforms).
Denote their disjoint union by \(R\), put \(P'=P_1-R\),
and put \(J=A-U-V\). Then \(P'C/9=L_0-J/3\).
If \(s_0\) is the number of shared marks and \(r_0\) the number
having \(x_T=y_T\), the original punctured normalization
has negative Euler characteristic at most \(s_0\).
The open covering is unramified and deleting the first
exceptional curves restores at least \(3r_0\) normalized
points. Since \(J-r_0\le A-s_0\) pointwise by
\(a_T-u_T-v_T\le a_T-1\) when \(x_T\ne y_T\), the new
normalized negative Euler characteristic divided by nine
is at most \(A-J/3\).

The \(K\) deleted exceptional curves have self-intersection
\(-3\), with \(P_1\)-intersection zero. The three early
infinite axes have self-intersection \(-3\) and \(P_1\)-intersection
\(3(l-1)\); the three late axes have self-intersection
\(-3c\) and \(P_1\)-intersection \(3(k-1)\).
At each infinite grid, the early axis participates in only
the first blowup, the late axis in \(c\) (including equality).
Adjunction counts the open Euler characteristic restored by the
deletion as \(-P_1R\). Thus
\[
 \frac{2}{9}\big(3e_{\rm top}(S\setminus(B-R))-(P')^2\big)
 =2e_0+\frac23 K-2B_0 .
\]
The product has effective canonical divisor (both factors
have positive genus), as does its blowup, so \(P'\) is
effective. Apply Lemma~\ref{lem:surface-estimate} with the
new SNC boundary and divide by nine:
\[
 0\le Z+(3-4w)(L_0-J/3)+(6w-3)(A-J/3)
              +(2e_0+2K/3-2B_0)w^2 .
\]
Here the use of the upper bound on the negative Euler
characteristic is legitimate because \(6w-3>0\).
Substitute \(Z\) and complete the three squares to get
\eqref{eq:cubic-cover}.
\end{proof}

\begin{lemma}[Small-prime obstruction]\label{lem:small-prime-length}
Let \(3\le p<k\) be prime, \(s=\min(l,p)\).
For \(L\ge3\), let \(c_p(L)\) denote the third smallest size
of a nonempty residue class of \(0,\dots,L-1\) modulo \(p\)
(repetitions counted). If
\[
 p c_p(l)<k,\quad c_p(k)<l,\quad D<p^2,\quad
 (s-1)D>(p-1)M ,
\]
then
\[
 (p(p-1)-k)(M\bmod p)\le D .
\tag{P}
\]
Here the residue is in \(0,\dots,p-1\).
\end{lemma}
\begin{proof}
Embed the finitely generated coefficient and mark field in
\(\mathbb C_p\) (map a transcendence basis to algebraically
independent elements and extend algebraically). Work on the
finite metric tree of discs containing the marks and poles,
with tails extended to the marked points and infinity.
At a disc \(v=\{|t-t_0|\le r\}\) use the Gauss norm,
\(\|t-a\|_v=\max(r,|t_0-a|)\), multiplicative on rational
functions. For \(A=F,G\) put \(H_A=\max(0,\log\|A\|_v)\).
An outgoing slope of \(\log\|A-i\|\) is the actual pole
multiplicity minus the multiplicity of the actual roots of
\(A-i\) in that direction. This follows by factoring
into linear factors, in the exterior direction using equality
of total root and pole degree. The same integer with opposite
sign is the order at that direction of the normalized rational
reduction after cancellation. Insert at all norm-one
crossings a vertex, called an \(A\)-boundary when adjacent
to an edge where \(H_A>0\). Its reduction is a nonconstant
rational map. If \(H_A>0\), the normalized reductions of
all \(A-i\) coincide; a direction without actual poles
then containing one label contains all labels.

At a boundary with reduction \(h^{p^a}\) and \(h\) separable
of degree \(r_0\), any \(t_0'\) distinct finite residue targets have
at least \((t_0'-1)r_0+2-b\) distinct preimage directions
without actual poles: Riemann--Hurwitz bounds total
separable-map ramification by \(2r_0-2\), poles account
for \(r_0-b'\) if there are \(b'\) reduced poles, and
at most \(b-b'\) further directions contain actual poles.
Of these at least \((t_0'-2)r_0+4-2b\) are simple for
\(h\), by subtracting from twice the distinct count the
total multiplicity \(t_0'r_0\).
The sum of reduction degrees over all \(A\)-boundaries
is the total degree of \(A\): sum outgoing slopes
from the norm-one boundary into positive regions, using
harmonicity at interior vertices and cancellation along edges.
At the ends only the actual pole multiplicities remain.

At any \(G\)-boundary select the three smallest nonempty
late residue classes. At least \(r_0+4-2b>2-b\) simple
directions are free of actual poles, so one also avoids
all exclusive marks. As \(D<p^2\), the inseparable
multiplicity is at most \(p\); the total late multiplicity
there is at most \(p c_p(l)\). If \(H_F>0\), this direction
has all \(k\) early labels, impossible. Hence \(H_F=0\)
at every \(G\)-boundary. The tree maximum principle now gives
\[
 H_F/M\le H_G/D. \tag{P1}
\]
On each positive \(F\)-component there is no \(G\)-boundary
in its interior, so the difference is harmonic there,
nonpositive on the boundary, and constant sufficiently far
along terminal rays (pole orders are proportional).
Truncating those rays gives the assertion.

Consider an \(F\)-boundary with reduction degree \(n\)
not divisible by \(p\). Its reduction \(f\) is separable.
Use the three smallest early classes as above; some shared
simple direction has total early multiplicity at most
\(c_p(k)<l\), so \(G\) is bounded there. Thus the vertex
has \(H_G=0\) and by (P1) is also a \(G\)-boundary,
with reduction \(g\). Each reduced pole of \(f\) is a
pole of \(g\), and the corresponding orders satisfy
\(d_i/n_i\ge D/M\) by (P1) along its outward edge.

Suppose \(g\) separable. Choose a pole with \(p\nmid n_i\)
and move it to infinity in the residual coordinate \(x\).
In its Laurent expansion put
\[
 e_i=\max\{r\in\ZZ:p\nmid r,\ [x^r]g\ne0\}.
\]
It may be negative. Existence follows from \(\dd g\ne0\).
Choose \(1\le a\le p-1\) with \(an_i\equiv
sd_i-e_i\bmod p\); the residue is nonzero, whether \(d_i\)
is divisible by \(p\) or not. Consider
\[
 \omega=\frac{f^a\,\dd g}{\prod_{j=0}^{s-1}(g-j)} .
\]
It is regular at all reduced poles since
\((s-1)d_h-an_h>0\) at common poles, and similarly at
poles of \(g\) alone. All other poles are simple,
with residue \(u f(x_0)^a/\prod_{v\ne j}(j-v)\) at a
root \(g-j\) of multiplicity \(u\). These residues are
in \(\mathbb F_p\) except possibly for one direction:
a direction without actual poles but with late marks and
no shared mark uses up an exclusive point; directions
containing actual poles but regular for \(g\) number at most
\(b-1\). The possible final residue is also in \(\mathbb F_p\)
by the residue theorem. Partial fractions now give the
expansion at infinity \(\omega=\sum_{v\ge0}A_v x^{-v-1}\dd x\),
with \(A_{pv}=A_v^p\). But its first nonzero index is
\(sd_i-e_i-an_i>0\), divisible by \(p\). This contradiction
does not replace \(e_i\) by \(d_i\) in wild ramification.

Therefore \(g\) is inseparable. Since the early labels
meet every residue class, at least \((p-1)n+2-b\)
directions without actual poles contain early labels,
and at least \((p-1)n\) contain shared marks. Each
such direction contributes at least \(p\) to the late
multiplicity, because \(g\) is a \(p\)-th power.
Sum \(n\) over all such selected \(F\)-boundaries, denoting
the sum by \(N\). The directions counted for different vertices
do not overlap: an open direction without actual poles
starting at an \(F\)-boundary remains bounded for \(F\),
by the slope formula along every path deeper into it, hence
contains no other \(F\)-boundary. Intersecting directions
would force one to contain the other boundary.
There are at least \(p(p-1)N\) late multiplicities in
those directions but at most \(kN+2-b\) distinct late points
(the early multiplicity is at most \(kN\)). The entire
nonpolar late ramification is \(D+b-2\). Thus
\(p(p-1)N-kN-(2-b)\le D+b-2\).
All other early reduction degrees are multiples of \(p\);
their sum together with \(N\) is \(M\), so \(N\ge M\bmod p\).
This proves (P) when its coefficient is positive,
and otherwise it is automatic.
\end{proof}

\begin{proposition}\label{prop:length-bound}
Under the strict degree-ratio hypotheses, \(k\le24\).
\end{proposition}
\begin{proof}
Suppose \(k\ge25\).
To use Lemma~\ref{lem:small-prime-length} we need the bounds
\[
 l=3,4:\ M\le32;\qquad l\ge5:\ D<8k. \tag{P2}
\]
Put \(x=M/l,\ y=D/k,\ u=1/l,\ v=1-u,\ t=1/k\).
Each \(x_T\ge a_T+v_T\), so \(A+V\le kM\).
The sum of the first and third squares in
\eqref{eq:cubic-cover} is at least half the square of their
sum. Dividing by \(kl\) and bounding
\(c\le k/(l-1)+1-1/(l-1)\) gives
\[
\begin{split}
0\le{}&xy+(3-4w)((1-t)x+vy)+9/4-8w+C_0w^2\\
&-\tfrac12(3w-3/2-x)^2_+,\quad w\ge1,\\
 C_0={}&10-4u+2u^2/v-(4-10u+2u^2/v)t .
\end{split} \tag{P3}
\]
For \(l=3,4,\ M\ge33\), take \(w=(3+x/v)/4\).
The \(y\) coefficient vanishes. Bound the \(t\) coefficient
in \(C_0\) above by \(-1\); the resulting expression
increases with \(t\), because \((4w-3)x>w^2\).
At \(t=1/25\), writing \(h=x-33/l\ge0\), its value
is bounded above respectively by
\[
 -(601h^2+6994h+985)/3200,\qquad
 -359h^2/1350-1121h/450-3239/2400 .
\]
Both are negative. For \(l\ge5,\ y\ge8\), take
\(w=2y/5\) and discard the square. The \(x\) coefficient
\(y+(3-4w)(1-t)<0\), so replace \(x\) by \(vy<x\).
Bound the \(t\) coefficient in \(C_0\) above by \(-2\)
and take \(t=1/25\), since \((4w-3)vy>2w^2\).
The resulting expression increases with \(u\), with
derivative at least \(-y^2+(4w-3)(49/25)y-4w^2>0\).
At \(u=1/5,\ h=y-8\) the resulting bound is
\(-(584h^2+5584h+1671)/2500<0\). This proves (P2).

For \(l\ge5\), choose two distinct primes \(p\) with
\(2p\ge k+3,\ p-1\le4(k-1)/5,\ p(p-1)>9k\).
For \(k\ge48\), apply Nagura's theorem (between \(a\)
and \(6a/5\) there is a prime for \(a\ge25\)) twice
starting at \((k+2)/2\); both primes are less than
\(0.72(k+2)\) and satisfy the displayed inequalities.
For smaller lengths the following pairs suffice:
\[
\begin{array}{c|rrrr}
 k&25\text{--}30&31\text{--}35&36\text{--}43&44\text{--}47\\\hline
p&17,19&19,23&23,29&29,31
\end{array}
\]
Both progressions have at least three singleton residue
classes, so \(c_p(k)=c_p(l)=1\). When \(l\ge p\),
\((s-1)z>p-1\) since \(z>1\); otherwise
\((l-1)z>4(k-1)/5\ge p-1\).
By (P2), \(D<p(p-1)-k\), so (P) makes both primes
divide \(M\). Their product exceeds \(D>M\).

For \(l=3,4\), \(M\le32\).
If \(k\ge60\), Nagura gives \(0.55k<p<0.66k\),
so \(c_p(k)=c_p(l)=1\), and
\((l-1)z>2(k-1)/3>p-1\).
Also \(p(p-1)-k>0.3025k^2-1.55k>16k>D\).
Then \(p\mid M\), although \(p>32\).

Only \(25\le k\le59,\ l=3,4\) remains.
In a row \([a,b_0]\) of the following table put \(J=l-1\).
All listed primes satisfy \(p<a\),
\(c_p(l)=1,\ c_p(k)\le c_p(b_0)<l\), and
\(p(p-1)-b_0>p^2/2\). With \(M\bmod p\ge2\), (P)
excludes every \(D\) in the open interval
\(((p-1)M/J,p^2)\).
\[
\begin{array}{c|c|c|l}
l&[a,b_0]&\text{reserve}&\text{successive primes}\\\hline
3&25\text{--}30&13&17,19,23\\
3&31\text{--}32&17&19,23,29\\
3&33\text{--}48&17&19,23,29,31\\
3&49\text{--}59&29&31,47\\
4&25\text{--}45&17&19,23\\
4&46\text{--}59&29&31
\end{array}
\]
For \(M=1\) the first ordinary prime suffices, since
\(D<p(p-1)-k\). For \(2\le M\le32\), at most one
ordinary prime must be omitted (only if \(M=p,p+1\)).
If omitting the first, start at the reserve, whose residue
is at least two for those \(M\).
For each row the entry first used satisfies
\((p-1)l\le J(a-1)\). Consecutive \emph{ordinary} primes \(q,r\)
satisfy \((r-1)32<Jq^2\), and the final ordinary prime
satisfies \(32b_0\le Jq^2\). If an ordinary prime \(p\) is
omitted, then \(M=p\) or \(p+1\). For a new adjacency
\(q,r\) across that prime, including the case that \(q\) is
the reserve because \(p\) was first, test the weaker
\((r-1)(p+1)<Jq^2\). In particular in the first row, for
the jump from 13 to 19 over 17, this is
\(18\cdot18=324<2\cdot13^2=338\), not the comparison
with \(M=32\). If the final ordinary prime is omitted,
use \((p+1)b_0\le Jq^2\) for the resulting last prime \(q\).
This includes the last row with only one ordinary prime:
\(32\cdot59\le3\cdot29^2\). All these are direct integer
comparisons on the six rows.
The open intervals therefore overlap and cover the
strict interval \(( (k-1)M/l,kM/J)\) by their endpoints.
All possible \(D\) have been excluded.
\end{proof}

Here the sole surface input is the inequality stated in Sabatino v2,
Theorem 2.6, in Lemma~\ref{lem:surface-estimate}; Nagura's prime-interval
theorem is the classical result in \cite[p.~180]{nagura}. No degree quadruple screening is needed
to bound the length, and the estimate allows arbitrary
multiplicities, both pole configurations, and the permitted
exclusive point.

%% file: modules/integer-ratio.tex
% Sources: evidence/integer-short.md, integer-grid-degree.md,
% integer-slope-end.md, one-hole-minimax.md and the three double-slope cases.
\subsection{Excluding integral degree ratios}
\label{subsec:integer-ratio}

\begin{proposition}\label{prop:integer-ratio}
Under Lemma~\ref{lem:normalization} in the strict ratio interval,
\(D/M\) is not an integer.
\end{proposition}
Throughout this subsection suppose \(D=dM\), \(d\ge2\)
integral, and write \(n=k\), \(J=l-1\). The degree window and
Proposition~\ref{prop:length-bound} give
\[
 Jd+1\le n\le\min(24,(J+1)d),\qquad J,d\ge2.
 \tag{I1}
\]
We use the positive label grids \(0,\ldots,n-1\) and
\(0,\ldots,J\). Define normalized traces \(P,Q\) by
\[
 Ph(x)=M^{-1}\sum_{F(t)=x}h(G(t)),\quad
 Qf(y)=D^{-1}\sum_{G(t)=y}f(F(t))
\]
with multiplicity in the fibers. The degree bounds are
\(\deg Ph\le d\deg h,\ \deg Qf\le\lfloor\deg f/d\rfloor\):
there are no finite poles of the traces, and the asserted
bounds hold at infinity. A complete fiber is one without
an exclusive mark. For a single pole, put
\(c=\lim G/F^d\ne0\). The leading coefficients of monic
polynomials of degrees \(s,sd\) are multiplied by \(c^s,c^{-s}\)
under \(P,Q\), respectively, since all branches at infinity
give these same leading limits.

\paragraph{Complete fibers and the double-pole case.}
First suppose the pole is single, every early fiber is complete,
and the two late endpoint fibers are complete. Let \(p=P(Y)\).
Then \(0\le p(i)\le J\) for each early label, and the linear
polynomial \(Qp=Y+\beta\) has its endpoint values in \([0,J]\).
Thus \(\beta=0\), with equality in the two endpoint averages.
Consequently on both endpoint fibers \(p(F)=G\) pointwise.
The degree of \(Q(p^2)-Y^2\) is at most one, since the leading
terms cancel. It vanishes at the endpoints and therefore
identically. The trace of \((p(F)-G)^2\) on each late label is
zero, with real nonnegative summands (the possible late-only
point is real by uniqueness). Hence \(p(F)=G\) at all late marks.
There are at least \(JD+1>D\) distinct late marks, and both
maps are polynomials, so \(G=p(F)\) identically.
Primitivity gives \(M=1\).

We recall the following elementary real-root fact. If all roots
of each of two distinct levels of a real polynomial of degree
\(N\ge2\) are real, its derivative has only simple real roots.
For each level, Rolle's theorem, with multiplicities included,
accounts for every derivative root: one simple root between
successive distinct roots of the level and the multiplicity
minus one at each repeated root. A repeated derivative root
would belong to both levels, impossible. Consequently the
\(N\) closed monotone branches each have a root at both levels
(a shared critical endpoint counts in both branches), and each
intermediate level has exactly one simple interior root on
each branch. If the single late-only mark above belongs to
an interior label, the corresponding root of \(p(X)-j\)
lies in the early interval \([0,n-1]\); it is simple.
Its companions are integers, and the root sum agrees with
that of \(p(X)-0\). This forces the missing early value to be
an integer, a contradiction. In particular the case of a
complete early side leaves only complete sharing or a late-only
point on an endpoint.

For two real poles both marked sets are completely shared.
On the late grid \(QP\) is a stochastic matrix; its powers
are bounded in the maximum norm. It restricts to polynomials
of degree at most two (evaluation is injective since \(J\ge2\)).
If \(c_1,c_2\) are the real nonzero pole limits of \(G/F^d\),
its triangular matrix on \(1,Y,Y^2\) has diagonal
\(1,\lambda_1,\lambda_2\), where
\[
 \lambda_s=\tfrac14(c_1^s+c_2^s)(c_1^{-s}+c_2^{-s}).
\]
Each pole contributes half the inverse branches. Since
\(\lambda_2\ge1\), boundedness forces \(\lambda_2=1\);
also the eigenvalue 1 has no nontrivial Jordan block.
There exists a nonconstant real polynomial \(h\), of degree
\(u\le2\), with \(QPh=h\). Comparing its leading term gives
\(\lambda_u=1\) and \(c_1^u=c_2^u\).
Put \(f=Ph\). On the bipartite graph of actual shared labels,
\(f,h\) are weighted averages of each other's values with
positive weights on each edge. Taking the maximum on each
connected component propagates equality along every edge,
so \(f(F)-h(G)\) vanishes at all shared points.
Its leading terms at both poles cancel; the pole-degree
sum is strictly less than \(uD\), whereas there are at
least \(JD\ge uD\) shared points. Hence \(f(F)=h(G)\).
Primitivity makes the degree of \(G\) over \(\CC(F)\) equal to
\(M\); thus \(2\le M\le u\le2\), forcing \(M=u=2\).
The image equation \(f(X)-h(Y)\) is irreducible over
\(\CC(X)\), and has constant leading coefficient in \(Y\);
all its finite points occur in the proper normalized image.
Complete sharing now gives the full inverse-image equality
\[
 \{0,\ldots,n-1\}=f^{-1}\big(h(\{0,\ldots,J\})\big). \tag{I2}
\]
The same equality holds for the completely shared single-pole
case, with \(f=p,h(Y)=Y\). There are at least two target
levels on the right in either case.

A real polynomial of degree \(N\ge3\) cannot have the full
inverse image of such a target set equal to consecutive
integers. Choose two adjacent target levels \(a<b\) and
make the leading sign positive, if needed reflecting the
target. By the real-root fact every branch has both roots,
and between these two roots there is no other integer:
its value would belong to the target strictly between
\(a,b\). Thus each branch's root moves exactly one unit.
If \(N\) is odd, the increasing branches outnumber the
decreasing branches by one, so the root sum increases by one.
If \(N\) is even, pair the branches from left to right.
Each pair \(v\le w\) moves to \(v-1,w+1\), increasing
the sum of squares by \(2(w-v)+2\).
Both conclusions contradict Vi\`ete's formulas, as for
\(N\ge3\) the first two power sums do not change with the
constant term. In (I2), \(N=2d\) for two poles and \(N=d\)
for one. For a quadratic, the consecutive set is symmetric
about its axis, and the values on the grid of distances
from the axis are a constant plus a multiple of their
squares. The squared distances (starting at \(0\) or \(1/2\)
with step one) have strictly increasing gaps, so cannot
give the at least three equally spaced late labels.
This eliminates complete sharing.

\paragraph{One missing point: a uniform bound on \(M\).}
Only the single-pole case with one exclusive point remains.
If late-only, it is on an endpoint; reflect the late grid
so it belongs to \(J\). Write \(l=J+1\), and form matrices
\(N,U,V\) with entries the number of distinct shared points,
the early multiplicities, and the late multiplicities in
each cell, divided by \(M\); write \(s=\sum N_{ij}\).
Then
\[
 U,V\ge N,\quad \sum(U-N)\le n-s,\quad
 \sum(V-N)\le ld-s,\qquad n-1\le s\le n.
\]
Put \(K=J-1\) in the late-only case, \(K=J\) in the early-only
case. Let \(h_P,h_Q\) denote the unit vectors of evaluations
of the monic degree-\(d\) orthogonal polynomials on the
complete early labels and on the entire early grid respectively
(using an unweighted Euclidean norm and inserting zero at
the deleted label for \(h_P\)). Write \(L_P,L_Q\) for the
norms before normalization, \(R=L_P/L_Q\),
\(u=\|h_P\|_\infty,\ v=\|h_Q\|_\infty\).
Define
\[
 w_B(j)=2j/B-1\ (0\le j\le B),\quad w_B(j)=0\ (j>B),
 \qquad X=h_Pw_J^{\mathsf t},\quad Y=h_Qw_K^{\mathsf t}.
\]
Both matrices are orthogonal to the all-ones matrix.
The trace leading coefficients and orthogonality imply
\[
 \langle X,U\rangle=2cL_P/J,\qquad
 \langle Y,V\rangle=d(K+1)(K+2)/(6cL_Q).
\]
The first follows by projecting \(P(Y)\) to degree \(d\),
the second by projecting \(Qh_Q\) to degree one and using
\(\sum_j j w_K(j)=(K+1)(K+2)/6\).
The two expressions have the same sign. Replacing \(U,V\)
by \(N\) loses at most \(u(n-s),v(ld-s)\), so geometric
mean and orthogonal projection onto the constant and \(X+Y\)
give, with \(g=\|X+Y\|^2\),
\[
 \sum N_{ij}^2\ge\frac{s^2}{nl}
 +\frac{(2\sqrt{d(K+1)(K+2)R/(3J)}
                  -u(n-s)-v(ld-s))_+^2}{g}. \tag{I3}
\]

For the companion upper bound, start on \(\PP^1\times\PP^1\)
with all marked and infinite fibers as reduced boundary,
and blow up boundary crossings until the strict image curve
avoids them. The logarithmic canonical degree is \(LM\),
where \(L=n-1+Jd\), its square and the open-surface Euler
characteristic are \(2e,e\) with \(e=J(n-1)\). The class
is effective by pullback. The normalized open curve has
negative Euler characteristic \(sM\), since there is
one exclusive point and a single pole. With local orders
\(x_p,y_p\), the successive squared multiplicities of
the blowups at a grid equal
\(\sum_{p,q}\min(x_p y_q,y_p x_q)\), by the subtractive
algorithm in the cubic-cover proof. At infinity the loss
is \(MD\). In each finite grid every ordered pair of distinct
branches costs at least one, and a self-pair costs \(x_p y_p\),
at least either side's multiplicity.
Take \(H=n\) if late-only and \(H=ld\) if early-only,
so \(HM\) is the total multiplicity of the entirely shared side.
The final self-intersection \(Z\) satisfies
\(Z\le M^2(d-\sum N_{ij}^2)-(H-s)M\).
Lemma~\ref{lem:surface-estimate}, with \(w=Mx\ge1\),
yields
\[
 \sum N_{ij}^2+2Tx-2ex^2\le d+(3L-H-2s)/M,\quad T=2L-3s.
\]
Here \(T\ge T_0=2L-3n\ge0\). Optimizing at
\(x=\max(1/M,T/(2e))\) gives
\[
 \sum N_{ij}^2+\frac{T^2}{2e}\le
 d+\frac{3L-H-2s}{M}+\frac{(2e/M-T_0)_+^2}{2e}. \tag{I4}
\]
The right side is nonincreasing as \(M\) grows
(\(3L-H-2s\ge0\)).

We describe an exact finite comparison interface to make the
small-degree computation transparent. On a grid
\(0,\ldots,N_0\), the minimal Euclidean norm \(L_a(N_0)\)
of a monic degree-\(a\) polynomial has square
\[
 L_a(N_0)^2=\frac{(N_0+a+1)!}
 {(N_0-a)!(2a+1)\binom{2a}{a}^2}.
 \tag{I5}
\]
Indeed take \(B(X)=X^{\underline a}(X-N_0-1)^{\underline a}\).
Summation by parts against its \(a\)-th forward difference
gives \(\sum f(X)\Delta^a B(X)
=(-1)^a\sum_{X=a}^{N_0}B(X)\nabla^a f(X)\).
Thus \(a!\Delta^a B/(2a)!\) is monic and orthogonal
to all lower degrees; using it as \(f\) and Vandermonde's
convolution proves (I5). On any \(N_0+1\) distinct integer
nodes the minimum norm is no lower: compress the ordered
nodes to consecutive integers by a nonexpansive piecewise
linear map (constant beyond the extremes), projecting all
roots to the real line first. No node-to-root distance
increases.

Let \(a_B=(B+1)(B+2)/(3B)=\|w_B\|^2\).
Since \(\langle h_P,h_Q\rangle=R\) by leading coefficients,
in the late-only case \(R=1,\ u=v,\ g=a_J+a_K+2Ka_K/J\).
In the early-only case use
\(g=2a_J(1+R)\le4a_J,\ u\le1,\ 
R\ge\sqrt{(n-1-d)/(n+d)}\), the latter from (I5)
and grid compression. Except for \(d=2,\ n=5,6\), these
bounds suffice; in those cases use the actual deleted-node
orthogonal quadratic, given on centered nodes \(x_i\) by
\(x^2-x\sum x_i^3/\sum x_i^2-\sum x_i^2/|I|\),
where \(I\) is the complete-node set.
The vector \(h_Q\) is obtained by normalizing the forward
difference of \(\binom{i}{d}\binom{n+d-1-i}{d}\)
with leading coefficient chosen positive.

Subtract the right side of (I4) from (I3) plus \(T^2/(2e)\).
This is a quadratic plus the square of a positive part of
an affine function. Its minimum on \(s\in[n-1,n]\)
is among the two endpoints, the kink, and the two
quadratic vertices in their valid ranges.
Round each square root to enclosing multiples of \(10^{-7}\)
by integer square roots, taking lower bounds in the positive
part's constant and upper bounds in \(u,v,g\).
For each of the 110 triples in (I1), for each direction and
required deletion, test the first \(M_0\in[1,45]\) making
that minimum strictly positive; take \(M_*=M_0-1\), or the
maximum over deletions. Monotonicity of (I4) justifies the
bound for every larger \(M\), not only tested degrees.
The exact results are:
\[
\begin{array}{c|r|r|c|r}
\text{exclusive side}&\#(J,d,n)&\sum M_*&
 \max(M_*,J,d,n)&M_* \text{ for }(J,d)=(2,2),\,n=5,6\\\hline
F&110&2740&(40,11,2,23)&32,\ 24\\
G&110&2333&(44,2,2,5)&44,\ 33
\end{array}
\]
In particular \(M\le44\), and \(M\le39\) in the special
early-only double-ratio cases. All formulas used for this table
are inequalities in the safe direction; they do not assume
the existence of the candidate curves.

\paragraph{Finite differences and a second reduction.}
Set aside \(J=d=2\) temporarily. If the late-only point is
\(\alpha\), write \(z_0=F(\alpha)\), \(e_\alpha\le D\)
for its late multiplicity. For \(1\le a\le Jd-1=r\),
the polynomial \(DQ\binom Xa\) has degree \(<J\);
its \(J\)-th difference on the late grid gives
\(e_\alpha\binom{z_0}{a}\in\ZZ\).
In particular \(z_0\in\QQ\). If its reduced denominator
is divisible by a prime \(p\), taking \(a=r\) gives
\(p^{r+v_p(r!)}\mid e_\alpha\): the factors of the numerator
after clearing the denominator are all \(p\)-units.
But
\[
 e_\alpha\ge\min(3^r,2^{r+\lfloor r/2\rfloor+\lfloor r/4\rfloor})
 >22(r+1)\ge44d .
\]
The strict inequality holds at \(r=5\) and persists by
doubling; \(r\ge5\) here. This is impossible, so \(z_0\)
is an integer outside the early grid.

Put \(A=n-1\) for late-only and \(A=n-2\) for early-only.
From \(s\)-th differences of \(DQ\binom{X}{sd}\) we obtain
for \(1\le s\le J\)
\[
 \frac{D\,s!}{(sd)!\,c^s}\in\ZZ . \tag{I6}
\]
For \(a=sd\le A\), set \(h_a=1\) if no early point is
exclusive. Otherwise, with incomplete label \(i_*\), let
\(h_a\) be the gcd over all \(a+2\)-node consecutive
subintervals starting at \(v_0\) of
\(\binom{a+1}{i_*-v_0}\) if the deleted node belongs
to the interval, and \(1\) otherwise.
The polynomial \(H_0=MP\binom Ys\) has integer values
on complete nodes. If a full subinterval exists, its
\(a\)-th difference gives integer \(a!\) times the leading
coefficient immediately. Otherwise each \((a+1)\)-st
difference vanishes, so the binomial coefficient multiplying
the missing value makes it integral; taking the gcd shows
\(h_a H_0\) is integer-valued on the early grid. Hence
\[
 h_{sd} M\frac{(sd)!}{s!}c^s\in\ZZ . \tag{I7}
\]
Norm bounds further give
\[
 \begin{aligned}
 L_s(K)^2&\le(1+1/d)L_{sd}(n-1)^2 |c|^{2s}
       &&(1\le s\le K),\\
 L_{sd}(A)^2|c|^{2s}&\le(1+d)L_s(J)^2
       &&(sd\le A,\ 1\le s\le J).
 \end{aligned} \tag{I8}
\]
For example, by Cauchy--Schwarz the sum of squares of
\(Ph(i)\) on complete early fibers is at most
\(M^{-1}\sum e_F(t)|h(G(t))|^2\) on these fibers;
for each late label there are at most \(D\) distinct points
and total excess early multiplicity at most \(M-1\).
The factor \(1+d\) follows, and exchanging the roles
gives \(1+1/d\). Take monic minimum-norm inputs and use
the leading coefficients and the compression bound.

For each triple and side enumerate \(1\le M\le M_*\) and
each early deletion up to reflection. Equations (I6),(I7)
for \(s=1\) imply that the positive integer
\(u_0=h_d M d!|c|\) divides \(h_d MD\).
Enumerate its positive divisors, set \(|c|=u_0/(h_d M d!)\)
and test all of (I6)--(I8) exactly. The 39 early-only and
10 late-only hits (including deletion positions) have
\(1/|c|\) integral, and project to the following table.
The entries in the last two columns are separate projections,
so enlarging them to all combinations is safe.
\[
\begin{array}{c|rrr|l|l}
 &n&d&J&M&1/|c|\\\hline
F&7&3&2&15,30&4\\
F&8&3&2&10,20,30&6,10\\
F&9&3&2&10,20&12\\
F&7&2&3&15,30&2\\
G&7&3&2&10,20&6,12\\
G&8&3&2&10,20&12,30\\
G&9&3&2&10&30,60
\end{array}
\tag{I9}
\]
This gives 9 early-only and 5 late-only degree quadruples.
The exact arithmetic for the two tables is reproducible
with \texttt{python -B evidence/check-integer-short.py}
from the project directory of the accompanying research
archive (assertions enabled). It calls the piecewise-quadratic
minimum, rational norm and difference tests, and weight
verification from \texttt{check-integer-grid-degree.py},
\texttt{check-integer-trace-intersection.py} and
\texttt{check-integer-trace-weights.py} in that directory.
The counts and maximum tuples above are asserted explicitly.
The following elimination weights are also given in full,
independently of the computation that found them.

\paragraph{Eliminating (I9).}
For the weights let \(f=1/c\), possibly signed, and
\(\delta_{q,s}(j)=(-1)^{q-j+s}\binom q{j-s}\) within
\(s\le j\le s+q\), zero outside. For each row vector \(v\)
listed below, partition it by \(r=0,\ldots,Jd\)
into blocks of size \(J-\lceil r/d\rceil+1\),
indexed by \(s=0,\ldots,J-\lceil r/d\rceil\). Set
\[
 Z_j(X)=\sum_{r,s} v_{r,s}\delta_{\lceil r/d\rceil,s}(j)
                    \binom Xr .
\]
Its normalized weighted sum over all late marks (with
late multiplicities) is
\[
 \mathcal Z=\frac1M\sum_{G(t)=j}e_G(t) Z_j(F(t))
 =d\sum_{q=0}^J\frac{q! f^q}{(qd)!}\sum_s v_{qd,s},
 \tag{I10}
\]
where the sum on the left includes all labels \(j\).
This follows by applying the indicated differences to
\(Q\binom Xr\), since whenever \(d\nmid r\) its degree
is too small.

For late-only reflect the early grid if necessary so
\(z_0\ge n\), retaining both signs of \(f\). Here \(J=2,d=3\).
When \(n=7,|f|=6\) the polynomial \(P(Y-1)\), after centering
early labels and choosing its sign, has leading term \(x^3/6\)
and maximum absolute value at most one on the seven labels.
The polynomial \((x^3-7x)/6\) takes alternating unit values
on \(-3,-1,1,3\); the Lagrange leading-coefficient formula
forces any such polynomial to agree at those four nodes.
It also takes unit values at \(\pm2\), so on all six
noncentral fibers the corresponding values of \(G-1\) are
forced individually. The polynomial identity with \(F\)
follows by more than \(3M\) distinct zeros
(\(6M-(M-1)>3M\)); primitivity gives \(M=1\),
contradicting (I9).

Otherwise use the following \(v\) (semicolons separate blocks).
\[
\begin{array}{r|l|l}
f&v&\mathcal Z\\\hline
12&(0,0,182;-140,-140;133,98;-87,-6;-57;45;0)&-12\\
-12&(7,0,0;6,6;-5,-5;2,2;0;0;0)&-3\\
30,60&(0,0,936;-670,-670;530,404;-291,-18;-168;105;0)&-1827,-6462\\
-30,-60&(32,0,0;25,25;-18,-18;6,6;0;0;0)&-84,-264
\end{array}
\]
Here \(Z_j(i)\ge0\) on the early grid and \(Z_2(n_0+x)\)
has the following coefficients in \(\binom xh\),
for \(n_0=7,7,8,8\) in the four rows:
\[
\begin{array}{r|rrrrrr}
f&0&1&2&3&4&5\\\hline
12&0&0&434&540&258&45\\
-12&7&13&9&2&0&0\\
30,60&0&0&1436&1578&672&105\\
-30,-60&32&49&30&6&0&0
\end{array}
\]
These follow by Vandermonde's convolution. Direct substitution
checks the grid values up to the largest permitted \(n\);
all higher Newton coefficients of \(Z_2(n_0+x)\) are zero.
As \(z_0\) is integral and \(\ge n\), all actual late
contributions are nonnegative, contradicting (I10).

For early-only, reflect the late labels so \(c>0\).
For \((n,d,J,f)=(8,3,2,10)\), the monic polynomial
\(T=X^6-21X^5+166X^4-609X^3+1021X^2-630X+36\)
has absolute value 36 at each node \(0,\ldots,7\).
Thus the second difference of \(QT\) is at most 144 in
absolute value, but equals \(2f^2=200\).
For each of the remaining four groups, an interior early
deletion is excluded as follows. On any \(d+1\) of the
complete labels \(I\), leading-coefficient interpolation gives
\[
 1/f\le(J/2)\sum_{i\in I}\prod_{i'\ne i}|i-i'|^{-1}.
\]
Minimize this sum over the subsets for each deletion,
take its reciprocal, and minimize over interior deletions.
For the four groups below, the resulting lower bounds are
\(6,28/3,72/5,4\), all greater than \(Jf/2\).
This is a finite check on a grid of at most 9 nodes.
Reflect the early grid so \(i_*=0\), and the late grid
again if necessary so \(c>0\). Choose weights
\[
 W_i(Y)=a_i+(Y-\mathbf1_{\{J=2\}})
                   \sum_{s=1}^{n-d-1} b_s\delta_{d,s}(i).
\]
In particular \(W_0=a_0\); the normalized early sum is
\(\mathcal W=\sum_i a_i+d!c\sum_s b_s\).
The two following tables specify all the integers:
\[
\begin{array}{c|c|r|l|l}
 & (n,d,J,f)&\sigma&a&b\\\hline
1&(7,3,2,4)&2&(1,2,4,3,3,5,3)&(-2,-4,-3)\\
2&(8,3,2,6)&21&(7,21,30,21,7,42,21,21)&(-21,-42,-42,-21)\\
3&(9,3,2,12)&14&(0,5,14,4,16,4,28,14,14)&(-5,-15,-28,-28,-14)\\
4&(7,2,3,2)&6&(4,18,0,6,1,0,26)&(-6,-11,-12,-8)
\end{array}
\]
\[
\begin{array}{c|l|l}
 & v &\mathcal W+\mathcal Z<(n-1)\sigma\\\hline
1&(1,2,1;-1,1;3,-3;-7,7;-15;31;-61)&341/30<12\\
2&(14,14,14;-7,7;16,-16;-34,34;-68;111;-121)&1337/10<147\\
3&(14,14,14;-3,2;20,-18;-47,46;-75;85;-57)&528/5<112\\
4&(12,2,2,2;0,2,4;6,-1,-7;6,10;6,-16;34;-81)&488/15<36
\end{array}
\]
Grid substitution gives \(W_i(j),Z_j(i)\ge0\) and
\(W_i(j)+Z_j(i)\ge\sigma\); the exclusive point also
contributes \(W_0=a_0\ge0\).
Since there are at least \((n-1)M\) shared points,
each supplying at least one multiplicity on both sides,
\(\mathcal W+\mathcal Z\ge(n-1)\sigma\).
This contradicts the last column and excludes (I9).

\paragraph{The two double-ratio lengths.}
It remains to treat \(J=d=2,\ n=5,6\).
For the details below center the early and late labels
at zero, denote the normalized traces as before, and
keep \(c=\lim G/F^2\).

\emph{Early-only.}
Reflect late labels so \(c>0\), put \(r=2c\),
\(p=P(Y),q=P(Y^2)\). On each complete early label
\(|p|\le q\le1\), with leading coefficients \(c,c^2\).
All three late fibers are complete.
The linear polynomial \(Q(X^2)\) has slope \(1/c\);
the range of squared early labels is 4 or 6. Thus
\(r\ge1\) for \(n=5\) and \(r\ge2/3\) for \(n=6\).
From three consecutive complete early nodes the second
difference of \(Mp\) shows \(Mr\in\ZZ\);
the only exception is five nodes with the center deleted,
where the difference of the two consecutive first differences
shows \(3Mr\in\ZZ\) and \(3r\le4\).
If an endpoint is deleted the four remaining consecutive
values give \(2r\le4\) by adding second differences.
If both endpoints are complete, their chord bounds
\(p(X)\le1-c(X_{\max}^2-X^2)\); at a complete interior
node the difference of squares is at least three, also
giving \(r\le2\). Shift early labels to integers \(X'\).
The second difference of \(2M Q\binom{X'}4\) gives
\(2M/(3r^2)\in\ZZ\).
Writing \(r=a/b'\) in lowest terms, \(a^2\mid2M\);
as \(M\le39\), \(a\le8\).
The conditions \(a/2\le b'\le3a/2\) and
\[
 \operatorname{lcm}\big(b'/\gcd(b',3),\
            3a^2/\gcd(3a^2,2b'^2)\big)\le39
\]
leave \((a,b')=(1,1),(2,1),(2,3),(4,3),(5,3)\).
The last violates \(3r\le4\) in the exceptional deletion
and otherwise forces \(75\mid M\). Thus
\(r=2/3,1,4/3,2\).

Set \(U=X^2/4\) for \(n=5\) or \(U=(X^2-1/4)/6\)
for \(n=6\); the possible values are \(0,1/4,1\)
or \(0,1/3,1\). At the lower allowed \(r\) for each
length, the three averages \(QU\) are \(0,1/2,1\).
Both extremal fibers have those values pointwise, and
\(Q(U^2)\) has quadratic coefficient \(1/4\).
The middle-fiber variance is then zero, requiring an
impossible value \(1/2\). If both early endpoints are
complete, the chord bound at a complete node closest
to zero gives \(c\le1/3\) for \(n=6\) and \(c\le1/2\)
for \(n=5\) with center complete, already excluded.
For \(n=5\) with center incomplete only \(r=4/3\)
remains; equality gives \(p(\pm1)=-1,p(\pm2)=1\),
so \(G=0\) can only have \(F=0\). This contradicts
\(QU(0)>QU(-1)\ge0\).

The early-only point must therefore be at an endpoint.
For \(n=6\), center the five complete labels at zero;
the chord bound \(c\le1/2\) leaves only \(c=1/2\).
The values \(p(0),p(\pm2)=-1,1\) force \(q=1\)
there, so the even part of \(q\) is
\(1+X^2(X^2-4)/4\). Its average at \(\pm1\) is \(1/4\),
less than the average of \(|p(\pm1)|\), which is at least \(1/2\).
For \(n=5\), reflect so \(-2\) is incomplete.
If \(r=2\), the four complete values of \(p\) must be
\(1,-1,-1,1\), hence \(p=X^2-X-1\). Then \(G=0\)
forces \(F=-2\), and since \(QX\) is constant, each
late fiber would consist solely of \(F=-2\), impossible.
Only \(n=5,c=2/3\) remains. In order \(i=-2,\ldots,2\)
take
\[
 A=(9,4,10,4,5),\quad B=(-6,0,12,0,-6),\quad C=(1,-4,6,-4,1),
\quad W_i(y)=A_i+B_i y+C_i y^2,
\]
\[
 Z_i(y)=6\big(y^2-\mathbf1_{i=0}(3y^2-2)\big)-(i^2-i)y .
\]
On the fifteen shared grid cells both weights are nonnegative
and their sum at least four. On the exclusive point
\(W_{-2}(y)=(y-3)^2\ge0\).
Normalized by \(M\) the sum must be at least 16.
Write \(\Delta_h f(x)=f(x+h)-f(x)\). The terms from \(p,q\)
in the early weighted sum are
\(-6\Delta_2^2p(-2)=-48c\) and
\(\Delta_1^4q(-2)=24c^2\), respectively, using the second
difference of step two and the fourth difference of step one.
Thus that sum is \(32-48c+24c^2=32/3\).
In the late sum the polynomial \((X^2-1)(X^2-4)/4\)
is the indicator of the early center; its second trace
difference gives \(\sum_j(3j^2-2)V_{0j}=1/c^2\).
The slope of \(Q(X^2-X)\) is \(1/c\), giving the late
weighted sum \(24-6/c^2-4/c=9/2\).
The total \(91/6<16\) proves impossibility.

\emph{Late-only.}
Reflect late labels so the exclusive point belongs to \(G=1\).
Use \(U=X^2/4,\ k_0=1/4\) for \(n=5\), or
\(U=(X^2-1/4)/6,\ k_0=1/3\) for \(n=6\), and
write \(p(U),q(U)\) for the even parts of \(P(Y),P(Y^2)\).
Their degrees are one and two, with leading coefficients
\(u_0=\gamma c,u_0^2\) where \(\gamma=4\) or 6.
They satisfy \(|p|\le q\le1\) at \(U=0,k_0,1\).
For \(n=5\), \(|u_0|\le2\); equality forces \(p\)
to be opposite units at the endpoints and \(q=1\) there.
Then \(q(k_0)=1-4k_0(1-k_0)=1/4<|p(k_0)|=1/2\).
If \(c<0\), \(QU(-1)-QU(1)=2/|u_0|>1\),
although \(QU(-1)\le1,QU(1)\ge0\) (the exclusive point
is real). Thus \(1\le u_0<2\).

For \(n=6\), put \(\sigma=\operatorname{sgn}c\).
The polynomial \(G-\sigma(2U(F)-1)\) does not vanish
at middle-group marks, so has at most \(2M\) zeros.
Its outer-group roots with \(G=\sigma\) and inner-group
roots with \(G=-\sigma\) carry at least \(2M|u_0|\)
early multiplicity, because each group has total early
multiplicity \(2M\) and the proportion with specified sign
is at least the signed mean. Thus \(2M|u_0|\le3M-1\).
If \(c<0\), \(QU(-1)-QU(1)=2/|u_0|>4/3\), although
\(QU(-1)\le1\) and \(QU(1)\ge-1/24\).
Consequently \(c>0\) also for \(n=6\).
Put \(h=1/u_0=QU(0)-QU(-1)\). Then
\(2/3<h\le1\) for \(n=6\).

For \(n=5,\ M\le44\) restrict \(u_0\) further.
By integer differences, \(t=2Mc,\ 2M^2/t,\ 3t^2/M\)
are integers (respectively use \(MP(Y)\) second difference,
\(2MQ\binom X2\) on the two complete late labels, and
\(MP((Y^2+Y)/2)\) fourth difference).
Write \(t/M=a'/b'\) reduced. Then
\[
 \frac{a'}{\gcd(a',2)}\frac{b'^2}{\gcd(b'^2,3)}\mid M .
\]
The two factors are coprime; \(a'\ge b'/2\) gives
\(b'^3\le12M\le528\). Since \(a'<b'\), \(2\le b'\le8\).
For \(b'=4,5,6,7,8\) the minimum left sides are
\(48,50,60,98,320\), checked among coprime numerators
\(b'/2\le a'<b'\). Hence \(u_0=1,4/3\).
If \(u_0=1\), the three means of \(U\) are \(0,1,2\),
the first two extreme pointwise. The quadratic coefficient
of \(Q(U^2)\) is one, forcing the final mean-square four
and thus \(U=2\) pointwise on that fiber, consisting
only of the exclusive point. The constant trace \(QX\)
is zero on the first fiber but nonzero there, impossible.

To finish both lengths use the common notation
\[
 p(0)=-1+a,\ p(1)=1-b',\ q(0)=1-A,\ q(1)=1-B,
 \quad a+b'=2-u_0,\ a\ge A\ge0,\ b'\ge B\ge0 .
\]
Normalize all multiplicities by \(2M\). Let \(t_-,t_0,t_+\)
be the late masses of the middle early group in the
three late columns. Let \(\lambda\) be the mass of the
exclusive late point, \(U(F(\alpha))=1+w\),
and \(x=QU(-1)\ge0\).
The three \(QU\) values are \(x,x+h,x+2h\); hence
\[
 k_0t_-\le x,\quad \lambda w\ge2h-1+x+(1-k_0)t_+ .
\]
Taking the second difference of \(Q(U^2-U)\) gives
\(\lambda(w^2+w)=2h^2+k_0(1-k_0)(t_--2t_0+t_+)\).
Combining,
\[
 \lambda w^2\le2h^2-(2h-1)-k_0x-2k_0(1-k_0)t_0 .
 \tag{I11}
\]
For \(n=6\), \(q(k_0)+p(k_0)\ge0\) gives
\(a\ge(2A+B)/3+T,\ T=2u_0^2/9-u_0/3\).
It follows that \(B\le3(2-u_0-T)/4\) and
\[
 B-(a+A)/2\le5B/6-T/2\le5/4-u_0/4-u_0^2/4 .
\]
The normalized late total multiplicity minus the distinct
shared count is less than \(1/2\), since the early side
has at least \(5M+1\) distinct marks. Every cell contributes
nonnegatively and at least its late mass minus early mass.
Counting just the exclusive point, middle-column outer
early group, and negative-column inner group gives
\[
 1/2>\lambda+x+h-k_0t_0-B-x/k_0+(a+A)/2.
\]
Using \(\lambda\ge(7/4)\lambda w-(49/64)\lambda w^2\)
from a square and substituting (I11), the coefficients
of \(x,t_0\) are \(1/192,1/144\), hence can be dropped.
We obtain
\[
 1/2>\frac{161}{64}(2h-1)+h-\frac{49}{32}h^2-\frac54+
             \frac1{4h}+\frac1{4h^2}.
\]
The derivative on \([2/3,1]\) is at least
\(161/32+1-49/16-9/16-27/16>0\); the value at \(2/3\)
is \(295/576>1/2\), contradiction.

For \(n=5,\ u_0=4/3,\ h=3/4\), the same middle-node
inequality gives \(a\ge(3A+B)/4\).
Thus \(B\le8/15\) and \(B-a/4\le1/2\).
The normalized late excess over distinct shared count
is less than one (there are at least \(4M+1\) early
marks). Here (I11) gives \(\lambda w\ge1/2+x\) and
\(\lambda w^2\le5/8-x/4-3t_0/8\).
The inner early group contains just one label, of early
total mass \(1/2\). Count the exclusive point, middle-column
outer group, negative-column inner group, and one ninth
of middle-column inner group. Their late mass minus early
mass bounds give
\[
 1>\lambda+x+h-k_0t_0-B+\tfrac12-4x+(a+A)/4
       +\tfrac19(1-x-h-(1-k_0)t_0-A/2).
\]
Apply \(\lambda\ge(8/3)\lambda w-(16/9)\lambda w^2\),
then the two bounds above. The right side is at least
\(3/2-B+a/4+7A/36+t_0/3\ge1\).
This proves impossibility for the last case and completes
Proposition~\ref{prop:integer-ratio}.

The numerical input in this section is confined to the
finite bounds (I3)--(I9) and the explicitly displayed
small interpolation checks. No case-by-case curve construction
or root-of-unity certificates are used. The remaining
external geometric input is precisely the application of
Lemma~\ref{lem:surface-estimate} in (I4); the trace arguments,
integer differences and special double-ratio exclusions
are independent of that surface result once the required
degree bounds are granted.

%% file: modules/obstruction-proofs.tex
% Supplementary obstruction proofs. Not used in the main finiteness proof.
\section{Three obstruction models: verification}
\label{app:obstructions}
None of the constructions in this appendix is a counterexample
to Theorem~\ref{thm:rigidity}: they deliberately relax different
essential hypotheses. We record their proofs to make the limits
of the respective weaker approaches precise.

\subsection{A curve with the right marked fibers and positive genus}
\label{app:genus-example}
Retain the notation of Section~\ref{sec:obstacles}, writing \(s\)
for the positive integer and \(M=32s,D=36s\).
The displayed polynomial \(\Phi_\lambda\) is monic of degree
\(M\) in \(Y\), and monic of degree \(D\) in \(X\).
Restriction to \(X=i\) gives \(B^{8s}\), and restriction to
\(Y=j\) gives \(A^{9s}\). Thus every finite mark is shared.

Give \(X,Y\) weights \(8,9\). Its leading weighted part is
\((Y^8-X^9)^{4s}\); the sole part of next weight is
\(-X^{28}Y^{32s-25}\). Under \(X=u^{-8},Y=v u^{-9}\),
multiplication by \(u^{288s}\) gives
\[
 (v^8-1)^{4s}-uv^{32s-25}+O(u^2)=0.
\]
At each \(v_0^8=1\), the partial derivative in \(u\) is nonzero,
so there is one local branch and \(u\) has zero order \(4s\)
in \(v-v_0\). The change of coordinates
\((u,v)\mapsto(\zeta u,\zeta^9v)\), \(\zeta^8=1\),
permutes these eight branches transitively with trivial
stabilizer. Consequently the original curve has one branch
at infinity, with polar orders \(M,D\). It is irreducible:
monicity prevents vertical components, so every component
must reach infinity over the \(X\)-line; there is only one
branch there, reduced by the nonzero derivative. These eight
lifted branches already account for all \(M\) roots over \(X\).

At a grid point \(A,B\) are analytic coordinates. The exponent
pairs \((a_i,8s-2i)=(a,b')\) obey
\(a+b'=8s+\lfloor i/4\rfloor\) and \(a+2b'\ge9s\),
the latter with equality only at \(i=4s\).
The correction term has exponents \((7,8s-7)\) and obeys
these same lower bounds. After substituting \(B=Aw\) and
dividing by \(A^{8s}\), at \(A=0\) we obtain
\(w^s(H(w)+\lambda)\) where \(H\) is monic of degree \(7s\).
Except for finitely many \(\lambda\), its \(7s\) nonzero
roots are distinct. Substituting \(B=A^2 w\), dividing
by \(A^{9s}\), and taking \(A=0\) instead gives
\(1+(\lambda+c_{ij})w^s\), with \(c_{ij}=0\) unless \(s=1\).
Its \(s\) roots are again distinct and nonzero for general
\(\lambda\). The implicit function theorem now produces all
\(8s\) branches in each cell: \(7s\) with multiplicities
\((1,1)\), and \(s\) with \((1,2)\).
There are no other affine singularities for general \(\lambda\).
On \(AB\ne0\) the equation fixes the value of the rational
function \(-\Phi_0/(A^{7s}B^s)\). It has finitely many
critical values: its critical locus has finitely many irreducible
components and the differential vanishes identically on each,
hence the function is constant there in characteristic zero.

Both weighted trace distributions are uniform, each of the
four labels accounting for one quarter of the fiber multiplicity.
The first covering has zero marked ramification and the second
has \(16s\); these are within the genus-zero budgets.
Blowing up all boundary crossings as in the surface estimate
gives self-intersection \(Z=112s^2\), logarithmic canonical
degree \(L=204s\), and open-surface Euler characteristic \(e=9\).
Indeed each of the sixteen finite grids costs \((8s)^2+s^2\),
and infinity costs \(MD\). If the normalization were rational,
its negative open Euler characteristic would be \(N=128s-1\).
Writing (S) in the variable \(\alpha=1/w\) shows that even
this hypothetical data set passes the full-boundary inequality,
since
\[
 18(Z+3L-3N)-(2L-3N)^2=1440s^2+3960s+45>0.
\]

Here is the precise excess-contribution identity, valid for
any irreducible equation monic in \(Y\) with the same marked
branch data and unique common pole. The function \(\Phi_Y\)
on the normalization is the product on a generic \(X\)-fiber
of the \(M-1\) differences of \(Y\) from the other branches.
At infinity all differences have pole order at most \(D\);
\(\gcd(M,D)-1=4s-1\) have coincident leading terms, saving
at least one in each. Thus define the nonnegative integer
\[
 E_\infty=(M-1)D-(4s-1)+\ord_\infty\Phi_Y .
\]
In each marked cell \(X-i\) is a local parameter on every
branch. The total zero order of \(\Phi_Y\) there is the sum
of contact orders over ordered distinct branch pairs, at
least \(8s(8s-1)+s(s-1)=65s^2-9s\).
Let \(E_{\rm grid}\) be the sum of the excesses over these
sixteen bounds. At any other finite point define the excess
\(\ord\Phi_Y-\ord\dd X\).
It is zero at smooth image points by
\(\dd X/\Phi_Y=-\dd Y/\Phi_X\). At a singular image point,
a branch with \(X-X_0=w^a\) has \(a-1\) other local conjugates
whose \(Y\)-values agree at \(w=0\), so \(\ord\Phi_Y\ge a-1
=\ord\dd X\). Their total is \(E_{\rm off}\ge0\).
The finite zero divisor of \(\dd X\) has degree \(M-1+2g\),
with no marked contribution. Summing the order of the
function \(\Phi_Y\) yields
\[
 2g+E_\infty+E_{\rm grid}+E_{\rm off}
     =112s^2+72s+2 .
\]
For the general members of the displayed family all excesses
are zero. The first correction at infinity separates the
branches with the same leading term at the first possible
order, the two sets of distinct grid slopes realize minimum
contact, and the remaining affine points are smooth.
Therefore \(g=56s^2+36s+1\) as asserted.
This obstruction concerns the full-boundary inequality and
fiber traces, not all surface inequalities or all genus tests.

\subsection{Deforming truncated expansions without a common right factor}
\label{app:truncation-example}
For every integer \(n\ge2\) we verify both pseudorealization
claims of Section~\ref{sec:obstacles}: monic \(X,A,Y,B\) of
degrees \(10n,3n,14n,5n\), with squarefree \(AB\),
\(A\mid X'\), \(B\mid Y'\) and coprime derivatives.
The first model has \(\deg(BX^4-AY^3)=25n\) and its coefficient
at degree \(25n\) is not \(5/2\); the second has
\(\deg(BH_4(X)-AY^3)=24n\).
The complete model would require \(BH_4(X)=A(Y^3-Y)\),
so its necessary truncation is \(\deg(BH_4(X)-AY^3)\le17n\).
The argument uses a small modular computation followed by a
characteristic-zero deformation. Choosing the cube-root branch
with the leading coefficient of \(Y\), a nonzero difference
\(BH_4(X)-AY^3\) of degree \(e<45n\) gives a root difference
of degree at infinity \(e-3n-28n=e-31n\), by factoring the
difference of cubes. The same rule applies to \(X^4\).
In \(\mathbb F_5[u]\) use the following coefficient strings,
in decreasing powers:
\[
\begin{array}{c|l@{\qquad}c|l}
 x&12244123303&a&1222\\
 y&131332111143232&b&134001
\end{array}
\]
Direct multiplication and Euclidean division give \(ab\)
squarefree and \(ab(0)\ne0\), \(\gcd(x',y')=1\),
\(x'(0)=0,y'(0)=3\), and
\[
 x'/a=302430,\quad y'/b=420004443,\quad
 bx^4-ay^3=4u^{25}+O(u^{24}) .
\]
Here the last \(O\)-term denotes a polynomial of degree
at most 24. For perturbations \(p,c,q,d\) of respective
degrees \(<10,<3,<14,<5\) and scalar parameters \(k_0,m\),
consider the linear map with 28 rows
\[
 \begin{aligned}
 &[u^i](4bx^3p-y^3c-3ay^2q+x^4d),\quad25\le i\le44,\\
 &k_0p+mu(p'-cx'/a)\bmod a,\qquad
 k_0q+mu(q'-dy'/b)\bmod b .
 \end{aligned}
 \tag{T1}
\]
Use coefficients in ascending powers within each group. Take
the columns
\[
 p_1,\ldots,p_9,\quad c_0,c_1,c_2,\quad q_0,\ldots,q_{13},\quad d_0,d_1 ;
\]
the determinants modulo five are
\[
\begin{array}{c|rrrrrr}
(k_0,m)&(0,1)&(1,1)&(2,1)&(3,1)&(4,1)&(1,0)\\\hline
\det&3&4&4&4&4&1.
\end{array}
\]
Adding the column \(p_0\) and row \(y'(0)p(0)-x'(0)q(0)\)
multiplies the determinants by three.
These 8- and 20-block eliminations are checkable directly
from (T1); to facilitate numerical reproduction the archival
companion \texttt{evidence/check-infinity-short.py} performs
the multiplications and determinants.

First lift the base solution to \(\ZZ_5\). The two remainder
constraints \(x'\bmod a=y'\bmod b=0\) and vanishing of
degrees 26 through 44 of \(bx^4-ay^3\) are 27 polynomial
equations in the 32 nonleading coefficients, with integral
coefficients because the divisors are monic. The remainder
derivatives are \(p'-cx'/a,\ q'-dy'/b\) in their respective
quotient rings. Multiplication by \(u\) is invertible there.
Thus (T1) with \((k_0,m)=(0,1)\), omitting the degree-25
row, proves rank 27. Fix the five remaining coefficients
and lift the chosen invertible square subsystem modulo
successive powers of five by the same linear Jacobian solve.
The limit gives the required base point; reduction retains
squarefreeness, \(ab(0)\ne0\), and coprime derivatives (any
common root is integral since \(y'\) has unit leading coefficient).
The coefficient \(\gamma=[u^{25}](bx^4-ay^3)\) remains
nonzero and unequal to \(5/2\) by reduction.

For any integers \(k_0,m\), not both zero, the lifted linear
map (T1) and its augmented version have full row rank in
characteristic zero: divide the bottom eight rows by the
common power of five of the parameters, then the reduction
is a nonzero scalar multiple in those rows of one of the
six listed maps. Embed the finitely generated coefficient
field into \(\CC\) (send a transcendence basis to independent
complex numbers and extend algebraically).
Now substitute \(u=t^n\) and deform the four monic polynomials
\((X,A,Y,B)=(x,a,y,b)(t^n)\).
The equations are the two derivative divisibilities and
vanishing of the coefficients of \(BX^4-AY^3\) above degree
\(25n\). There are \(28n-1\) equations in \(32n\) coefficients.
Split the variations into \(t^k(p,c,q,d)(t^n)\) for
\(k=0,\ldots,n-1\). On each block the first rows are those
of (T1) (start at 26 for \(k=0\)), and the remainder
variation, after multiplication by the unit \(t\) in
the quotient, is \(t^k(kp+nu(p'-cx'/a))\bmod A\),
and similarly for the other side. Thus the Jacobian rank
is \(27+28(n-1)\). The auxiliary row is still independent
when added to the \(k=1\) block.

The implicit function theorem gives a smooth local space
of dimension \(4n+1\). Choose a complex analytic arc on
it along which
\(y'(0)X_\epsilon'(0)-x'(0)Y_\epsilon'(0)\)
has nonzero first derivative at \(\epsilon=0\), possible
by the independent row. At the composite base point
the only common derivative root is \(t=0\).
If common roots existed along a sequence \(\epsilon_i\to0\),
they would be bounded (the leading coefficients are fixed)
and a subsequence converge to zero. But the polynomial
\[
 \frac{y'(t^n)X_\epsilon'(t)-x'(t^n)Y_\epsilon'(t)}{\epsilon}
\]
has a coefficientwise analytic limit with nonzero constant
term, and vanishes at every such common root, a contradiction.
Thus the derivatives become coprime, and squarefreeness and the
conditions \(\gamma_\epsilon=[t^{25n}](BX^4-AY^3)\ne0,5/2\)
are open and hold at the base point. Restrict the deformation
to this neighbourhood. Since \(BX^4-AY^3\) has degree \(25n\),
the root difference has degree at infinity \(-6n\).
Furthermore
\[
 [t^{25n}](BH_4(X)-AY^3)=\gamma_\epsilon-\tfrac52\ne0
\]
because \(BX^2\) is monic of degree \(25n\) and \(\deg B=5n\).
Thus the complete truncation cannot hold for these pairs.

For the stronger claim, impose \(\deg (B(X^4-\gamma
X^2)-AY^3)\le24n\) instead. The lifted base point has this
degree exactly: the coefficient of degree 24 before substitution
is \(2\) modulo five. In (T1) replace the first rows by
\[
 [u^i]\big(4bx^3p-y^3c-3ay^2q+x^4d
                     -\gamma(2bxp+x^2d)\big),\quad24\le i\le44 ,
\]
using the same last eight rows. On the full 32 columns delete
\(p_0,q_2,d_3\); the six determinants, in the same order
as above, are \(1,1,2,3,3,4\) modulo five.
The extra row and column \(p_0\) again multiply them by 3.
Thus the preceding block and deformation argument applies
with rank \(28+29(n-1)\), giving dimension \(3n+1\).
Finally choose \(\alpha^{20n}=2\gamma/5\ne0\) and replace
each polynomial \(P\) by \(\alpha^{-\deg P}P(\alpha t)\)
(denote this replacement by a hat). Then
\[
 \widehat B H_4(\widehat X)-\widehat A\widehat Y^3
 =\alpha^{-45n}(B(X^4-\gamma X^2)-AY^3)(\alpha t)
                         +\tfrac9{16}\widehat B .
\]
Its degree is \(24n\); the root difference has degree
at infinity \(-7n\). The invertible scaling identifies the
local spaces of the same second model, before scaling with
fixed coefficient \(\gamma\) and after scaling with \(H_4\).
Both have dimension \(3n+1\), since the added term
\(\tfrac9{16}\widehat B\) has degree \(5n<24n\). This is not
an identification with the first, \(4n+1\)-dimensional model.
Neither model enforces actual finite label fibers or reaches
the complete truncation of degree at most \(17n\).

\subsection{A genuine one-disc model}
\label{app:disc-example}
Normalize the \(3\)-adic absolute value by \(|3|=1/3\).
In the unit-disc example of Section~\ref{sec:obstacles},
\(F'=T(3T-2u)\); the second derivative root is outside
the unit disc since \(|2u/3|>1\). The roots of each
\(F-i\) remain in the disc by integrality and monicity.
There are three counted with multiplicity in each row,
with \(F(0)=F(u)=3\), \(F(-u)=0\). Consequently the
only early double root is \(0\), and the factor \(T+u\)
in \(W\) makes \(-u\) late double. All other nine
shared roots are simple on each side. The condition
\(0<|\beta|<1\) ensures all points of the disc map under
\(G\) into the residue class of \(j\), so no other late label
can occur there.

Modulo the maximal ideal, \(f=\bar F=T^3\) and
\(w=\bar W=f(f^3-f)\).
All norms here are the Gauss norms on the closed unit disc:
\(\|\sum a_iT^i\|=\max_i |a_i|\).
Put \(P_0(T)=T^3-u^2T\) and \(C_0(X)=X(X-1)(X-2)\), so
\(W=C_0(F)P_0\). Since \(|3|<|u|^2<|u|\), the term
\(C_0(F)P_0'/u\) reduces to zero, while
\(C_0'(\bar F)=-1\) and \(\bar P_0=T^3\).
Dividing both \(F',W'\) by the \emph{same} scalar \(u\)
gives reductions \(U=T,\ V=-T^4\).
Both derivatives therefore have Gauss norm \(|u|\).
The numbers of zeros of \(F',W'\), counted with multiplicity
in this disc, are \(d=1,b_1=4\): these are the degrees of
the nonzero reductions, by factorization into linear factors
and multiplicativity of the Gauss norm.
For clarity, put \(n=\deg f=3\), and let \(a,p\) count
early-double and late-double points in the merged early rows
\(0,3\), respectively; \(c,q\) count their analogues in the
rows \(1,2\). Here \(a=p=1,c=q=0\).
The local combined-defect identity is
\[
 \frac{V}{w}=\frac{2U}{f^3-f},\qquad
 \Delta=3n-(a+c)-d-b_1=3=2a+p-2c-q.
\]
The first identity is direct: \(w=f(f^3-f)\) and
\(V/f=-T=2U\) in characteristic three.
The second is the count \(9-1-1-4=3\).
Consequently a proposed strict inequality
\(\Delta<2a+p-2c-q\) under only these single-disc assumptions
is false. No general positive-defect identity is asserted here.

The maximal extracted power of three in the late reduction is
\(t_3=3\), since \(w=(T^4-T^2)^3\) and \(T^4-T^2\) is not
a cube in characteristic three. Consider the candidate derivative-zero lower bound
\(b_1\ge(5C+13B)/12\), where \(C,B\) count
the \((1,1),(1,2)\) pairs respectively.
Here \(C=9,B=1\), but \(\|W'\|=|u|>|t_3|=1/3\) and
\(b_1=4<58/12\).
Thus the bound is not universally valid under the single-disc
assumptions above when the additional norm hypothesis
\(\|W'\|=|t_3|\) is omitted. We make no assertion here
about the sufficiency of that hypothesis.
The example imposes no constraints on the two other late label
fibers or the allocation of derivative zeros outside the disc.
It is motivation only: Lemma~\ref{lem:small-prime-length}
does not depend on either local bound.

%% file: modules/jet-checks.tex
\subsection{First-order systems and exact input data}
\label{app:jet-first}

A parameter row consists of
\[
        (k,l,\alpha,\beta,n,A,B,E,C_0,V).
\]
It denotes the open interval $(\alpha,\beta)$ if
$\alpha<\beta$, and the singleton $\{\alpha\}$ otherwise.
Set
\[
 s_0=\max(0,\lceil-C_0/(l-1)\rceil),\qquad
 (u_0,v_0,s_0)=(E-(k-1)s_0,C_0+(l-1)s_0,s_0)
\]
for the distinguished column. The lower columns are precisely
the remaining monomials with nonnegative $(u,v,s)$,
$s\le n$, the parity restrictions of Section~\ref{sec:first},
and the first inequality of \eqref{eq:firstweights}.
For $l=3$ further require $\lfloor v/2\rfloor\le V$;
for $l>3$, $V=-1$ denotes no extra degree restriction.
Order the lower columns lexicographically by $(s,v,u)$.
All these sets are finite: at a fixed positive slope the
bound on $s$ and \eqref{eq:firstweights} bound $u$ and $v$.
For an affine difference, strict positivity on an open
interval is equivalent to nonnegativity at its ends
with at least one of the end values positive. At a singleton
require strict positivity. This provides exact rational tests
of all pole conditions, including the right-hand inequality
on the distinguished column itself.

For $l>3$, order the finite row blocks lexicographically
by $(i,r,j,d)$ with the nonnegative label representatives
and zero-label parities of Section~\ref{sec:first}.
Within each block take the coprime multiplicity pairs
$(x,y)$ lexicographically, followed by successive Taylor
orders $c$ at the corresponding $Z$ centre. For a centre
$p/q$ in lowest terms, $q>0$, multiply the $c$-th Taylor
row by $q^{n-c}$. The entry of column $(u,v,s)$ is
\begin{equation}\label{eq:firstmatrix}
 \binom ur i^{u-r}\binom vd j^{v-d}
                  \binom sc p^{s-c}q^{n-s}.
\end{equation}
Out-of-range binomial coefficients make an entry zero;
we use $0^0=1$. If the sum of required $Z$ orders in a
block exceeds $n$, replace the conditions by all $n+1$
coefficients at centre zero. This replacement is equivalent
to the original vanishing conditions in that block.
The same replacement may be used in the merged Bernstein
blocks when $l=3$: the centres within either starting-order
family are distinct, and the centres from the two families
have opposite signs.

For $l=3$, order the blocks by $(i,r,a)$, with the
Bernstein index $a$ in \eqref{eq:firstbernstein}.
Within a block use the two starting-order pairs
\eqref{eq:firstbernorders} in the displayed order, then
$(x,y)$, then derivative orders $c$. If the sum of required
orders is greater than $n$, again use all $n+1$ coefficients.
Putting $w=(v-\epsilon)/2$, the integer entry after
the same row scaling is
\begin{equation}\label{eq:firstmatrixBern}
 \binom ur i^{u-r}\,4^w\binom{V-w}{a-w}
                    \binom sc p^{s-c}q^{n-s}.
\end{equation}
It is zero if $u<r$, $w>a$ or $s<c$.
Notice how this entry retains both the parity-normalized
labels and the two distinct endpoint centres:
the Bernstein coefficient is just a linear change
applied to the original monomial, not an independent
unknown.

\paragraph{Five against three.}
The complete input for the twelve systems follows.
The last two columns are the signed products of the
greedily selected pivots in exact modular elimination
at the two primes.
With full row rank, the signed product is the determinant
of the square submatrix selected by the pivot columns.
Here $R$ is the number of rows, $N$ the number of lower
columns. The lower rank equals $R$ in every row.
\[
\begin{array}{c|rrrrrr|rr|rr}
 \text{slope}&n&A&B&E&C_0&V&R&N&1009&1013\\\hline
 (4/3,3/2)&15&3&5&42&-13&7&367&369&317&33\\
 3/2&19&4&5&51&-12&9&1050&1052&947&860\\
 (3/2,5/3)&21&4&5&67&-17&9&1649&1652&590&67\\
 5/3&22&5&5&56&-11&8&1664&1666&642&433\\
 (5/3,7/4)&21&5&5&64&-18&7&1397&1399&252&151\\
 7/4&21&5&4&57&-11&7&1601&1606&898&436\\
 (7/4,11/6)&21&5&4&57&-11&7&1601&1605&750&24\\
 11/6&20&5&4&64&-17&6&1286&1287&556&522\\
 (11/6,2)&21&6&3&52&-8&7&1919&1921&76&86\\
 (2,9/4)&17&5&2&45&-7&5&1017&1019&138&742\\
 9/4&15&6&2&23&-3&3&343&344&871&746\\
 (9/4,5/2)&15&6&2&32&-7&3&372&374&703&689
\end{array}
\]
For these lengths $H=X(X^2-4)(X^2-16)$ and
$L=Y(Y^2-4)$; the nonnegative label derivatives are
$64,-96,384$ on the early side and $-4,8$ on
the late side. Thus all centres in \eqref{eq:firstmatrixBern}
are completely specified. The row table covers
$(4/3,5/2)\setminus\{2\}$.

\paragraph{The other 250 length pairs.}
For the 292 general first-order systems we supply the
complete machine-readable parameter table
\texttt{evidence/grid-differential.txt} in the numerical
companion. This table is plain text, not a precomputed
list of solutions or a rank certificate.
Each line has the ten parameters defined above followed
by
\[
 (R,N,\lambda,\text{pivot product at }1009,
                   \text{pivot product at }1013).
\]
The integer $\lambda$ must be reconstructed from
\eqref{eq:firstequal} when $k=l>3$,
\eqref{eq:firstshifted} when $k=l+1$, $l>3$,
and zero otherwise. The corresponding modular
lower rank is $R-\lambda$. Six illustrative input rows,
all for $l>3$ (so $V=-1$), are printed here:
\[
\begin{array}{cc|c|rrr|rr|rrr}
 k&l&z&n&A&B&E&C_0&R&N&\lambda\\\hline
 4&4&(1,7/6)&12&3&2&26&-10&472&459&18\\
 4&4&7/6&14&5&3&16&-7&256&248&15\\
 4&4&(7/6,5/4)&15&6&3&22&-13&252&238&15\\
 4&4&5/4&12&5&2&12&-5&172&170&5\\
 4&4&(5/4,4/3)&11&5&2&9&-5&92&89&3\\
 5&4&(1,4/3)&14&3&4&43&-18&498&500&2
\end{array}
\]
The first row is Example~\ref{ex:rank}, and the last
one illustrates the shifted diagonal. In order these
six rows have signed pivot products
$721,904,283,870,621,408$ modulo 1009, and
$759,12,778,499,251,581$ modulo 1013.

To check coverage, group the table by $(k,l)$ and compare
the first and last endpoints with
$\max(1,(k-1)/l)$ and $k/(l-1)$. Consecutive endpoints
must agree; an interior noninteger boundary omitted by two
open intervals must be a singleton row. The complete set
of length pairs is
$\{(k,l):4\le k\le24,\ 3\le l\le k\}
                   \setminus\{(4,3),(5,3)\}$.
The input has 282 open intervals, ten singletons, 36,330 rows
of local conditions in total and at most 663 rows per system.
For 258 systems the lower columns have full row rank.
There are 25 equal-length systems with 83 rational
dependencies in total, and nine shifted-diagonal systems
with twelve more. Their modular ranks agree exactly with
the rational upper bounds, as required by
\eqref{eq:first-rank}.

\subsection{Second-order systems}
\label{app:jet-second}

The row format is the same as in
Appendix~\ref{app:jet-first}, with $(k,l)=(4,3)$.
Here $s_0=\max(0,\lceil-C_0/2\rceil)$ and the
distinguished column is
\[
 (u,v,s,t)=(E-3s_0,C_0+2s_0,s_0,0).
\]
The lower columns, ordered by $(t,s,v,u)$, have
$u\le3n$, $s+3t\le n$, $v\le2V+\epsilon$ and
the parity and pole requirements of
Section~\ref{sec:second}. For the singleton $z=3/2$
we include columns with $t>0$ attaining the nominal
leading weight, as justified there.
The rational augmented rank upper bound is
\eqref{eq:secondblockrank} summed over all blocks,
less one in the first system by
\eqref{eq:secondresidue}.

For each block $(i,r,m)$ the order and scaling are as follows.
Use the two choices of starting order
$(j,d)=(0,2m+\epsilon),(2,V-m)$,
then the lexicographic coprime pairs $(x,y)$ with $h'>0$,
then $(f,c)$ with $c+2f<h'$ and $f\le\lfloor n/3\rfloor$.
Put $\eta=H'(i)$, $p=\lfloor v/2\rfloor$ and
$y'=-2y$ at the middle or $y'=y$ at the endpoint.
A nonzero rescaling of the Taylor variables in
\eqref{eq:secondjets} gives
\[
     Z=\frac{\eta}{8}(y'/x+a),\qquad
     W=\frac{\eta^2}{8}(a/x+b_1).
\]
Take the coefficient of $a^c b_1^f$ and multiply by
$x^{n-c}$. The entry for $(u,v,s,t)$ is
\begin{equation}\label{eq:secondmatrix}
 \begin{aligned}
 &\binom ur i^{u-r}4^p\binom{V-p}{m-p}
       \left(\frac{\eta}{8}\right)^s
       \left(\frac{\eta^2}{8}\right)^t\\
 &\hspace{10mm}\cdot
   \binom tf\binom{s}{c-t+f}
           (y')^{s+t-c-f}x^{n-s-2t+2f}.
 \end{aligned}
\end{equation}
Out-of-range binomial indices give zero. Since
$\eta=-16$ or $48$ and $s+3t\le n$, this is an integer.
The omitted rows with $f>\lfloor n/3\rfloor$ are
identically zero.

The complete input and output rank table is below.
In the column $\delta$ we record the last factor
in \eqref{eq:seconddivisor}. As above $R,N$ count
all rows and lower columns; $d_0$ is the rational
upper bound and also the modular lower rank.
\[
\begin{array}{c|rrrrrr|c|rrr}
 z&n&A&B&E&C_0&V&\delta&R&N&d_0\\\hline
 (1,6/5)&15&2&4&38&-13&6&z-1&1208&1182&1177\\
 6/5&16&3&4&31&-8&6&5-4z&1226&1235&1226\\
 (6/5,4/3)&20&4&5&40&-12&5&4-3z&2202&2202&2202\\
 4/3&21&5&4&44&-13&5&z-1&2650&2668&2650\\
 (4/3,3/2)&18&4&3&42&-12&6&3z-4&2586&2507&2494\\
 3/2&19&6&3&16&2&4&17-11z&1622&1623&1622\\
 (3/2,2)&21&6&3&42&-11&5&2z-3&2794&2795&2786
\end{array}
\]
The signed pivot products are respectively
\[
 \begin{array}{c|rrrrrrr}
 1009&327&339&914&587&485&628&256\\
 1013&147&687&586&182&76&278&670.
 \end{array}
\]
In the first row the raw sum of block bounds is 1178,
but its augmented rational rank is at most 1177
by the shifted-line residue argument. In the singleton
row $3/2$, the value of $\delta$ is $1/2>0$; the
nominal top ties with positive $W$ exponent are strictly
lower in actual pole order. The two extreme ratios 1
and 2 are not included. For instance, the line used to
prove the rational dependency has ratio one, where the
first row has $\delta=0$.

\subsection{Third-order systems and exact rational row identities}
\label{app:jet-third}

The following reconstruction completely specifies all four
local matrices and all seven independent leading-value
problems. Use the jet exponents in \eqref{eq:thirdsupport-jet},
and take every column satisfying \eqref{eq:thirdsupport}.
One deterministic order is lexicographic
$(k_0,\ell,m,u)$, then $b'$, then $a$.
The finite types are the 25 quadruples $(i,j,x,y)$
in lexicographic order, with $i,j\in\{0,1\}$,
$1\le x\le3,1\le y\le5$ and positive threshold
\eqref{eq:third-h}. For each type enumerate all
nonnegative $(a_0,b_0,s,v,j')$ with
\[
     ((2-i)x)a_0+((2-j)y)b_0+s+2v+3j'<h .
\]
For definiteness order the rows by $(a_0,b_0,j',v,s)$.
These are the coefficient rows of
$\xi^{a_0}\eta^{b_0}A^s B^v C^{j'}$ in
\eqref{eq:third-local}. In a column
$(a,b',k_0,\ell,m,u)$ the rational entry is
\begin{equation}\label{eq:thirdmatrix}
 \begin{aligned}
 &\binom a{a_0}i^{a-a_0}\binom{b'}{b_0}j^{b'-b_0}
      r^{L_0}p^{w_0}\\
 &\quad\cdot[A^sB^vC^{j'}]\,
 (1+A)^{k_0}(A+B)^\ell(A+3B+C)^m\\[-2pt]
 &\hspace{35mm}\cdot
       \big((1+A)(A+3B+C)-3(A+B)^2\big)^u .
 \end{aligned}
\end{equation}
As before out-of-range binomial indices give zero.
The exponents in \eqref{eq:thirdweights} satisfy
$L_0+w_0\le19$, and $12p,12r$ are integers for the
relevant types. Multiplying by $12^{19}$ on each
row and dividing by the gcd of its integer entries
(take gcd one for a zero row) gives the integer local
matrix $M_0$ with 3420 rows. Zero rows and repeated
multiplicities are retained. This procedure does not
discard any condition.

Let $H_0$ be the nine-row integer matrix whose column
contains the coefficients of $z^5,\ldots,z^{13}$
of $q_\lambda(z)$ on the leading group, and zero
otherwise. Its desired value in \eqref{eq:thirdmain}
is the unit vector for $z^5$. For a right endpoint
$\beta$ strictly inside $(1,3/2)$, let $E_\beta$ have
one row for each tied group: on its group the column
is $q_\lambda(\beta)$, zero on other groups.
Multiplication of these rows and the prescribed values
by $\operatorname{den}(\beta)^{19}$ clears denominators.
Two kinds of augmentation are checked separately,
not by combining their constraints:
\[
 \begin{array}{c|rrrr|rr}
 (\alpha,\beta)&\#\text{cols}&\rank_\QQ M_0&
    \#\text{relations}&\#\text{rows used}&
     \rank\binom{M_0}{H_0}&\rank\binom{M_0}{E_\beta}\\\hline
 (1,7/6)&3214&3204&216&1197&3213&3206\\
 (7/6,5/4)&3296&3286&134&1003&3295&3289\\
 (5/4,4/3)&3420&3333&87&815&3342&3337\\
 (4/3,3/2)&3510&3360&60&1676&3369&-
 \end{array}
\]
The rank of $M_0$ is an exact rational rank; the
last two numbers are obtained as modular rank increments,
which imply the same rational ranks as follows.
For any rational local matrix of rank $r_0$, if an
$s_0$-row matrix $H_0$ gives modular augmented rank
$r_0+s_0$, then the rational augmented rank is at least
$r_0+s_0$, and is at most that number trivially.
Consequently
\[
 \rank\binom{M_0}{H_0}-\rank M_0
                  =\dim H_0(\ker_\QQ M_0)=s_0.
\]
The map $H_0$ on the rational kernel is surjective.
This proves the desired leading prescription for any
right-hand side, including the vector just specified.
The same reasoning applies to $E_\beta$ for the three interior
right endpoints. The dash at $\beta=3/2$ is intentional:
the endpoint is outside Theorem~\ref{thm:rigidity}, and
the programme's zero for this endpoint's required rank
increment means that no surjectivity is required. It is
not the rank of the five-group endpoint map.

The separate endpoint diagnostic tests its group relation
modulo the verifying primes. Over $\QQ$, the necessary
relation $\sum_{j=0}^4(-27/16)^j q_j=0$ comes from
Example~\ref{ex:endpoint} and the odd-weight pole argument
at the end of Section~\ref{sec:third}, not from a modular
rank upper bound. The endpoint is not an additional certified
singleton.

For clarity, the rational upper rank bounds are checked
by a purely integer row identity, not by agreement of
ranks at the two primes. Here is the reconstruction
algorithm. First select independent rows of $M_0$ by
row reducing $M_0^{\mathsf T}$ modulo a prime. Let $I$
be the selected row indices and $J$ all remaining row
indices. This gives rank at least $|I|$ over $\QQ$.
The modular row expressions of $M_{0,J}$ in terms
of $M_{0,I}$ suggest a subset $I_0\subset I$ of active
indices (remove indices whose coefficients in all
those expressions are zero). Choose $|I_0|$ independent
columns $K$ of $M_{0,I_0}$ using modular elimination.
The square minor $M_{0,I_0,K}$ is nonzero over $\QQ$,
so solve the exact rational system
\[
                 B_0M_{0,I_0,K}=M_{0,J,K}.
\]
Clear denominators in each row of $B_0$, writing
$A_0=D_0 B_0$ with positive diagonal integer $D_0$.
Now verify on \emph{every original column} the integer
identity
\begin{equation}\label{eq:third-rational-rel}
                  A_0M_{0,I_0}-D_0M_{0,J}=0 .
\end{equation}
The relations are independent because their coefficients
on the disjoint rows $J$ form the invertible matrix $-D_0$.
This proves rank at most $|I|$. Any false elimination
guess, including a coefficient that appears to vanish
modulo the prime but not over $\QQ$, would fail the
full product test \eqref{eq:third-rational-rel}.
In total the four systems require 497 independent
integer relations. The table gives the number of involved
rows $|I_0|+|J|$ for each.

For example, in the first system the four data
$(N_{\rm col},|I|,|J|,|I_0|)$ are
$(3214,3204,216,981)$. Reconstruction chooses a
$981$ by $981$ minor, solves for the 216 free-row
expressions, and verifies their full integer product
against all 3214 columns. The modular nullity is ten.
The nine-row $H_0$ has rank nine on this kernel,
and the two-row $E_{7/6}$ has rank two on it.
The rational rank argument proves independently that
the open-interval leading polynomial and the prescribed
singleton leading-group values are attainable. The signs in
\eqref{eq:thirdlead} are thus consequences of uniform exact
constraints, not of a numerical solution for a particular
rational map.

\subsection{Reproducing the finite checks}
\label{app:jet-replay}

The computation comprises exact integer/rational arithmetic
and finite-field elimination. For the first- and second-order
systems, the listed signed pivot products refer to the
deterministic greedy elimination: scan columns from left
to right, use the first nonzero available pivot row, count
row-interchange signs and skip columns without pivots.
All rank conclusions can be verified equally well by any
exact modular elimination. The third-order program
generates the rows of \eqref{eq:thirdmatrix} and reconstructs
\eqref{eq:third-rational-rel} using exact rational linear
algebra; modular computation merely selects convenient
minors and obtains lower bounds.

The numerical companion contains the full
\texttt{grid-differential.txt} parameter list, the integer
matrix generator \texttt{grid\_interpolation.py},
the three first-/second-order verifiers and the
third-order verifier. From the project root, with Python
3.10 or later and assertions enabled, run
\begin{verbatim}
python -B evidence/check-grid-differential.py 1009 1013
python -B evidence/check-five-three-differential.py 1009 1013
python -B evidence/check-four-three-second.py 1009 1013
python -B evidence/check-triples-third.py 524287 1000003
\end{verbatim}
The last program uses \texttt{python-flint} version
0.9.0 in the recorded replay, and checks the full
integer relations separately for each prime. The two-prime
checks are for reproducibility; a single matching
modular lower bound plus the characteristic-zero upper
bound suffices. The pinned program \texttt{paper/verify.py}
and SHA256 manifest provide a convenient entry point,
including verification of the exact supplied input bytes.

The grid checks output the common totals
\verb|292 10 34 95 36330 663| and verify every input
row and signed pivot product. The five-plus-three and
four-plus-three checks output the row sizes and pivot
products shown above. The triple check outputs the rank,
relation counts, rows used, and rank increments shown
in its table; it also tests the separate endpoint dependency modulo the
two primes; its characteristic-zero justification is geometric,
as explained above. All of these checks
are independent of the degrees of candidate maps.
The purpose of the finite calculation is existence of
uniform interpolating differentials with prescribed
dominant terms, not elimination of a list of curves.
No Lean formalization of these analytical or algebraic
proofs is claimed here.